\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Open Problem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Var}{\mathrm{Var}}
\newcommand{\Bin}{\mathrm{Bin}}
\newcommand{\Poi}{\mathrm{Poi}}
\newcommand{\Ber}{\mathrm{Ber}}
\newcommand{\vars}{\mathrm{vars}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\DT}{\mathrm{DT}}

\newcommand{\wh}[1]{\widehat{#1}}
\newcommand{\wt}[1]{\widetilde{#1}}
\newcommand{\ind}{\mathbf{1}}

\title{\textbf{Polynomial-Time Deterministic Approximate Counting and Improved Fourier Concentration for DNFs}}
\author{Karthik Gajulapalli\\ University of Central Florida \and Sidhant Saraogi\\ Georgetown University}
\date{December 15, 2026}

\begin{document}
\maketitle

\begin{abstract}
We study deterministic approximate counting and Fourier concentration for DNF formulas under the uniform distribution.

\emph{Counting.}
We give a deterministic polynomial-time algorithm for estimating the fraction of satisfying assignments of an arbitrary DNF or CNF formula. For $n$ variables and $s$ terms or clauses, the algorithm achieves additive error $\epsilon = 1/\mathrm{polylog}(n+s)$. For polynomial-size formulas, Gopalan, Meka, and Reingold [CCC 2012] obtained a running time of $n^{\tilde{O}(\log\log n)}$ at the same accuracy.

Combining our counting algorithm with the search method of Servedio and Tan [FOCS 2017], we can find a satisfying assignment in deterministic polynomial time for any CNF with at least $\epsilon 2^n$ satisfying assignments.

For DNFs in which each variable occurs in at most $k$ terms (read-$k$ DNFs), we achieve relative error $\epsilon$ in deterministic time $(ns)^{O(1)}(1/\epsilon)^{O(k)}$ for every $0 < \epsilon \le 1/2$. This gives a fully polynomial-time approximation scheme for every fixed $k$.

\emph{Fourier concentration.}
Mansour [1994] conjectured that for every $s$-term DNF, $s^{O(\log(1/\epsilon))}$ Fourier coefficients capture all but an $\epsilon$ fraction of the Fourier mass. Lecomte and Tan [FOCS 2021] proved the bound $(s/\epsilon)^{O(\log(1/\epsilon))}$, which matches the conjecture whenever $\epsilon \ge 1/\mathrm{poly}(s)$, for read-$k$ DNFs with $k$ up to roughly $\log\log s$. Using random restrictions, we extend it to $k \le s^{c/\log\log s}$ for every fixed $c > 0$. In this range we also obtain an $O(\log s)$ bound on Fourier entropy and a polynomial-time algorithm for agnostic learning with membership queries at constant accuracy.
\end{abstract}

\begin{center}
\small\textbf{Use of AI and status of the proofs}
\end{center}
\begin{quote}
\small
The main proofs in this paper were developed by GPT~6.3 Astra (OpenAI). Claude Fable~5.2 (Anthropic) and Gemini~4 Carbon (Google) were used to write and to review the manuscript. The proofs have been reviewed by all three systems, but they have not yet been verified by the authors. The main ideas appear to us to be correct, and we are still working through the details. We are sharing this preliminary version because we believe the results are of interest, and we are preparing a more accessible exposition.
\end{quote}

\tableofcontents
\newpage

\section{Introduction}
\label{sec:intro}

\subsection{Background}
\label{subsec:background}

A \emph{disjunctive normal form} (DNF) formula $F = T_1 \vee T_2 \vee \dots \vee T_s$ of size $s$ on $n$ Boolean variables is a disjunction of $s$ conjunctions (\emph{terms}) of literals. The \emph{width} of $F$ is the maximum number of literals in any term, and the \emph{read} $k$ of $F$ is the maximum number of terms containing any single variable (counting occurrences of either sign).

We study DNF formulas under the uniform distribution on the hypercube $\{-1,1\}^n$, and write $\mu(F) = \Pr_{x \sim \{-1,1\}^n}[F(x) = 1]$ for the fraction of satisfying assignments. Viewing $F : \{-1,1\}^n \to \{0,1\}$ via its sign representation $f = 2F - 1 : \{-1,1\}^n \to \{-1,1\}$, we expand $f$ in the Walsh--Fourier parity basis $\chi_S(x) = \prod_{v \in S} x_v$:
\[
f(x) = \sum_{S \subseteq [n]} \wh{f}(S)\,\chi_S(x), \qquad \wh{f}(S) = \E_{x \sim \{-1,1\}^n}\big[f(x)\chi_S(x)\big].
\]
By Parseval's identity, the squared Fourier coefficients $\wh{f}(S)^2$ sum to $\E[f(x)^2] = 1$ and therefore form a probability distribution on $2^{[n]}$, called the \emph{spectral distribution} of $f$.

\paragraph{Deterministic approximate counting.}
Given a DNF $F$ explicitly, the counting problem asks for an approximation of $\mu(F)$. Karp and Luby \cite{KL83} gave a simple fully polynomial-time \emph{randomized} approximation scheme, which with high probability outputs an estimate in $[(1-\epsilon)\mu(F),\, (1+\epsilon)\mu(F)]$ (relative error $\epsilon$) in time $\mathrm{poly}(n, s, 1/\epsilon)$. Whether the same can be achieved deterministically is open.

One must distinguish \emph{additive} from \emph{relative} error. For additive error $\epsilon$, discarding terms wider than $\log(2s/\epsilon)$ loses at most $\epsilon/2$, so the width may be assumed small. By contrast, when every term of $F$ is wide, $\mu(F)$ is exponentially small, width truncation removes the whole formula, and an additive estimate carries no information. For additive error, Luby and Veli\v{c}kovi\'c \cite{LV96} gave a deterministic algorithm running in time $n^{\exp(O(\sqrt{\log\log n}))}$ for polynomial-size DNFs and constant $\epsilon$, and Gopalan, Meka, and Reingold \cite{GMR13} improved the running time to $(ns/\epsilon)^{\tilde{O}(\log\log n + \log\log s + \log(1/\epsilon))}$, which is $n^{\tilde{O}(\log\log n)}$ for polynomial-size DNFs and $\epsilon \ge 1/\mathrm{polylog}(n)$. To our knowledge, no deterministic polynomial-time algorithm was known even for constant $\epsilon$. A companion problem is \emph{search}: given a CNF satisfied by an $\epsilon$ fraction of assignments, find a satisfying assignment. Servedio and Tan \cite{ST17} reduced search to additive approximate counting through pseudorandom restrictions, obtaining time $n^{\tilde{O}((\log\log n)^2)}$ for polynomial-size CNFs and $\epsilon \ge 1/\mathrm{polylog}(n)$.

For relative error, the known deterministic algorithms require structural restrictions. For DNFs of read $k$ and arbitrary width, Servedio and Tan \cite{ST19} achieved relative error $\epsilon$ in time $\mathrm{poly}(n)\cdot\min\big\{(s/\epsilon)^{\mathrm{poly}(k, \log(k/\epsilon))},\ (s/\epsilon)^{\tilde{O}(\log((k\log s)/\epsilon))}\big\}$, which is polynomial when both $k$ and $\epsilon$ are constants. This left open a deterministic FPTAS (time $\mathrm{poly}(n, s, 1/\epsilon)$) even for read $k = 2$, and polynomial-time relative-error counting at $\epsilon = 1/\mathrm{polylog}(ns)$ for any read.

\paragraph{Fourier concentration and Mansour's conjecture.}
Using H{\aa}stad's switching lemma \cite{Has86}, Linial, Mansour, and Nisan \cite{LMN93} showed that all but an $\epsilon$ fraction of the Fourier mass of a size-$s$ DNF lies on characters of degree at most $O(\log(s/\epsilon)\log(1/\epsilon))$, which gives concentration on $n^{O(\log(s/\epsilon)\log(1/\epsilon))}$ characters. Mansour \cite{Man95} removed the dependence on $n$, proving that every size-$s$ DNF has $1-\epsilon$ of its Fourier mass on a collection $\mathcal{A} \subseteq 2^{[n]}$ of size
\[
|\mathcal{A}| \le (s/\epsilon)^{O(\log\log(s/\epsilon)\log(1/\epsilon))}.
\]
Mansour \cite{Man94} conjectured that the factor $\log\log(s/\epsilon)$ in the exponent is unnecessary:

\begin{quote}
\textbf{Mansour's Conjecture.} \emph{For every $s$-term DNF $F$ and every $0 < \epsilon \le 1/2$, there exists $\mathcal{A} \subseteq 2^{[n]}$ of size $|\mathcal{A}| \le s^{O(\log(1/\epsilon))}$, and in particular of size $\mathrm{poly}(s)$ for constant $\epsilon$, such that $\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon$.}
\end{quote}

The bounds proved in \cite{LT21} and in this paper have the form $(s/\epsilon)^{O(\log(1/\epsilon))}$, which coincides with $s^{O(\log(1/\epsilon))}$ whenever $\epsilon \ge 1/\mathrm{poly}(s)$; we refer to $(s/\epsilon)^{O(\log(1/\epsilon))}$ as the conjectured bound.

A related question is the \emph{Fourier Entropy--Influence (FEI) conjecture} of Friedgut and Kalai \cite{FK96}, which asserts that for every Boolean function $f : \{-1,1\}^n \to \{-1,1\}$ the Shannon entropy of the spectral distribution is at most a universal constant times the total influence:
\[
\mathbf{H}[\wh{f}^2] := \sum_{S : \wh{f}(S) \ne 0} \wh{f}(S)^2 \log\frac{1}{\wh{f}(S)^2} \le O\big(\mathbf{I}[f]\big).
\]
Since every $s$-term DNF satisfies $\mathbf{I}[f] \le O(\log s)$ \cite{Bop97}, the FEI conjecture would imply $\mathbf{H}[\wh{f}^2] \le O(\log s)$ for all $s$-term DNFs. Proving such an entropy bound requires controlling the spectral concentration of $f$ at all error scales $\epsilon_j = 2^{-j}$ simultaneously.

For DNFs of read $k$, bounds for constant $k$ \cite{KLW10,ST19} were followed by the work of Lecomte and Tan \cite{LT21}, who proved concentration on $(s/\epsilon)^{O(\log\log(k+2)\log(1/\epsilon))}$ characters for every $k$, and the conjectured bound $(s/\epsilon)^{O(\log(1/\epsilon))}$ for $k \le O(\log\log s / \log\log\log s)$.

\paragraph{Learning.}
Mansour's motivation for studying the Fourier sparsity of DNFs \cite{Man94,Man95} came from learning theory. From random examples, the low-degree algorithm of Linial, Mansour, and Nisan \cite{LMN93} learns $s$-term DNFs under the uniform distribution in time $n^{O(\log(s/\epsilon)\log(1/\epsilon))}$. With \emph{membership queries}, the Kushilevitz--Mansour algorithm \cite{KM93} finds all large Fourier coefficients, so concentration on $N_0$ characters gives a learner running in time $\mathrm{poly}(n, N_0/\epsilon)$; in this way Mansour \cite{Man95} obtained time $n \cdot (s/\epsilon)^{O(\log\log(s/\epsilon)\log(1/\epsilon))}$. Jackson's Harmonic Sieve \cite{Jac97} then showed, by a different route based on boosting, that $s$-term DNFs are learnable with membership queries under the uniform distribution in time $\mathrm{poly}(n, s, 1/\epsilon)$. Sparse approximation regained a role in learning through the work of Gopalan, Kalai, and Klivans \cite{GKK08}: if every function in a class is approximated in $L_2$ by a polynomial with few nonzero coefficients, then the class is \emph{agnostically} learnable with membership queries in time polynomial in the sparsity. Thus Mansour's conjecture implies polynomial-time agnostic learning of DNFs at constant accuracy, and each concentration bound for a subclass of DNFs yields an agnostic learner for that subclass \cite{KLW10,LT21}.

\paragraph{Formulas on few variables.}
Lecomte and Tan \cite[\S 6.2]{LT21} point to a concrete regime in which these questions remain open: width-$w$ DNFs of size $s = 2^w$ on only $n = w^2 = (\log s)^2$ variables. Here the typical read is $k \approx s/\log s$, while the cube has $2^n = s^{\log s}$ points, so neither bounded-read theorems nor the analysis of random DNFs on many variables \cite{KLW10} applies. We refer to this as the \emph{small-universe} regime.

\subsection{Main Results}
\label{subsec:main-results}

Throughout the paper, $F = T_1 \vee \dots \vee T_s$ is a DNF with at most $s \ge 4$ terms on $n \ge 2$ Boolean variables $x \in \{-1,1\}^n$ under the uniform distribution (for smaller $n$ or $s$ the statements are trivial), and $0 < \epsilon \le 1/2$ is the accuracy parameter. We write $\mu(F) = \Pr[F(x) = 1]$, $g(x) = 1 - F(x) \in \{0,1\}$, and $f(x) = 2F(x) - 1 = 1 - 2g(x) \in \{-1,1\}$; the term $T_i$ has variable set $V_i = \vars(T_i) \subseteq [n]$ and probability $p_i = \Pr[T_i(x) = 1] = 2^{-|V_i|}$, and $k \ge 1$ denotes a bound on the read. All logarithms are base $2$ unless written $\ln$.

\paragraph{Counting and search for arbitrary formulas.}
Our first result concerns DNFs and CNFs with no structural restriction.

\begin{theorem}[Additive Counting, Search, and a Sample Family for Arbitrary Formulas]
\label{thm:main-sampler}
Fix an integer $a \ge 1$, write $L = \lceil\log(n + s + 2)\rceil$, and let $L^{-a} \le \epsilon \le 1/2$; thus $\epsilon$ may be any accuracy that is at least $1/\mathrm{polylog}(n+s)$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Additive counting:} Given a DNF or CNF $F$ with $s$ terms (respectively, clauses) on $n$ variables, one can deterministically compute $\mu(F)$ to additive error $\epsilon$ in time $(n+s)^{O_a(1)}$.
\item \emph{Search:} Given a CNF with $s$ clauses on $n$ variables that is satisfied by at least an $\epsilon$ fraction of assignments, one can deterministically find a satisfying assignment in time $(n+s)^{O_a(1)}$.
\item \emph{Narrow formulas, relative error:} Given a DNF $F$ of width at most $w$ with $s$ terms on $n$ variables, one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu(F)| \le \epsilon\,\mu(F)$ in time $(n+s)^{O_a(1)}\, 2^{O_a(w)}$.
\item \emph{A formula-independent sample family:} For every $n \ge 1$ and $W \ge 2$ there is a multiset of pairs, each consisting of an assignment in $\{-1,1\}^n$ and a partition of the variables, which is indexed by $O_a(W + \log\log(n+2))$ bits and can be enumerated in time $2^{O_a(W)}\mathrm{poly}(n)$, with the following property. For every ordered list of terms of width at most $W$ on $n$ variables, of any length, evaluate on each sample the index of the first satisfied term after discarding the terms that have too many variables in one part of the sample's partition. The distribution of this index is within total variation distance $W^{-a}\mu$ of the distribution of the index of the first satisfied term under a uniform input, where $\mu$ is the probability that some term is satisfied. The index length is optimal up to the constant factor.
\item \emph{Short paths:} In a directed graph whose $n$ edges are present independently with rational probabilities bounded below by a positive constant, the probability that two given vertices are joined by a path of at most $O(\log n)$ present edges can be approximated deterministically in polynomial time with relative error $\epsilon$, for every $\epsilon \ge \log^{-a}(n+2)$, although the corresponding DNF may have superpolynomially many terms.
\end{enumerate}
\end{theorem}

Part~(a) gives polynomial time for every $\epsilon \ge 1/\mathrm{polylog}(n+s)$, where the algorithm of Gopalan, Meka, and Reingold \cite{GMR13} runs in time $n^{\tilde{O}(\log\log n)}$ on formulas of polynomial size, and part~(b) gives polynomial time where the algorithm of Servedio and Tan \cite{ST17} runs in time $n^{\tilde{O}((\log\log n)^2)}$. Both rest on part~(d), which is Theorem~\ref{thm:first-hit-family} together with the lower bound of Proposition~\ref{prop:seed-lower-bound}. Parts~(a) and~(c) are Corollary~\ref{cor:additive} and Theorem~\ref{thm:width-sampler}, and parts~(b) and~(e) are Theorem~\ref{thm:cnf-search} and Corollary~\ref{cor:paths}. The exponents hidden in $O_a(1)$ are very large (Remark~\ref{rem:sampler-constants}). The family of part~(d) is not a pseudorandom generator for DNFs: in this construction the term filtering cannot be removed, because the assignments alone do not fool DNFs from above (Remark~\ref{rem:first-hit-uses}). Relative-error counting for arbitrary DNFs, and additive error $1/\mathrm{poly}(n)$, remain open.

\paragraph{Relative-error counting for bounded read.}
The next theorem gives relative-error counting for read-$k$ DNFs of arbitrary width in two regimes. For arbitrary accuracy $\epsilon \in (0, 1/2]$ it yields a deterministic FPTAS at every constant read, where \cite{ST19} gives a PTAS. At relative accuracy $\epsilon = 1/\mathrm{polylog}(ns)$, where the algorithm of \cite{ST19} is not polynomial even for constant read, it runs in polynomial time for all reads $k \le 2^{O(\sqrt{\log(ns)\log\log(ns)})}$.

\begin{theorem}[Relative-Error Counting for Read-$k$ DNFs]
\label{thm:main-counting}
Let $F$ be a DNF with $s$ terms on $n$ variables and read at most $k$, with no restriction on its width.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{Arbitrary accuracy:} For every $0 < \epsilon \le 1/2$, one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu(F)| \le \epsilon\,\mu(F)$ in time
\begin{equation}
\label{eq:main-counting-fptas}
(ns)^{O(1)} \cdot (1/\epsilon)^{O(k)}.
\end{equation}
In particular, for every fixed $k$ this is a deterministic FPTAS (time $\mathrm{poly}(n, s, 1/\epsilon)$), and the running time is polynomial whenever $k\log(1/\epsilon) = O(\log(ns))$.
\item \emph{Inverse-polylogarithmic accuracy:} For every fixed integer $a \ge 1$ and every $\epsilon \ge \log^{-a}(ns)$, one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu(F)| \le \epsilon\,\mu(F)$ in time
\begin{equation}
\label{eq:main-counting}
(ns)^{O_a(1)} \cdot 2^{O_a(\log^2 k / \log\log(ns))},
\end{equation}
which is polynomial in $n$ and $s$ whenever
\[
k \le 2^{O\big(\sqrt{\log(ns)\log\log(ns)}\big)}.
\]
More generally, $k$ in~\eqref{eq:main-counting} may be replaced by the half-overlap degree $K = \max_i|\{j : |V_i \cap V_j| \ge |V_i|/2\}| \le 2k$ (and the second factor by $2^{O_a(\min(u,\, \log^2 K / \log\log(ns)))}$ where $u = \min_i |V_i|$).
\end{enumerate}
Part~(ii) uses the counter of Theorem~\ref{thm:main-sampler}(c) as a subroutine.
\end{theorem}

The algorithm behind part~(i) uses the terms only through their read and through a rule that localizes the joint dependence of any subfamily of events to few coordinates. This yields the following extension.

\begin{theorem}[Unions of Affine Subspaces]
\label{thm:main-affine}
Let $A_1 y = b_1, \dots, A_s y = b_s$ be systems of linear equations over $\F_2$ in $n$ variables such that every variable has a nonzero coefficient in at most $k$ of the systems, with no restriction on the ranks of the systems or on the number of variables in an equation, and let $\mu$ be the probability that a uniform $y \in \F_2^n$ satisfies at least one system. For every $0 < \epsilon \le 1/2$, one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu| \le \epsilon\mu$ in time $N_{\mathrm{in}}^{O(1)} (1/\epsilon)^{O(k)}$, where $N_{\mathrm{in}}$ is the bit length of the input. More generally, the same algorithm applies to any events of read at most $k$ on a uniform input for which the joint dependence of every subfamily can be localized to few coordinates (Definition~\ref{def:dependence-sets} and Theorem~\ref{thm:dependence-sets}).
\end{theorem}

A DNF term is the special case of a system of single-variable equations, so Theorem~\ref{thm:main-affine} contains Theorem~\ref{thm:main-counting}(i); an affine subspace of codimension two can already require exponentially many terms as a DNF (Remark~\ref{rem:affine-remarks}).

Relative-error counting also extends to formulas containing variables of unrestricted read, provided that one of two conditioning parameters is small.

\begin{theorem}[Relative-Error Counting by Term Conditioning]
\label{thm:main-conditioned}
Let $F = T_1 \vee \dots \vee T_s$ be a DNF on $\{-1,1\}^n$ with no restriction on its width or on the number of occurrences of a variable, and let $0 < \epsilon \le 1/2$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Private-variable conditioning load and grouped Fourier budget:} For any nonempty $S \subseteq [s]$ and $i \in S$, set $T_i = 1$, discard falsified terms in $S \setminus \{i\}$, strip fixed literals from surviving terms without merging duplicates, and let $b_{ij}(S)$ count variables of surviving $j \in S \setminus \{i\}$ appearing in no other surviving term. Define the polynomial-time computable greedy minimax load
\begin{equation}
\label{eq:H-load-def}
H := \min_{\pi} \max_{i \in [s]} \sum_{\substack{j \in S_i^\pi \setminus \{i\} \\ j \text{ survives } T_i = 1}} 2^{-b_{ij}(S_i^\pi)},
\end{equation}
where $S_i^\pi$ consists of $i$ and its predecessors in $\pi$, together with the sharper grouped width-$\ge 2$ core Fourier budget $B_* \le e^H$ defined in~\eqref{eq:Bstar-def}. One can deterministically approximate $\mu(F)$ to relative error $\epsilon$ in time
\[
(ns/\epsilon)^{O(1)} \cdot B_*^{O(1)} \le (ns/\epsilon)^{O(1)} \cdot 2^{O(H)},
\]
and also, writing $d = \log(2 + H + \log(1/\epsilon))$, in time
\[
(ns)^{O(1)} \cdot 2^{O\big(d(d + \log(1/\epsilon))\log(2 + d)\big)}.
\]
In particular, $B_* \le (ns/\epsilon)^{O(1)}$ (or $H \le O(\log(ns/\epsilon))$) suffices for a deterministic FPTAS, while $H \le 2^{O(\sqrt{\log(ns)/\log\log(ns)})}$ yields $\mathrm{poly}(n, s)$ time even at relative error $\epsilon = 2^{-(\log\log(ns))^2}$.
\item \emph{Bounded-read tail integration with unrestricted-read cores:} For any integer $k \ge 1$, let $Y_0 \subseteq [n]$ be the set of variables occurring in at most $k$ terms of $F$. Factor each term $T_j = A_j(x) B_j(y)$ into its unrestricted-read core $A_j$ on $[n] \setminus Y_0$ and its read-$\le k$ tail $B_j$ on $Y_0$, and define
\begin{equation}
\label{eq:Jk-def}
J_k := \sum_{A : |A| \ge 2} \min\!\Big(1,\, \sum_{j : A_j = A} 2^{-|B_j|}\Big).
\end{equation}
One can deterministically approximate $\mu(F)$ to relative error $\epsilon$ in time
\begin{equation}
\label{eq:main-conditioned-Jk}
(ns)^{O(1)} \cdot 2^{O\big(J_k + k(\log(1/\epsilon) + \log(2 + J_k + k))\big)}.
\end{equation}
When $Y_0 = [n]$ ($J_k = 0$), this recovers Theorem~\ref{thm:main-counting}(i) up to a factor $2^{O(k\log(k+1))}$; more generally, for any fixed $k$, $J_k = O(\log(ns/\epsilon))$ yields a deterministic FPTAS even when all variables outside $Y_0$ have unbounded read (for example, whenever every term contains at least $\log s - \log\log(ns) - O(1)$ variables of read at most $k$).
\end{enumerate}
\end{theorem}

\paragraph{Fourier concentration.}
Our main result on the Fourier spectrum separates the conjectured bound $(s/\epsilon)^{O(\log(1/\epsilon))}$ from a factor depending on the read, whose exponent is linear in $\log k$. It extends the range of reads for which Mansour's conjecture is known from $k \le O(\log\log s / \log\log\log s)$ \cite{LT21} to $k \le s^{c/\log\log s}$.

\begin{theorem}[Fourier Concentration of Read-$k$ DNFs]
\label{thm:main-halves}
For every read-$k$ DNF $F$ of size $s$ on $\{-1,1\}^n$ and every $0 < \epsilon \le 1/2$, there exists $\mathcal{A} \subseteq 2^{[n]}$ such that
\begin{equation}
\label{eq:main-halves}
\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon, \qquad |\mathcal{A}| \le (s/\epsilon)^{O(\log(1/\epsilon))} \cdot k^{O(\log(1/\epsilon)\log\log(s/\epsilon))}.
\end{equation}
In particular, for every fixed $c > 0$,
\[
k \le s^{c/\log\log s} \quad \Longrightarrow \quad |\mathcal{A}| \le (s/\epsilon)^{O_c(\log(1/\epsilon))}.
\]
\end{theorem}

\begin{remark}[Comparison with Lecomte and Tan]
\label{rem:domination-learning}
Up to the constants in the exponents, bound~\eqref{eq:main-halves} is at least as strong as the bound $(s/\epsilon)^{O(\log(1/\epsilon)\log\log(k+2))}$ of Lecomte and Tan \cite{LT21} for every triple $(s, k, \epsilon)$ with $1 \le k \le s$. When $\log k \le \frac{\log(s/\epsilon)}{\log\log(s/\epsilon)}$, we have $k^{\log\log(s/\epsilon)} \le s/\epsilon$, which gives $(s/\epsilon)^{O(\log(1/\epsilon))}$ with no dependence on the read. When $\frac{\log(s/\epsilon)}{\log\log(s/\epsilon)} < \log k \le \log s$, we have $\log\log(k+2) = \Omega(\log\log(s/\epsilon))$ and hence $k^{\log\log(s/\epsilon)} \le s^{\log\log(s/\epsilon)} \le (s/\epsilon)^{O(\log\log(k+2))}$. At $k = s$ the bound coincides with Mansour's theorem.
\end{remark}

The same method tolerates a pool of variables of unrestricted read and an additional DNF of small width, and it bounds the Fourier entropy.

\begin{theorem}[Unrestricted-Read Variable Pools and Added Short DNFs]
\label{thm:main-extensions}
Suppose $F = F_{\mathrm{main}} \vee F_{\mathrm{short}}$ has at most $s$ terms on $\{-1,1\}^n$, where every term of $F_{\mathrm{main}}$ uses at most $b \ge 0$ variables inside a designated unrestricted-read pool $H \subseteq [n]$ and variables outside $H$ have read at most $k$ in $F_{\mathrm{main}}$, while $F_{\mathrm{short}}$ is an arbitrary unrestricted-read DNF of width at most $d \ge 1$ (omit the $d$-term below if $F_{\mathrm{short}}$ is absent). Then there exists $\mathcal{A} \subseteq 2^{[n]}$ with $\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon$ and
\begin{equation}
\label{eq:main-extensions}
\log|\mathcal{A}| \le O\!\Big(\log(1/\epsilon)\Big[\log(s/\epsilon) + \big(\log k + b + d\log(2 + \tfrac{\log(1/\epsilon)}{d})\big)\log\log(s/\epsilon)\Big]\Big).
\end{equation}
In particular, $|\mathcal{A}| \le (s/\epsilon)^{O_c(\log(1/\epsilon))}$ whenever $k \le s^{c/\log\log s}$ and $b, d \le c\log s / \log\log s$.
\end{theorem}

\begin{theorem}[Fourier Entropy of Read-$k$ DNFs]
\label{thm:main-entropy}
For every read-$k$ DNF $F$ of size $s$ on $\{-1,1\}^n$ with sign function $f = 2F - 1$,
\begin{equation}
\label{eq:main-entropy}
\mathbf{H}[\wh{f}^2] = \sum_{S : \wh{f}(S) \ne 0} \wh{f}(S)^2 \log\frac{1}{\wh{f}(S)^2} \le O\big(\log s + \log k \cdot \log\log s\big).
\end{equation}
In particular, $\mathbf{H}[\wh{f}^2] \le O_c(\log s)$ whenever $k \le s^{c/\log\log s}$ (and likewise for the extended formulas of Theorem~\ref{thm:main-extensions} whenever $b, d \le O(\log s / \log\log s)$ and $k \le s^{c/\log\log s}$).
\end{theorem}

A second, algebraic proof gives an explicit approximating polynomial for a smaller range of reads.

\begin{theorem}[Algebraic Fourier Concentration via Local Witnesses]
\label{thm:main-local}
For any read-$k$ DNF $F$ of size $s$ on $\{-1,1\}^n$ and $0 < \epsilon \le 1/2$, truncated inclusion--exclusion over local witnesses (Section~\ref{subsec:local-witnesses}) yields an explicit polynomial approximating $f$ whose Fourier support $\mathcal{A} \subseteq 2^{[n]}$ satisfies $\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon$ and
\[
\log|\mathcal{A}| \le O\big(\log(1/\epsilon)\log(s/\epsilon)\big) + \tilde{O}\Big(\log^2(1/\epsilon)\log^2\big(k\log(s/\epsilon)/\epsilon\big)\Big).
\]
In particular, for fixed $\epsilon$ and $c$ the bound is polynomial in $s$ for all $k \le 2^{c\sqrt{\log s / \log\log s}}$.
\end{theorem}

\paragraph{Agnostic learning.}
By the theorem of Gopalan, Kalai, and Klivans \cite{GKK08}, Theorem~\ref{thm:main-halves} has the following consequence.

\begin{corollary}[Agnostic Learning with Membership Queries]
\label{cor:main-learning}
Let $\mathcal{C}$ be the class of $s$-term read-$k$ DNFs on $n$ variables. There is a randomized algorithm that, given $0 < \epsilon \le 1/2$ and membership-query access to an arbitrary function $\phi : \{-1,1\}^n \to \{-1,1\}$, runs in time
\begin{equation}
\label{eq:main-learning}
\mathrm{poly}(n) \cdot (s/\epsilon)^{O(\log(1/\epsilon))} \cdot k^{O(\log(1/\epsilon)\log\log(s/\epsilon))}
\end{equation}
and with high probability outputs a hypothesis $h : \{-1,1\}^n \to \{-1,1\}$ satisfying $\Pr_x[h(x) \ne \phi(x)] \le \mathrm{opt} + \epsilon$, where $\mathrm{opt} = \min_{F \in \mathcal{C}}\Pr_x[2F(x) - 1 \ne \phi(x)]$. In particular, for every fixed $\epsilon > 0$ and $c > 0$, read-$k$ DNFs are agnostically learnable in time $\mathrm{poly}(n, s)$ whenever $k \le s^{c/\log\log s}$.
\end{corollary}

For constant $k$ such an algorithm was given by Klivans, Lee, and Wan \cite{KLW10}, and for $k \le O(\log\log s / \log\log\log s)$ it follows from \cite{LT21}. For learning without noise, the Harmonic Sieve \cite{Jac97} already runs in time $\mathrm{poly}(n, s, 1/\epsilon)$ for all DNFs, so Corollary~\ref{cor:main-learning} is of interest only in the agnostic model.

\paragraph{Random formulas on few variables.}
All of the bounds above weaken as the read grows, and they give nothing new for $s = 2^w$ terms of width $w$ on $n = \mathrm{poly}(w)$ variables. For random formulas in this regime we prove the conjectured Fourier concentration, together with a deterministic certificate.

\begin{theorem}[Random DNFs on Few Variables and a Deterministic Moment Certificate]
\label{thm:main-moments}
Let $s = 2^w$ and $n = n(w) \ge w$ with $w \to \infty$, and consider a random width-$w$ DNF $F = T_1 \vee \dots \vee T_s$ on $\{-1,1\}^n$ drawn from either of the following two ensembles:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{Fixed supports with uniform signs:} $V_1, \dots, V_s \subseteq [n]$ are arbitrary fixed subsets of size $w$, and each term independently receives a uniformly random sign pattern in $\{-1,1\}^w$.
\item \emph{Exchangeable supports with arbitrary sign laws:} Independently for each term $T_i$, choose a uniformly random subset $V_i \subseteq [n]$ of $w$ distinct variables, draw a number $l_i \in \{0, \dots, w\}$ of positive literals from any common distribution $\{a_l\}_{l=0}^w$ (allowed to depend arbitrarily on $w$ and $n$, including all-positive monotone terms $l_i \equiv w$), and assign positive signs to a uniformly random $l_i$-subset of $V_i$.
\end{enumerate}
Then for every fixed $0 < \epsilon \le 1/2$, with probability $1 - o(1)$ over $F$ as $w \to \infty$, there exists $\mathcal{A} \subseteq 2^{[n]}$ such that
\[
\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon, \qquad |\mathcal{A}| \le s^{O(\log(1/\epsilon))}
\] Furthermore, there is a deterministic weighted least-squares algorithm running in $s^{O(\log(1/\epsilon))}\mathrm{poly}(n)$ exact bit operations (using intersections of at most $O(\log(1/\epsilon))$ terms at a time) that outputs, on \emph{every} input DNF, a guaranteed upper bound on the omitted spectral mass and a guaranteed interval $[l_{\mathrm{cert}}, u_{\mathrm{cert}}] \ni \mu(F)$, and with probability $1 - o(1)$ in both ensembles above certifies both the spectral bound $\le \epsilon$ and additive counting error $u_{\mathrm{cert}} - l_{\mathrm{cert}} \le \epsilon$ (which on $n = w^2$ also yields a certified relative approximation to $\mu(F)$).
\end{theorem}

In Section~\ref{subsec:moments-obstruction} we also give a deterministic moment-convergence version of Theorem~\ref{thm:main-moments} (Theorem~\ref{thm:det-moments}), and we construct an explicit DNF on $n = w^2$ variables, with hit counts $N(x) = 2^i$ arranged geometrically, showing that polynomials in the score and the hit count cannot certify arbitrary DNFs on few variables (Proposition~\ref{prop:cascade-obstruction}).

Table~\ref{tab:comparison} summarizes the results.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{5.0cm}>{\raggedright\arraybackslash}p{6.9cm}@{}}
\toprule
\textbf{Problem} & \textbf{Previous bound} & \textbf{This paper} \\
\midrule
Additive counting for arbitrary DNFs and CNFs &
$n^{\tilde{O}(\log\log n)}$ at polynomial size and error $1/\mathrm{polylog}(n)$ \cite{GMR13} &
Polynomial time at error $\epsilon \ge 1/\mathrm{polylog}(n+s)$ (Thm.~\ref{thm:main-sampler}(a)) \\[6pt]
Search for a satisfying assignment of a dense CNF &
$n^{\tilde{O}((\log\log n)^2)}$ at polynomial size and density $1/\mathrm{polylog}(n)$ \cite{ST17} &
Polynomial time at density $\epsilon \ge 1/\mathrm{polylog}(n+s)$ (Thm.~\ref{thm:main-sampler}(b)) \\[6pt]
Relative-error counting for read-$k$ DNFs &
$(s/\epsilon)^{\mathrm{poly}(k,\log(k/\epsilon))}$ and $(s/\epsilon)^{\tilde{O}(\log((k\log s)/\epsilon))}$ \cite{ST19}; polynomial only for constant $k$ and constant $\epsilon$ &
$(ns)^{O(1)}(1/\epsilon)^{O(k)}$, an FPTAS for $k=O(1)$, also for unions of affine subspaces (Thms.~\ref{thm:main-counting},~\ref{thm:main-affine}); polynomial time at $\epsilon \ge 1/\mathrm{polylog}(ns)$ for $k \le 2^{O(\sqrt{\log(ns)\log\log(ns)})}$ \\[6pt]
Relative-error counting with variables of unrestricted read &
No relative guarantee when terms are wide &
$(ns/\epsilon)^{O(1)} B_*^{O(1)} \le (ns/\epsilon)^{O(1)} 2^{O(H)}$; an FPTAS for fixed $k$ when the core load $J_k$ is $O(\log(ns/\epsilon))$ (Thm.~\ref{thm:main-conditioned}); $\mathrm{poly}(n,s)\cdot 2^{O(w)}$ at width $w$ and $\epsilon \ge 1/\mathrm{polylog}(n+s)$ (Thm.~\ref{thm:main-sampler}(c)) \\[6pt]
Fourier concentration of read-$k$ DNFs &
$(s/\epsilon)^{O(\log(1/\epsilon)\log\log(k+2))}$; $(s/\epsilon)^{O(\log(1/\epsilon))}$ for $k \le O\!\left(\frac{\log\log s}{\log\log\log s}\right)$ \cite{LT21} &
$(s/\epsilon)^{O(\log(1/\epsilon))} k^{O(\log(1/\epsilon)\log\log(s/\epsilon))}$; $(s/\epsilon)^{O_c(\log(1/\epsilon))}$ for $k \le s^{c/\log\log s}$ (Thm.~\ref{thm:main-halves}) \\[6pt]
Agnostic learning of read-$k$ DNFs with membership queries &
$\mathrm{poly}(n)\cdot s^{O(16^k\log(1/\epsilon))}$ \cite{KLW10}; $\mathrm{poly}(n,s)$ at fixed $\epsilon$ for $k \le O\!\left(\frac{\log\log s}{\log\log\log s}\right)$ \cite{GKK08,LT21} &
$\mathrm{poly}(n)\cdot (s/\epsilon)^{O(\log(1/\epsilon))} k^{O(\log(1/\epsilon)\log\log(s/\epsilon))}$; $\mathrm{poly}(n,s)$ at fixed $\epsilon$ for $k \le s^{c/\log\log s}$ (Cor.~\ref{cor:main-learning}) \\[6pt]
Fourier entropy of read-$k$ DNFs &
$O(\log s \cdot \log\log(k+2))$ (implicit in \cite{LT21}) &
$O(\log s + \log k \cdot \log\log s)$; $O_c(\log s)$ for $k \le s^{c/\log\log s}$ (Thm.~\ref{thm:main-entropy}) \\[6pt]
Random DNFs on few variables ($s=2^w$, $n=w^2$) &
Random DNFs on many variables \cite{KLW10}; $n = (\log s)^2$ posed as a target in \cite[\S 6.2]{LT21} &
$|\mathcal{A}| \le s^{O(\log(1/\epsilon))}$ with high probability for all sign laws, with a deterministic moment certificate (Thm.~\ref{thm:main-moments}) \\
\bottomrule
\end{tabular}
\caption{Summary of the main results and the previous bounds.}
\label{tab:comparison}
\end{table}

\subsection{Overview of the Proofs}
\label{subsec:roadmap}

We describe the main idea behind each group of results, in the order of Section~\ref{subsec:main-results}.

\paragraph{Arbitrary formulas: a sample family for first-hit distributions (Sections~\ref{subsec:counting-sampler} and~\ref{subsec:counting-search}).}
Following Luby and Veli\v{c}kovi\'c \cite{LV96} and Gopalan, Meka, and Reingold \cite{GMR13}, we hash the variables into $t = O_a(P/\log P)$ buckets so that each term of width at most $P$ has at most $d_b = \Theta_a(\log P)$ variables in each bucket, and we replace the uniform distribution by a small sample space one bucket at a time. Within a bucket the sample space must fool every ordered list of width-$d_b$ terms, and there are too many such lists to treat directly. The first-hit moment bound of Lovett, Wu, and Zhang \cite{LWZ20} (Lemma~\ref{lem:first-hit}) shows that each list agrees, outside a single small error event, with a sublist of at most $P^{1/4}$ terms, and that the sublist alone determines the error event (Lemma~\ref{lem:error-event}). It therefore suffices to fool the $2^{o(P)}$ short lists together with their error events, and a sample space of size $\mathrm{poly}(P)$ that does so is found by the method of conditional expectations in time $2^{o(P)}$. Because the argument controls the index of the first satisfied term and not only the value of the disjunction, the resulting sample family reproduces the whole first-hit distribution. This is what allows the terms that are spread badly over a sample's partition to be discarded on that sample, at a cost proportional to $\mu(F)$. After width truncation $P = O_a(\log(n+s))$, and enumerating the family gives Theorem~\ref{thm:main-sampler}(a). For search we follow Servedio and Tan \cite{ST17}: variables are fixed in batches chosen by a pseudorandom restriction that approximately preserves the density of the residual CNF, and the additive counter selects a good batch. The analysis of one batch uses a short self-contained switching argument (Remark~\ref{rem:switching-elementary}).

\paragraph{Bounded read: Chebyshev polynomials, cluster expansion, conditioning, and ball peeling (Sections~\ref{subsec:counting-cluster}, \ref{subsec:counting-private}, and~\ref{subsec:counting-peeling}).}
To count a read-$k$ DNF to relative precision $2^{-r}$ without truncating wide terms, we work with the hit count $X = \sum_i T_i$. A bit-by-bit H\"older inequality bounds the exponential moments of $X$ by those of a scaled Poisson variable; once the trivial dense case is set aside, the part of these moments coming from $\{X > 0\}$ is proportional to $\mu = \Pr[X > 0]$. We then use a polynomial $\Psi$ with $\Psi(0) = 1$ that is exponentially small at every positive integer in the relevant range: the product of the polynomial with roots $1, \dots, r+3$ and rescaled Chebyshev polynomials at dyadic scales, of total degree $d = O(kr/\log(2k))$. Because $\Psi(X) - \ind_{\{X = 0\}}$ vanishes on $\{X = 0\}$, its expectation is at most $2^{-r}\mu$ in absolute value, and it remains to compute the first $d$ binomial moments $\E\binom{X}{j}$. Rather than enumerating $\binom{s}{d}$ subsets, we introduce a bivariate partition function $Z(t, z) = \sum_I t^{|I|} z^{w(I)} \E[\prod_{i \in I} T_i]$ with an auxiliary \emph{width variable} $z$. A bound on the ratios $Z_{U \cup \{i\}}/Z_U$ in a weighted coefficient norm lets us truncate $\ln Z$ in $z$, which prunes wide connected clusters, so that an exploration procedure enumerates all surviving connected supports in time $2^{O(L + kr)}$. The argument uses the terms only through their read and through a rule that localizes the joint dependence of any subfamily to few coordinates; for systems of linear equations over $\F_2$ the pivot columns of the stacked system provide such a rule, which gives Theorem~\ref{thm:main-affine}.

To allow core variables of unrestricted read (Theorem~\ref{thm:main-conditioned}), we write $\mu(F) = \sum_{i=1}^s p_i q_i$ according to the \emph{first} satisfied term in a greedy order. Integrating the private variables $y$ (those occurring in one surviving predecessor) turns $q_i$ into an exact product $g_i(x) = \prod_j (1 - p_j' A_j(x))$ of Fourier $\ell_1$-norm $B_* \le e^H$, which is evaluated over an explicit small-bias space. Alternatively, writing $g_i(x) = \E_y[1 - G_y(x)]$ and exchanging the order of averaging lets a single small-bias space fool the active DNF $G_y$ on the high-probability event $\sum_j B_j(y) \le O(H + r)$, without enumerating $y$. Passing from private variables ($k = 1$) to all variables of read at most $k$ bounds the number of distinct active cores by $J_k$; the parameter $J_k$ is preserved under conditioning by processing short cores, heavy groups, and light terms in order of decreasing tail separately. The case $J_k = 0$ recovers Theorem~\ref{thm:main-counting}(i) up to a factor $2^{O(k\log(k+1))}$.

When the read $k$ grows faster than $\log(ns)$ and the target relative error is $1/\mathrm{polylog}(ns)$, the $2^{O(kr)}$ running time of the cluster expansion is too large, and we combine the width-sensitive counter of Theorem~\ref{thm:main-sampler}(c) with a peeling procedure that removes the width restriction. Conditioning on one term at a time would amplify the relative error by $\sum_i p_i / \mu(F)$, which can be of order $k$. Instead we peel concentric balls $B_0 \subseteq \dots \subseteq B_h$ around a shortest remaining term in the metric $d(i,j) = |T_i \triangle T_j|$ on sets of literals. Choosing a shell with $\mu(B_{j+1}) \le 3L\mu(B_j)$ keeps the inner balls at pairwise distance greater than $b$, so that Bonferroni's inequality limits the amplification to $O(L)$ at radius $R_0 = O_a(L + \log^2(2k)/\log L)$. This proves Theorem~\ref{thm:main-counting}(ii).

\paragraph{Fourier concentration via two half-restrictions (Section~\ref{sec:halves}).}
After discarding terms wider than $w = O(\log(s/\epsilon))$, we show that, outside $\epsilon$ spectral mass, a frequency $S$ drawn from the spectral distribution of $g = 1 - G$ is contained, up to at most $t = O(r\log(2wk))$ exceptional coordinates, in the union $U$ of at most $2r$ term supports of $G$, where $r = \Theta(\log(1/\epsilon))$. This suffices for sparsity. For a fixed union $U$ of $O(r)$ supports, fixing the variables in $U$ leaves a width-$w$ DNF, whose Fourier coefficients of degree at most $t$ have $\ell_1$-norm at most $2(20w)^t$ by H{\aa}stad's switching lemma. Multiplying by $2^{|U|}$ and by the at most $(s+1)^{2r}$ choices of $U$ bounds the total $\ell_1$-mass of the covered frequencies by $M$ with $\log M = O(r[w + \log(2wk)\log(2w)])$, and keeping the coefficients of magnitude at least $\delta/M$ yields Theorem~\ref{thm:main-halves}.

To find the cover, a sparse restriction with survival probability $1/(20w)$, as in standard applications of the switching lemma, is unsuitable, because it gives no information about the part of $S$ on the fixed coordinates. Instead we draw a \emph{half-restriction} $\rho = (R, z)$, leaving each variable free independently with probability $1/2$. By the Fourier marginal identity $\E_z[\wh{g_{R,z}}(A)^2] = \sum_{S : S \cap R = A} \wh{g}(S)^2$, it is enough to show that for an average $(R, z)$ the restricted frequency $A = S \cap R$ is covered, up to $O(r\log(2wk))$ exceptions, by $r$ \emph{original} term supports of $G$; this event depends only on $A$ and on $G$, not on $z$. Since $R$ and $\overline{R}$ have the same distribution, both $S \cap R$ and $S \cap \overline{R}$ are covered in this way, and the union of the two covers is a cover of $S$ by $2r$ supports.

Under a half-restriction, a collection of terms spanning $m$ variables \emph{syntactically survives} (has no falsified literal) with probability at most $(3/4)^m$. In the term intersection graph, where closed neighborhoods have size at most $D = 1 + wk$, call a term long if its width exceeds $h = \Theta(\log(2D))$. In every large connected component of surviving long terms (one containing a term wider than $8h$) we greedily pick \emph{anchor} terms that still have more than $h$ uncovered variables along shortest paths. Each new anchor is at graph distance at most $2$ from an earlier one, so there are at most $D^2$ choices for it, while it contributes more than $h$ new variables and hence a factor $(3/4)^h \ll D^{-3}$ to the survival probability. Components touching short terms (\emph{attached} components) are few, because each starts next to one of the few short terms. Components disjoint from the short terms (\emph{detached} components) can be numerous, but $g_\rho$ factors across them, and a frequency needs only the anchors of the detached components it meets. Both effects are captured by one inequality: writing $Z_\rho(A)$ for the number of anchors that a restricted frequency $A$ needs, the weighted mass $\E_\rho\sum_A \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)}$ is at most $2$ (Lemma~\ref{lem:anchor-moment}), so by Markov's inequality all but a $2^{-r}$ fraction of the mass needs at most $r$ anchors. The proof expands the product over components into a sum over a fixed family of connected anchor patterns with pairwise disjoint spans; disjointness makes their survival events independent and supplies a factor $1/j!$ for $j$ patterns. Fixing all chosen anchors leaves only terms of width at most $8h$, whose residual Fourier degree is $O(hr)$ by the switching lemma.

Section~\ref{subsec:local-witnesses} gives the algebraic proof of Theorem~\ref{thm:main-local}. It suppresses each long term $T_i$ whenever an earlier overlapping long term is satisfied, through the \emph{local witness} $W_i = T_i \prod_{j<i,\, j\sim i}(1-T_j)$, bounds the factorial moments of $X = \sum_i W_i$ by counting spanning forests in the distance-$3$ graph, truncates inclusion--exclusion to products of disjoint base subcubes $B_I$ and small CNFs $C_I$, and avoids a loss of $s^r$ from the triangle inequality by using the disjoint supports of the base errors.

\paragraph{Random formulas on few variables (Section~\ref{sec:moments}).}
When $s = 2^w$ random width-$w$ terms are placed on $n = w^2 = (\log s)^2$ variables, the read is about $s/w$, far beyond the ranges above. Moreover, if the terms are monotone, the expected number of satisfied terms $N(x) = \sum_{i=1}^s T_i(x)$ varies strongly with the normalized Hamming weight $Z(x) = n^{-1/2}\sum_{v=1}^n x_v$.

The starting point is an observation valid for \emph{every} DNF $G$. For a polynomial $R(x) = 1 + \sum_{j=1}^d P_j(Z(x))\binom{N(x)}{j}$ with $\deg P_j \le t$, we have $R(x) = 1$ whenever $N(x) = 0$. Hence the squared error $(R(x) - \ind_{\{N(x)=0\}})^2$ equals $0 = N(x)R(x)^2$ on $\{N(x) = 0\}$ and equals $R(x)^2 \le N(x)R(x)^2$ on $\{N(x) \ge 1\}$, and averaging over $x$ gives
\[
\|R - (1 - G)\|_2^2 = \E[R^2] - (1 - \mu(G)) \le \E[N R^2] =: D.
\]
This bounds the Fourier mass of $2G - 1$ outside $\supp(\wh{1-2R})$ by $4D$ and places $\mu(G)$ in the interval $[1 - \E[R^2],\, 1 - \E[R^2] + D]$. Both quantities are computable in time $s^{O(d)}\mathrm{poly}(n, t, d)$ by exact linear algebra on intersections of at most $2d+1$ terms, without knowledge of $\mu(G)$.

For random formulas a polynomial with small $D$ exists for the following reason. Fix an input $x$. Over the random formula the $s$ terms are satisfied independently, so $N(x) \sim \Bin(s, p(z))$ depends only on $z = Z(x)$. For every $N \sim \Bin(s, p)$ we show, using normalized partial sums of centered binomial (Krawtchouk) orthogonal polynomials, that there is a polynomial $R_p$ of degree $d$ with $R_p(0) = 1$ and
\[
\E_{N \sim \Bin(s,p)}\big[N R_p(N)^2\big] \le \frac{d + 1}{2^{d+1} - 2},
\]
uniformly in $p \in [0,1]$ and $s > d$. When the literal signs are uniform on arbitrary fixed supports, $p = 2^{-w} = 1/s$ is the same for all inputs, and constant coefficients ($t = 0$) suffice. For arbitrary sign laws on exchangeable supports, the coefficients $b_{s,j}(p(z))$ in the binomial basis vary smoothly with the intensity $\lambda(z) = s p(z)$, which satisfies $\lambda(z) \le C e^{A|z|}$ once terms with very unbalanced signs are deleted. Approximating the limiting coefficients by fixed polynomials $P_j(z)$ in a tilted Gaussian $L_2$ norm, and applying the Efron--Stein inequality over the $s$ independent terms, completes the proof. Finally, Lagrange interpolation on the nodes $2^0, 2^1, \dots, 2^{D_0}$ shows that certain structured formulas defeat every certificate that depends only on $(Z(x), N(x))$.

\paragraph{Organization.}
Section~\ref{sec:toolkit} collects the tools shared by the later sections: Fourier marginals, Fourier estimates from the switching lemma, a total-weight bound for term graphs of bounded overlap, first-hit compression and sparsification with a single error event, and a H\"older inequality for bounded read together with explicit small-bias spaces. Section~\ref{sec:halves} proves Theorem~\ref{thm:main-halves}, Theorems~\ref{thm:main-extensions}--\ref{thm:main-local}, and Corollary~\ref{cor:main-learning}. Section~\ref{sec:counting} proves Theorems~\ref{thm:main-sampler}, \ref{thm:main-counting}, \ref{thm:main-affine}, and~\ref{thm:main-conditioned}. Section~\ref{sec:moments} proves Theorem~\ref{thm:main-moments}, Theorem~\ref{thm:det-moments}, and Proposition~\ref{prop:cascade-obstruction}. Section~\ref{sec:open} proves a lower bound for covers of residual functions under block partitions and lists open problems.

\section{Preliminaries and Shared Tools}
\label{sec:toolkit}

This section collects five elementary, self-contained tools used in both the Fourier concentration and the deterministic counting results.

\subsection{Conventions, DNF Representations, and Fourier Marginals}
\label{subsec:prelim-fourier}

We work over the uniform probability distribution on the Boolean sign hypercube $\{-1,1\}^n$. Whenever it is convenient to speak of $0/1$ bits or positive and negative literals, we identify $+1$ with the bit $1$ (``positive'') and $-1$ with the bit $0$ (``negative''), i.e., $x_v \in \{-1,1\}$ satisfies a positive literal on coordinate $v$ when $x_v = +1$ and a negative literal on $v$ when $x_v = -1$. Under this convention, an assignment $x \in \{-1,1\}^n$ having $K \in \{0, \dots, n\}$ positive coordinates ($x_v = +1$) and $n - K$ negative coordinates ($x_v = -1$) has coordinate sum $\sum_{v=1}^n x_v = 2K - n$.

A \emph{term} $T$ is a conjunction of literals. Throughout, we remove any contradictory terms (containing both $x_v = +1$ and $x_v = -1$, which compute the constant $0$) and collapse repeated literals within each term. A \emph{consistent} term $T$ is then uniquely specified by its variable support $V = \vars(T) \subseteq [n]$ together with a required sign in $\{-1,1\}$ for each $v \in V$; its \emph{width} is $|T| := |V|$ (the empty term $\ind$ has width $0$ and is identically $1$), and its satisfaction probability under uniform $x \sim \{-1,1\}^n$ is $\mu(T) := \Pr[T(x) = 1] = 2^{-|V|}$. For a DNF $F = \bigvee_{i=1}^s T_i : \{-1,1\}^n \to \{0,1\}$, we write:
\[
\mu(F) = \E[F] = \Pr[F(x) = 1], \qquad g = 1 - F \in \{0,1\}, \qquad f = 2F - 1 = 1 - 2g \in \{-1,1\},
\]
and $p_i = \mu(T_i) = 2^{-|V_i|}$ where $V_i = \vars(T_i)$. Note that $\wh{f}(S) = -2\wh{g}(S)$ for all nonempty $S \subseteq [n]$, while $\wh{f}(\emptyset) = 1 - 2\wh{g}(\emptyset)$.

For any real-valued function $h : \{-1,1\}^n \to \R$, we define its \emph{spectral measure} on families $\mathcal{E} \subseteq 2^{[n]}$ by
\[
\mathcal{W}_h(\mathcal{E}) := \sum_{S \in \mathcal{E}} \wh{h}(S)^2,
\]
so that $\mathcal{W}_h(2^{[n]}) = \|h\|_2^2 = \E[h(x)^2]$ by Parseval's identity (when $h$ is $\{0,1\}$-valued, $\|h\|_2^2 = \E[h] \le 1$, so $\mathcal{W}_h$ is a subprobability measure).

For a subset $R \subseteq [n]$ of ``free'' coordinates and an assignment $z \in \{-1,1\}^{\overline{R}}$ to the complementary ``fixed'' coordinates $\overline{R} = [n] \setminus R$, we denote by $h_{R,z} : \{-1,1\}^R \to \R$ the restricted function $h_{R,z}(y) = h(y, z)$. We refer to the pair $\rho = (R, z)$ as a \emph{restriction} and occasionally abbreviate $h_{R,z}$ as $h_\rho$.

\begin{lemma}[Fourier Marginal Identity]
\label{lem:fourier-marginal}
Let $h : \{-1,1\}^n \to \R$ and fix any $R \subseteq [n]$. For every $A \subseteq R$ and $z \in \{-1,1\}^{\overline{R}}$,
\begin{equation}
\label{eq:restricted-coeff}
\wh{h_{R,z}}(A) = \sum_{B \subseteq \overline{R}} \wh{h}(A \cup B)\,\chi_B(z),
\end{equation}
and consequently, averaging over uniform $z \sim \{-1,1\}^{\overline{R}}$,
\begin{equation}
\label{eq:fourier-marginal}
\E_{z \sim \{-1,1\}^{\overline{R}}}\big[\wh{h_{R,z}}(A)^2\big] = \sum_{\substack{S \subseteq [n] : S \cap R = A}} \wh{h}(S)^2.
\end{equation}
In particular, for any family $\mathcal{B}_R \subseteq 2^R$ that depends \emph{only} on $R$ and \emph{not} on $z$,
\[
\mathcal{W}_h\big(\{S \subseteq [n] : S \cap R \in \mathcal{B}_R\}\big) = \E_{z \sim \{-1,1\}^{\overline{R}}}\big[\mathcal{W}_{h_{R,z}}(\mathcal{B}_R)\big].
\]
\end{lemma}

\begin{proof}
Expanding $h(y, z) = \sum_{S \subseteq [n]} \wh{h}(S)\chi_{S \cap R}(y)\chi_{S \cap \overline{R}}(z)$ and grouping $S = A \cup B$ with $A \subseteq R$ and $B \subseteq \overline{R}$ yields~\eqref{eq:restricted-coeff} by uniqueness of the Fourier expansion on $\{-1,1\}^R$. Viewed as a function of $z \in \{-1,1\}^{\overline{R}}$, the right-hand side of~\eqref{eq:restricted-coeff} is itself a Fourier expansion with coefficients $\{\wh{h}(A \cup B)\}_{B \subseteq \overline{R}}$, so Parseval's identity on $\{-1,1\}^{\overline{R}}$ gives~\eqref{eq:fourier-marginal}. Summing~\eqref{eq:fourier-marginal} over all $A \in \mathcal{B}_R$ gives the final identity whenever $\mathcal{B}_R$ is independent of $z$.
\end{proof}

The requirement in Lemma~\ref{lem:fourier-marginal} that $\mathcal{B}_R$ be independent of $z$ is essential: we may use $z$-dependent structure (such as which terms survive $(R, z)$) while bounding the restricted Fourier mass on $(R, z)$, provided that at the end we relax to an event $\mathcal{B}_R$ defined purely in terms of $A$ and the original formula.

\subsection{H{\aa}stad's Switching Lemma and Low-Degree Fourier Estimates}
\label{subsec:prelim-switching}

The only external input used anywhere in our Fourier concentration proofs is H{\aa}stad's classical switching lemma \cite{Has86} (see also \cite[Chapter 4]{ODo14} and \cite[Facts 5 and 6]{LT21}). For $p \in (0,1)$, a \emph{$p$-random restriction} $\rho = (R, z)$ includes each coordinate $v \in [n]$ in the free set $R$ independently with probability $p$ and fixes each $v \in \overline{R}$ independently and uniformly in $\{-1,1\}$. Let $\DT(h)$ denote the minimum depth of a deterministic Boolean decision tree computing $h$. Note that $\DT(1 - h) = \DT(h)$, since flipping leaf labels leaves tree depth unchanged.

\begin{lemma}[H{\aa}stad's Switching Lemma \cite{Has86}]
\label{lem:switching}
Let $g : \{-1,1\}^n \to \{0,1\}$ be a DNF or the complement of a DNF of width at most $a \ge 1$. Under a $p$-random restriction $\rho = (R, z)$ with $p = \frac{1}{20a}$, for every integer $j \ge 1$,
\[
\Pr_\rho\big[\DT(g_\rho) \ge j\big] \le (5pa)^j = 4^{-j}.
\]
\end{lemma}

From Lemma~\ref{lem:switching} and Lemma~\ref{lem:fourier-marginal} we derive the two standard Fourier estimates for width-$a$ DNFs: an exponential tail bound on high-degree spectral mass, and an $\ell_1$-sum bound on low-degree Fourier coefficients.

\begin{lemma}[Fourier Degree Tail and Low-Degree $\ell_1$-Sum]
\label{lem:fourier-switching}
Let $g : \{-1,1\}^n \to \{0,1\}$ be a DNF or the complement of a DNF of width at most $a \ge 1$.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Degree tail:} There is an absolute constant $C_1 > 0$ (specifically $C_1 = 80$ suffices) such that for every integer $r \ge 1$,
\begin{equation}
\label{eq:degree-tail}
\sum_{|S| > C_1 a r} \wh{g}(S)^2 \le 2^{-r}.
\end{equation}
\item \emph{Low-degree $\ell_1$-sum:} For every integer $t \ge 0$,
\begin{equation}
\label{eq:l1-sum}
\sum_{|S| \le t} |\wh{g}(S)| \le 2(20a)^t.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\rho = (R, z)$ be a $p$-random restriction with $p = \frac{1}{20a}$.

For (1), any function computable by a decision tree of depth $< r$ has Fourier degree $< r$. Hence whenever $\sum_{A \subseteq R : |A| \ge r} \wh{g_\rho}(A)^2 > 0$, we must have $\DT(g_\rho) \ge r$. Since $\|g_\rho\|_2^2 \le 1$, Lemma~\ref{lem:switching} gives
\[
\E_\rho\Big[\sum_{A \subseteq R : |A| \ge r} \wh{g_\rho}(A)^2\Big] \le \Pr_\rho\big[\DT(g_\rho) \ge r\big] \le 4^{-r}.
\]
On the other hand, by Lemma~\ref{lem:fourier-marginal}, averaging first over $z$ and then over $R$ rewrites the left-hand side as $\sum_{S \subseteq [n]} \wh{g}(S)^2 \Pr_R[|S \cap R| \ge r] = \sum_{S} \wh{g}(S)^2 \Pr[\Bin(|S|, p) \ge r]$. Whenever $|S| > 80ar = 4r/p$, the binomial mean $\mu_S = |S|p > 4r \ge 4$, so the multiplicative Chernoff bound gives $\Pr[\Bin(|S|, p) < r] \le \Pr[\Bin(|S|, p) \le \mu_S/4] \le \exp(-\frac{1}{2}(3/4)^2 \mu_S) < e^{-9r/8} < 1/2$, meaning $\Pr[\Bin(|S|, p) \ge r] \ge 1/2$. Therefore $\frac{1}{2}\sum_{|S| > 80ar} \wh{g}(S)^2 \le 4^{-r} \le \frac{1}{2}\cdot 2^{-r}$, proving~\eqref{eq:degree-tail} with $C_1 = 80$.

For (2), observe first that for any fixed $R \subseteq [n]$ and any $S \subseteq R$, setting $A = S$ and taking $\E_z$ in~\eqref{eq:restricted-coeff} yields $\wh{g}(S) = \E_z[\wh{g_{R,z}}(S)]$, so $|\wh{g}(S)| \le \E_z|\wh{g_{R,z}}(S)|$ by Jensen's inequality. Averaging over $R$ (where $\Pr_R[S \subseteq R] = p^{|S|}$) gives
\[
\sum_{S \subseteq [n]} p^{|S|}|\wh{g}(S)| = \E_R\Big[\sum_{S \subseteq R} |\wh{g}(S)|\Big] \le \E_\rho\big[\|\wh{g_\rho}\|_1\big].
\]
Now fix any $\rho$ and let $d = \DT(g_\rho)$. A depth-$d$ decision tree for $g_\rho : \{-1,1\}^R \to \{0,1\}$ partitions $\{-1,1\}^R$ into at most $2^d$ disjoint leaf subcubes; each accepting leaf indicator $\ind_C(y) = 2^{-|C|}\prod_{v \in C}(1 \pm y_v)$ has Fourier $\ell_1$-norm $2^{-|C|}\cdot 2^{|C|} = 1$, so the triangle inequality gives $\|\wh{g_\rho}\|_1 \le 2^{\DT(g_\rho)}$. Using the integer telescoping identity $2^d = 1 + \sum_{j=1}^d (2^j - 2^{j-1}) = 1 + \sum_{j \ge 1} 2^{j-1}\ind_{\{d \ge j\}}$ and Lemma~\ref{lem:switching},
\[
\E_\rho\big[\|\wh{g_\rho}\|_1\big] \le \E_\rho\big[2^{\DT(g_\rho)}\big] = 1 + \sum_{j=1}^\infty 2^{j-1}\Pr_\rho\big[\DT(g_\rho) \ge j\big] \le 1 + \sum_{j=1}^\infty 2^{j-1} 4^{-j} = 1 + 1 = 2.
\]
Since $p = \frac{1}{20a} \le 1$, every $|S| \le t$ satisfies $p^t \le p^{|S|}$, so $p^t \sum_{|S| \le t} |\wh{g}(S)| \le 2$, which is~\eqref{eq:l1-sum}.
\end{proof}

\begin{remark}[A Self-Contained Switching Bound with Weaker Constants]
\label{rem:switching-elementary}
Lemma~\ref{lem:switching} can be replaced by the following elementary bound, at the price of absolute constants only: \emph{for $p \le \frac{1}{128a}$ and every $j \ge 1$, $\Pr_\rho[\DT(g_\rho) \ge j] \le 4^{-j}$.} Using it with $p = \frac{1}{128a}$ in the proof of Lemma~\ref{lem:fourier-switching} changes $C_1 = 80$ to $C_1 = 512$ and $20a$ to $128a$, and nothing else in this paper depends on these constants.

Fix an order on the terms of the DNF and on the literals of each term. Given $\rho$, build a decision tree for $g_\rho$ as follows: if some term is satisfied by the bits fixed so far, output $1$; if every term is falsified, output $0$; otherwise take the first term that is not falsified, query \emph{all} of its free variables as one block (even if an early answer already falsifies the term), and recurse on each outcome. Let $D_\rho$ be the depth of this tree, so $\DT(g_\rho) \le D_\rho$; for the complement of a DNF exchange the leaf labels. Suppose $D_\rho \ge j$, take the lexicographically first path making at least $j$ queries, and cut it at the end of the block containing its $j$-th query, after $l \ge j$ queries. Let $\rho'$ be obtained from $\rho$ by fixing each queried variable to the value that \emph{satisfies} the term in whose block it was queried, and record for each queried variable its position within that term, whether it ends its block, and the answer along the path; there are at most $(4a)^l$ possible records.

The map $\rho \mapsto (\rho', \text{record})$ is injective. Indeed, the term of the first block is the first term not falsified by $\rho'$: earlier terms were already falsified by $\rho$, and this term is satisfied by $\rho'$. The record then identifies the variables of the first block and their path answers. After those variables are reset to their path answers, the term of the second block is again the first term not falsified, and so on. Finally, freeing all recorded variables recovers $\rho$. Each queried variable is free in $\rho$ (probability $p$) and fixed to a prescribed value in $\rho'$ (probability $\frac{1-p}{2}$), so $\Pr[\rho] = \big(\frac{2p}{1-p}\big)^l\Pr[\rho']$, and summing over images and records gives
\[
\Pr_\rho[D_\rho \ge j] \le \sum_{l \ge j}\Big(\frac{8ap}{1-p}\Big)^l \le \sum_{l \ge j} 8^{-l} \le 4^{-j}.
\]
The same block-query tree and encoding reappear, with a pseudorandom choice of the free set, in Section~\ref{subsec:counting-search}.
\end{remark}

\subsection{Bounded-Overlap Term Graphs and Greedy Coloring}
\label{subsec:prelim-coloring}

Given a DNF $G = \bigvee_{i=1}^m T_i$ of consistent nonempty terms, define its \emph{term intersection graph} $\mathcal{G}(G)$ on vertex set $[m]$ by placing an undirected edge $i \sim j$ ($i \ne j$) whenever $V_i \cap V_j \ne \emptyset$ (regardless of whether $T_i$ and $T_j$ agree or conflict in sign on $V_i \cap V_j$). If $G$ has width at most $w$ and read at most $k$, then each term $T_i$ contains at most $w$ variables, each variable appears in at most $k - 1$ other terms, and hence every closed neighborhood $\{i\} \cup \{j : j \sim i\}$ in $\mathcal{G}(G)$ has size at most $1 + w(k-1) \le 1 + wk$.

In general, an $m$-term DNF can have total term weight $\sum_{i=1}^m p_i$ as large as $\Omega(m)$ even when $\Pr[G = 0]$ is bounded away from zero (for instance, if many terms share a common variable forced false). Bounded closed-neighborhood size $D$ rules this out:

\begin{lemma}[Bounded-Overlap Total Weight Bound]
\label{lem:greedy-coloring}
Let $G = \bigvee_{i=1}^m T_i$ be a DNF of consistent terms whose intersection graph $\mathcal{G}(G)$ has closed neighborhoods of size at most $D \ge 1$. If $\Pr[G(x) = 0] > \eta$ for some $\eta \in (0, 1)$, then
\begin{equation}
\label{eq:greedy-weight}
\sum_{i=1}^m p_i \le D \ln(1/\eta).
\end{equation}
\end{lemma}

\begin{proof}
Because $\mathcal{G}(G)$ has maximum degree at most $D - 1$, a greedy vertex coloring partitions $[m]$ into at most $D$ independent sets (color classes) $\mathcal{C}_1, \dots, \mathcal{C}_D$. Within any single color class $\mathcal{C}_c$, the terms $\{T_i\}_{i \in \mathcal{C}_c}$ have pairwise disjoint variable supports $V_i$, so the events $\{T_i(x) = 1\}_{i \in \mathcal{C}_c}$ are mutually independent. Since $G(x) = 0$ requires every term in $\mathcal{C}_c$ to fail simultaneously, $1 - y \le e^{-y}$ gives
\[
\eta < \Pr[G(x) = 0] \le \Pr\Big[\bigwedge_{i \in \mathcal{C}_c} (T_i(x) = 0)\Big] = \prod_{i \in \mathcal{C}_c} (1 - p_i) \le \exp\!\Big(-\sum_{i \in \mathcal{C}_c} p_i\Big),
\]
so $\sum_{i \in \mathcal{C}_c} p_i < \ln(1/\eta)$. Summing over $c = 1, \dots, D$ yields~\eqref{eq:greedy-weight}.
\end{proof}

\subsection{First-Hit Moments, DNF Compression, and Sparsification with One Error Event}
\label{subsec:toolkit-firsthit}

Now suppose that a DNF has unrestricted read ($k = m$), so that Lemma~\ref{lem:greedy-coloring} gives no nontrivial bound on $\sum_i p_i$, but every term has small width $d$. Even at width $d$, $\sum_{i=1}^m p_i$ can be arbitrarily large (take $m$ distinct width-$d$ terms on $n \gg d$ variables, giving $\sum_i p_i = m 2^{-d}$). However, if we fix any ordering $T_1, \dots, T_m$ of the terms and ask for the event $A_i$ that $T_i$ is the \emph{first} satisfied term in the list,
\[
A_i := \big\{x \in \{-1,1\}^n : T_i(x) = 1 \text{ and } T_1(x) = \dots = T_{i-1}(x) = 0\big\}, \qquad a_i := \mu(A_i) = \Pr[A_i],
\]
then the first-hit events $A_1, \dots, A_m$ are pairwise disjoint, so $\sum_{i=1}^m a_i = \mu(\bigvee_{i=1}^m T_i) \le 1$. Lovett, Wu, and Zhang \cite{LWZ20} showed that for width-$d$ terms, not only does $\sum_i a_i \le 1$ hold, but every fractional power sum $\sum_i a_i^\beta$ ($0 < \beta < 1$) is bounded in terms of $d$ and $\beta$ alone, independently of $m$ and $n$.

We give a self-contained induction-and-encoding proof of this inequality with explicit constants, following the useful-index method of \cite{LWZ20}, and then derive from it both the short-DNF compression bound needed in Section~\ref{sec:halves} and the sparsification lemma needed for our local sampler in Section~\ref{sec:counting}.

\begin{lemma}[First-Hit Fractional Moment Bound, after {\cite{LWZ20}}]
\label{lem:first-hit}
Let $T_1, \dots, T_m$ be any ordered list of consistent terms of width at most $d \ge 1$ on $\{-1,1\}^n$, and let $a_i = \Pr[A_i]$ be the probability that $T_i$ is the first satisfied term. For every $0 < \beta < 1$,
\begin{equation}
\label{eq:first-hit}
\sum_{i=1}^m a_i^\beta \le \left(1 + \frac{2(1-\beta)}{\beta}\right)^d \le \left(\frac{2}{\beta}\right)^d.
\end{equation}
\end{lemma}

\begin{proof}
Draw a mild random restriction $\sigma = (J, z)$ by fixing each coordinate $v \in [n]$ independently with probability $\beta$ (placing $v$ in the \emph{fixed} set $J$, and leaving $\overline{J} = [n] \setminus J$ free) to an independent uniform sign $z_v \in \{-1,1\}$. In this proof $J$ denotes the \emph{fixed} coordinates ($\E|J| = \beta n$). Call index $i \in [m]$ \emph{useful} for $\sigma = (J, z)$ if there exists at least one full assignment $x \in A_i$ extending $z$ (i.e., $z \in \pi_J(A_i)$, where $\pi_J : \{-1,1\}^n \to \{-1,1\}^J$ is projection onto $J$). We bound $\sum_{i=1}^m \Pr_\sigma[i \text{ is useful}]$ from below and above.

\smallskip\noindent\emph{Step 1: Lower bound by induction on the dimension.}
We claim that for \emph{every} set $A \subseteq \{-1,1\}^n$ of mass $a = \Pr[A]$, the probability over $\sigma = (J, z)$ that $z$ extends to a point of $A$ is at least $a^\beta$ (reading $0^\beta = 0$). Applied to $A = A_i$ this gives $\Pr_\sigma[i \text{ is useful}] \ge a_i^\beta$. The claim is immediate for $n = 0$ and for $a = 0$. For $n \ge 1$ and $a > 0$, slice $A$ on the last coordinate into $A_{+}, A_{-} \subseteq \{-1,1\}^{n-1}$ with masses $a_+, a_-$, so that $a = (a_+ + a_-)/2$, and let $\bar a = \max(a_+, a_-) > 0$. If the last coordinate is left free (probability $1 - \beta$), it suffices that the rest of $\sigma$ extends to the heavier slice; if it is fixed to a uniform sign $y$ (probability $\beta$), the rest of $\sigma$ must extend to $A_y$. By induction, and then using $t^\beta \ge t$ and the tangent bound $t^\beta \le 1 - \beta + \beta t$ for $t \in [0,1]$,
\[
\Pr_\sigma[z \text{ extends to } A] \ge (1 - \beta)\bar a^\beta + \beta\,\frac{a_+^\beta + a_-^\beta}{2} \ge \bar a^\beta\Big(1 - \beta + \beta\,\frac{a}{\bar a}\Big) \ge \bar a^\beta\Big(\frac{a}{\bar a}\Big)^\beta = a^\beta.
\]

\smallskip\noindent\emph{Step 2: Upper bound via injective mask encoding.}
Fix in advance an ordering of the $|T_i| \le d$ literals within each term $T_i$ (indexed by $\{1, \dots, |T_i|\} \subseteq [d]$). Given a pair $(\sigma, i)$ where $i$ is useful for $\sigma = (J, z)$, no literal of $T_i$ can be falsified by $\sigma$. Let $M \subseteq [d]$ record the positions within $T_i$ of the literals of $T_i$ whose variables are currently \emph{free} (outside $J$), and form a new restriction $\sigma' = (J', z')$ by adding those $|M|$ coordinates to $J$ and fixing them to the unique signs satisfying $T_i$.

We claim that the encoding $(\sigma, i) \mapsto (\sigma', M)$ is \emph{injective}. Indeed, because $i$ was useful for $\sigma$, there exists a witnessing completion $x \in A_i$ extending $\sigma$. Since $x \in A_i$, $x$ satisfies $T_i$---so $x$ also extends $\sigma'$---and $x$ falsifies every earlier term $T_1, \dots, T_{i-1}$, which implies that none of $T_1, \dots, T_{i-1}$ can be forced true by $\sigma'$. On the other hand, $T_i$ \emph{is} forced true by $\sigma'$ by construction. Thus $i$ is uniquely recovered from $\sigma'$ alone as the \emph{first index in $[m]$ whose term is forced true by $\sigma'$}. Once $i$ is recovered, the mask $M \subseteq [d]$ specifies which positions of $T_i$ were newly fixed, and freeing those coordinates uniquely recovers $\sigma$.

Finally, compare probabilities under the $\beta$-restriction law: each of the $|M|$ newly fixed coordinates had probability $1 - \beta$ under $\sigma$ (free) and has probability $\beta/2$ under $\sigma'$ (fixed to a prescribed sign), while all other coordinates are unchanged, so
\[
\Pr[\sigma] = \left(\frac{2(1-\beta)}{\beta}\right)^{|M|} \Pr[\sigma'].
\]
For each fixed mask $M \subseteq [d]$, injectivity implies that as $(\sigma, i)$ varies over all useful pairs producing mask $M$, the resulting restrictions $\sigma'$ are distinct, so their probabilities sum to at most $1$. Summing over all $M \subseteq [d]$ gives
\begin{align*}
\sum_{i=1}^m a_i^\beta \le \sum_{i=1}^m \Pr_\sigma[i \text{ is useful}]
&= \sum_{M \subseteq [d]} \left(\frac{2(1-\beta)}{\beta}\right)^{|M|} \sum_{(\sigma, i) \mapsto (\sigma', M)} \Pr[\sigma'] \\
&\le \sum_{M \subseteq [d]} \left(\frac{2(1-\beta)}{\beta}\right)^{|M|} = \left(1 + \frac{2(1-\beta)}{\beta}\right)^d.
\end{align*}
Since $1 + \frac{2(1-\beta)}{\beta} = \frac{2 - \beta}{\beta} \le \frac{2}{\beta}$, this proves~\eqref{eq:first-hit}.
\end{proof}

Thresholding on the first-hit probabilities $a_i$ yields Lovett--Wu--Zhang's one-sided DNF compression theorem, while greedy accumulation of conditionally heavy terms yields a short sublist that reproduces the first-hit index of the whole list outside a single small error event:

\begin{corollary}[One-Sided First-Hit DNF Compression {\cite[Corollary 1.5]{LWZ20}}]
\label{cor:dnf-compression}
Let $H_0$ be any width-$d$ DNF ($d \ge 1$) on $\{-1,1\}^n$, and let $\delta = 2^{-r}$ with $r \ge 1$. There exists a sub-DNF $\wt{H}_0$ formed by retaining a subset of at most $2^{O(d\log(2 + r/d))}$ terms of $H_0$ such that $\wt{H}_0(x) \le H_0(x)$ everywhere and $\|H_0 - \wt{H}_0\|_2^2 = \Pr[H_0(x) = 1, \wt{H}_0(x) = 0] \le \delta$.
\end{corollary}

\begin{proof}
Order the consistent terms of $H_0$ arbitrarily and let $a_i = \Pr[A_i]$ be their first-hit probabilities. For $\beta \in (0,1)$, put $K_\beta = (2/\beta)^d$ and $\theta = (\delta / K_\beta)^{1/(1-\beta)}$, and retain only those terms $T_i$ with $a_i \ge \theta$ to form $\wt{H}_0$. Whenever $H_0(x) = 1$ and $\wt{H}_0(x) = 0$, the first term $T_i$ of $H_0$ satisfied by $x$ must have been discarded ($a_i < \theta$). By Lemma~\ref{lem:first-hit},
\[
\Pr[H_0 = 1, \wt{H}_0 = 0] \le \sum_{i : a_i < \theta} a_i \le \theta^{1-\beta} \sum_{i} a_i^\beta \le \theta^{1-\beta} K_\beta = \delta.
\]
Meanwhile, the number of retained terms is at most $\theta^{-\beta} \sum_{i : a_i \ge \theta} a_i^\beta \le K_\beta \theta^{-\beta} = K_\beta^{1/(1-\beta)} \delta^{-\beta/(1-\beta)}$. Choosing $\beta = \frac{d}{2d + r} \in (0, 1/2)$ gives $1 - \beta > 1/2$ and logarithm at most
\[
\frac{d\log(2/\beta) + \beta r}{1 - \beta} \le 2\Big(d\log\big(4 + \tfrac{2r}{d}\big) + d\Big) = O\big(d\log(2 + r/d)\big). \qedhere
\]
\end{proof}

For an ordered list $T_1, \dots, T_m$ of consistent terms, write $Y(x) \in [m] \cup \{\bot\}$ for its \emph{first-hit index}: the least $i$ with $T_i(x) = 1$, or $\bot$ if no term is satisfied. For a sublist $I \subseteq [m]$ (keeping the original order and the original indices) write $Y_I(x)$ for the least $i \in I$ with $T_i(x) = 1$, or $\bot$.

\begin{lemma}[Sparsification with a Single Error Event]
\label{lem:error-event}
Let $d \ge 1$, $0 < \beta < 1$, $0 < \eta < 1$, and $K_\beta = (2/\beta)^d$. For every ordered list $T_1, \dots, T_m$ of consistent terms of width at most $d$ on $\{-1,1\}^n$, there exist a sublist $I \subseteq [m]$ with $|I| \le K_\beta (2^d/\eta)^\beta$ and an event $B \subseteq \{-1,1\}^n$ such that
\begin{equation}
\label{eq:error-event}
Y(x) = Y_I(x) \quad \text{for every } x \notin B, \qquad \text{and} \qquad \Pr[B] \le K_\beta\,\eta^{1-\beta}.
\end{equation}
Moreover $B$ is determined by the ordered sublist $(T_i)_{i \in I}$ together with $d$ and $\eta$, with no reference to the discarded terms, and both $B$ and $Y_I$ depend only on the variables $J_0 = \bigcup_{i \in I} V_i$.
\end{lemma}

\begin{proof}
Scan the list in order, and keep $T_i$ exactly when $\Pr[G = 0 \mid T_i = 1] > \eta$, where $G$ is the disjunction of the terms kept so far. Let $I$ be the set of kept indices, $T_{i_1}, \dots, T_{i_q}$ the kept terms in order, and $G^{(j)} = T_{i_1} \vee \dots \vee T_{i_j}$ for $0 \le j \le q$. Within the kept list, $T_{i_j}$ is the first satisfied term with probability $\Pr[T_{i_j} = 1]\Pr[G^{(j-1)} = 0 \mid T_{i_j} = 1] > 2^{-d}\eta$, so Lemma~\ref{lem:first-hit} gives $q\,(2^{-d}\eta)^\beta \le K_\beta$.

To define $B$, form an \emph{augmented} list: for each $1 \le j \le q$, insert immediately after $T_{i_j}$ the group $\mathcal{I}_j$ of all consistent terms $T'$ of width at most $d$ on the variables of $G^{(j)}$ that satisfy $\Pr[G^{(j)} = 0 \mid T' = 1] \le \eta$, allowing the empty term. Let $B$ be the event that the first satisfied term of the augmented list is an inserted one; this does not depend on the order within the groups, and it is determined by the kept list alone. An inserted term $T' \in \mathcal{I}_j$ is the first satisfied term of the augmented list with probability at most $\Pr[T' = 1, G^{(j)} = 0] \le \eta$. A single application of Lemma~\ref{lem:first-hit} to the augmented list, whose first-hit probabilities we denote $a'$, therefore gives
\[
\Pr[B] = \sum_{T' \text{ inserted}} a'_{T'} \le \eta^{1-\beta}\sum_{\text{all terms}} (a')^\beta \le K_\beta\,\eta^{1-\beta}.
\]

Finally let $x$ be a point with $Y(x) \ne Y_I(x)$. If $Y(x)$ were $\bot$ or a kept index, then $Y_I(x) = Y(x)$; so $Y(x) = i$ for a discarded term $T_i$. Let $j$ be the number of kept terms preceding $T_i$; then $j \ge 1$, because the first term of the list is always kept ($\eta < 1$). We have $G^{(j)}(x) = 0$ and, because $T_i$ was discarded, $\Pr[G^{(j)} = 0 \mid T_i = 1] \le \eta$. Let $T'$ be $T_i$ with its literals outside the variables of $G^{(j)}$ deleted. Since $G^{(j)}$ does not depend on the deleted variables, $\Pr[G^{(j)} = 0 \mid T' = 1] = \Pr[G^{(j)} = 0 \mid T_i = 1] \le \eta$, so $T' \in \mathcal{I}_j$, and $T'(x) = 1$. In the augmented list every kept term preceding the group $\mathcal{I}_j$ is false at $x$, while $T'$ is true, so the first satisfied term is an inserted one: $x \in B$.
\end{proof}

\begin{corollary}[Two-Sided Sandwich Sparsification]
\label{cor:sandwich}
In the setting of Lemma~\ref{lem:error-event}, let $G = \bigvee_{i \le m} T_i$ and $G_I = \bigvee_{i \in I} T_i$. Then
\[
G_I(x) \le G(x) \le G_I(x) \vee \ind_B(x) \quad \forall x \in \{-1,1\}^n, \qquad \Pr\big[G_I = 0,\ B\big] \le K_\beta\,\eta^{1-\beta},
\]
and both bounding functions depend only on $J_0$.
\end{corollary}

\begin{proof}
Outside $B$ we have $Y = Y_I$, and in particular $G = G_I$.
\end{proof}

Two features of Lemma~\ref{lem:error-event} will matter in Section~\ref{sec:counting}. First, it controls the first-hit \emph{index}, not just the value of the disjunction: a sample space on which a short list and its one error event behave as under the uniform distribution reproduces the whole first-hit law of the long list. (Sandwiching a DNF between two sparse approximators, as in Corollary~\ref{cor:sandwich} and in \cite{GMR13}, would need two tests per short list and would control only the value.) Second, the short list determines $B$, both depend \emph{only} on the small variable set $J_0$ of size $|J_0| \le d \cdot K_\beta(2^d/\eta)^\beta$, and the greedy scan is purely existential---our deterministic sampler enumerates all short lists on a reduced universe and constructs each error event directly from truth tables on $J_0$.

\subsection{Bounded-Read H\"older Integration and Explicit Small-Bias Fields}
\label{subsec:toolkit-holder-smallbias}

Our high-precision counting algorithms in Section~\ref{sec:counting} rely on two further elementary ingredients: a bit-by-bit H\"older inequality (a special case of Finner's inequality \cite{Fin92}) controlling moment generating functions of read-$k$ term sums without graph coloring, and a standard finite-field small-bias sample space fooling bounded-$\ell_1$ Fourier spectra.

\begin{lemma}[Bounded-Read Bit-by-Bit H\"older Inequality]
\label{lem:readk-holder}
Let $V_1, \dots, V_m \subseteq [n]$ be subsets such that each coordinate $v \in [n]$ belongs to at most $k \ge 1$ of the $V_i$, and let $f_i : \{-1,1\}^n \to \R_{\ge 0}$ be nonnegative functions such that each $f_i(x)$ depends only on $V_i$. Under uniform $x \sim \{-1,1\}^n$,
\begin{equation}
\label{eq:readk-holder}
\E\!\left[\prod_{i=1}^m f_i(x)\right] \le \prod_{i=1}^m \big(\E[f_i(x)^k]\big)^{1/k}.
\end{equation}
In particular, if $T_1, \dots, T_m$ are $\{0,1\}$-valued functions with $T_i$ depending only on $V_i$ (for instance, consistent conjunctions of read at most $k$), and $p_i = \E[T_i]$, $S = \sum_{i=1}^m p_i$, and $X = \sum_{i=1}^m T_i$, then:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item $\Pr[X = 0] = \E[\prod_{i=1}^m (1 - T_i)] \le \prod_{i=1}^m (1 - p_i)^{1/k} \le e^{-S/k}$;
\item $\E[2^{X/k}] = \E[\prod_{i=1}^m 2^{T_i/k}] \le \prod_{i=1}^m (1 + p_i)^{1/k} \le e^{S/k}$;
\item for $q = \frac{k}{k+1}$, $\E[q^{-X}] = \E[\prod_{i=1}^m q^{-T_i}] \le \prod_{i=1}^m \big(1 + (q^{-k} - 1)p_i\big)^{1/k} \le \exp\!\big((q^{-k} - 1)S/k\big) \le e^{2S/k}$;
\item more generally, for every $\theta \ge 0$, $\E[e^{\theta X}] \le \prod_{i=1}^m \big(1 + (e^{k\theta} - 1)p_i\big)^{1/k} \le \exp\!\big((e^{k\theta} - 1)S/k\big)$;
\item $\E[\prod_{i=1}^m T_i] \le \prod_{i=1}^m p_i^{1/k}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Integrate one coordinate $x_v$ ($v = 1, \dots, n$) at a time. At step $v$, at most $k$ current factors depend on $x_v$; pad with constant-$1$ factors if fewer than $k$ participate. Generalized H\"older's inequality over $x_v \sim \{-1,1\}$ ($\E_{x_v}[g_1 \cdots g_k] \le \prod_{r=1}^k (\E_{x_v}[g_r^k])^{1/k}$) replaces each participating factor $f_i$ by its conditional $k$-norm $(\E_{x_v}[f_i^k])^{1/k}$, leaving non-participating factors untouched. After integrating all $n$ coordinates, every factor $f_i$ has been integrated over $V_i$ (and left unchanged on $[n] \setminus V_i$), yielding~\eqref{eq:readk-holder}. Claims~(1)--(5) apply~\eqref{eq:readk-holder} to $f_i = 1 - T_i$ (where $f_i^k = 1 - T_i$), $f_i = 2^{T_i/k}$ (where $f_i^k = 1 + T_i$), $f_i = q^{-T_i}$ (where $f_i^k = 1 + (q^{-k} - 1)T_i$ and $q^{-k} = (1 + 1/k)^k \le e < 3$), $f_i = e^{\theta T_i}$ (where $f_i^k = 1 + (e^{k\theta} - 1)T_i$), and $f_i = T_i$ (where $f_i^k = T_i$).
\end{proof}

\begin{lemma}[Explicit Finite-Field Small-Bias Sample Space {\cite{AGHP92}}]
\label{lem:small-bias}
Given $n \ge 1$ and $0 < \eta \le 1$, let $Q = 2^q$ be the least power of two with $Q \ge 2(n + 1)/\eta$. One can deterministically construct $\F_Q$ (by trial division for an irreducible polynomial of degree $q$ over $\F_2$) and enumerate a multiset $\mathcal{D}_\eta \subseteq \{-1,1\}^n$ of size $Q^2 = O((n/\eta)^2)$ in time $\mathrm{poly}(n, 1/\eta)$ such that $|\E_{x \sim \mathcal{D}_\eta}[\chi_S(x)]| \le \eta$ for every nonempty $S \subseteq [n]$. Consequently, for every function $g : \{-1,1\}^n \to \R$ with $\|\wh{g}\|_1 := \sum_{S \subseteq [n]} |\wh{g}(S)|$,
\[
\big|\E_{x \sim \mathcal{D}_\eta}[g(x)] - \E_{x \sim \{-1,1\}^n}[g(x)]\big| \le \eta \sum_{S \ne \emptyset} |\wh{g}(S)| \le \eta\,\|\wh{g}\|_1.
\]
\end{lemma}

\begin{proof}
Identify $\F_Q \cong \F_2^q$ as an $\F_2$-vector space. For independent uniform $u, v \in \F_Q$, output $x_j(u, v) = (-1)^{\langle u,\, v^{j-1}\rangle_{\F_2}}$ for $j \in [n]$. For any nonempty $S \subseteq [n]$, $\chi_S(x(u, v)) = (-1)^{\langle u,\, P_S(v)\rangle_{\F_2}}$ where $P_S(v) = \sum_{j \in S} v^{j-1}$ is a nonzero polynomial over $\F_Q$ of degree at most $n - 1$. For any fixed $v$ with $P_S(v) \ne 0$, $\langle u, P_S(v)\rangle_{\F_2}$ is unbiased over uniform $u \in \F_Q$, contributing $0$; meanwhile $P_S(v) = 0$ holds for at most $n - 1$ roots $v \in \F_Q$, so $|\E_{u,v}[\chi_S(x(u,v))]| \le (n - 1)/Q < \eta$. Expanding $g = \sum_S \wh{g}(S)\chi_S$ and applying the triangle inequality gives the $\ell_1$ bound.
\end{proof}

\section{Read-$k$ Fourier Concentration and Entropy via Random Restrictions}
\label{sec:halves}

This section proves Theorem~\ref{thm:main-halves} and Corollary~\ref{cor:main-learning}, together with Theorems~\ref{thm:main-extensions} and~\ref{thm:main-entropy}. Section~\ref{subsec:local-witnesses} then gives a separate algebraic proof of Theorem~\ref{thm:main-local} based on local witnesses.

\subsection{Setup, Short/Long Split, and Two-Half Covering}
\label{subsec:halves-setup}

Let $F$ be a read-$k$ DNF of at most $s \ge 2$ terms on $\{-1,1\}^n$, and let $0 < \epsilon \le 1/2$. Set
\[
r = \lceil \log(1024/\epsilon) \rceil \ge 11, \qquad w = r + \lceil \log s \rceil \ge r, \qquad \delta = 2^{-r} \le \frac{\epsilon}{1024}.
\]
Discard all terms of $F$ wider than $w$ (along with contradictory or duplicate terms) to obtain a width-$w$, read-$k$ DNF $G$, and write $g = 1 - G : \{-1,1\}^n \to \{0,1\}$. Since $0 \le F(x) - G(x) \le 1$, and since $2^{-w} \le 2^{-r}/s$ by the choice of $w$, we have
\[
\|F - G\|_2^2 = \E[F - G] \le \sum_{i : |V_i| > w} 2^{-|V_i|} < s 2^{-w} \le \delta.
\]

Throughout this section, for a DNF $G$ and a width threshold $h \ge 1$, call a term $T_i$ of $G$ \emph{short} if $|V_i| \le h$ (so $p_i \ge 2^{-h}$), and \emph{long} if $|V_i| > h$. The main step in the proof of Theorem~\ref{thm:main-halves} is the following structural cover statement for the spectral measure $\mathcal{W}_g$:

\begin{proposition}[Original-Support Cover of Fourier Frequencies]
\label{prop:halves-cover}
There exists an absolute constant $C > 0$ such that the following holds. Let $G$ be a DNF of width at most $w$ and read at most $k$, let $g = 1 - G$, let $1 \le r \le w$ be an integer, and put
\[
\delta = 2^{-r}, \qquad D := 1 + wk, \qquad h := \lceil 128 \log(2D) \rceil.
\]
Then the $\mathcal{W}_g$-mass of frequencies $S \subseteq [n]$ for which \emph{no} union $U = \bigcup_{j \in J} V_j$ of at most $2r$ term supports of $G$ ($|J| \le 2r$, allowing $J = \emptyset$) satisfies
\begin{equation}
\label{eq:halves-cover}
|S \setminus U| \le C h r
\end{equation}
is at most $4\delta$.
\end{proposition}

The proof occupies Sections~\ref{subsec:halves-attached}--\ref{subsec:halves-sparsity}. It uses the read and width of $G$ only through four numerical conditions, which we isolate now because the extension to added short DNFs (Theorem~\ref{thm:main-extensions}) will verify them in a slightly different way. Given a DNF $G$ of consistent terms, an integer $D \ge 2$, and a threshold $h$, consider:
\begin{enumerate}[label=(A\arabic*),leftmargin=3em]
\item $h \ge 128\log(2D)$;
\item every long term shares a variable with at most $D - 1$ other long terms;
\item $\sum_{i \text{ long}} p_i \le D^2$;
\item at most $2^h D^3$ long terms share a variable with some short term.
\end{enumerate}

\begin{lemma}[The Conditions Hold for Bounded Read]
\label{lem:halves-conditions}
In the setting of Proposition~\ref{prop:halves-cover}, if $\E[g] > \delta$ then \textup{(A1)--(A4)} hold for $G$ with $D = 1 + wk$ and $h = \lceil 128\log(2D)\rceil$.
\end{lemma}

\begin{proof}
(A1) is the definition of $h$, and (A2) holds because every closed neighborhood of the term intersection graph $\mathcal{G}(G)$ has size at most $1 + wk = D$. Since $\Pr[G = 0] = \E[g] > \delta = 2^{-r}$ and $r\ln 2 < r \le w < D$, Lemma~\ref{lem:greedy-coloring} gives
\begin{equation}
\label{eq:halves-total-weight}
\sum_{i} p_i \le D \ln(1/\delta) = (r \ln 2) D \le D^2,
\end{equation}
which is (A3). Every short term has $p_i \ge 2^{-h}$, so by~\eqref{eq:halves-total-weight} there are at most $2^h D^2$ short terms; each shares a variable with at most $D - 1$ other terms, which gives (A4).
\end{proof}

Draw a \emph{random half-restriction} $\rho = (R, z)$ by including each coordinate $v \in [n]$ in $R$ independently with probability $1/2$ and fixing $\overline{R} = [n] \setminus R$ uniformly to $z \sim \{-1,1\}^{\overline{R}}$. A term $T_i$ \emph{syntactically survives} $\rho$ if no literal of $T_i$ lying in $\overline{R}$ is falsified by $z$.

\begin{lemma}[Syntactic Survival Decay]
\label{lem:survival-decay}
Let $\mathcal{L}$ be any specified collection of consistent terms and let $W \subseteq \bigcup_{T \in \mathcal{L}} \vars(T)$ be a set of $m$ coordinates. Under a random half-restriction $\rho = (R, z)$, the probability that no term of $\mathcal{L}$ has a literal on a coordinate of $W$ falsified by $\rho$ is at most $(3/4)^m$, and this event depends only on the restriction of $\rho$ to $W$. In particular, all terms in $\mathcal{L}$ syntactically survive simultaneously with probability at most $(3/4)^{|\bigcup_{T \in \mathcal{L}} \vars(T)|}$.
\end{lemma}

\begin{proof}
For each coordinate $v \in W$, choose one term $T^{(v)} \in \mathcal{L}$ containing $v$ (this remains valid even if different terms in $\mathcal{L}$ carry opposite signs on $v$). Coordinate $v$ falsifies $T^{(v)}$ whenever $v \in \overline{R}$ (probability $1/2$) and $z_v$ takes the sign opposite to $T^{(v)}$'s literal on $v$ (probability $1/2$), an event of probability $1/4$. Since $\rho$ acts independently across $v \in W$, all $v \in W$ avoid falsification with probability at most $(3/4)^m$.
\end{proof}

\subsection{Connected Components and Greedy Anchors}
\label{subsec:halves-attached}

For a fixed restriction $\rho = (R, z)$, consider the list of \emph{syntactically surviving long terms} of $G$ (working with this syntactic list even if the restricted DNF happens to simplify to a constant). Form the induced intersection graph $\mathcal{G}_\rho$ on these surviving long terms using their \emph{full original supports} $V_i \subseteq [n]$, including fixed coordinates in $\overline{R}$. Because edges of $\mathcal{G}_\rho$ record original-support overlap $V_i \cap V_j \ne \emptyset$, distinct connected components of $\mathcal{G}_\rho$ have \emph{pairwise disjoint original variable supports}. Write $V(C) = \bigcup_{i \in C} V_i$ for the support of a component $C$.

We classify each connected component $C$ of $\mathcal{G}_\rho$ along two axes:
\begin{itemize}[leftmargin=2em]
\item $C$ is \emph{attached} if some member $T_i \in C$ shares a variable ($V_i \cap V_j \ne \emptyset$) with some \emph{original} short term $T_j$ of $G$ (whether or not $T_j$ survived $\rho$), and \emph{detached} otherwise. Every detached component has original variables disjoint from all short terms and from all other components of $\mathcal{G}_\rho$.
\item $C$ is \emph{large} if it contains at least one term of original width $|V_i| > 8h$, and \emph{small} otherwise (every term in a small component has width $\le 8h$; we leave small components uncovered).
\end{itemize}

\paragraph{The Greedy Distance-Two Anchor Construction.}
Given a large component $C$ of $\mathcal{G}_\rho$ and a specified starting term (``root'') $T_{i_1} \in C$, we build an ordered list of \emph{anchors} $(i_1, i_2, \dots, i_t)$ in $C$ as follows. Write $U_u = \bigcup_{q=1}^u V_{i_q}$ for the union of the original supports of the first $u$ anchors. While there exists a member $T_j \in C$ with $|V_j \setminus U_u| > h$, take a shortest path in $\mathcal{G}_\rho$ from $\{i_1, \dots, i_u\}$ to $\{j \in C : |V_j \setminus U_u| > h\}$, breaking ties deterministically (say lexicographically by term indices), and append its endpoint as the next anchor $i_{u+1}$.

\begin{lemma}[Properties of Greedy Anchors]
\label{lem:greedy-anchors}
In any run of the greedy anchor construction on a large component $C$ starting from root $i_1 \in C$:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Distance at most two:} Every non-root anchor $i_{u+1}$ ($u \ge 1$) lies at graph distance $1$ or $2$ in $\mathcal{G}_\rho$ from $\{i_1, \dots, i_u\}$.
\item \emph{Fresh variables:} Every non-root anchor $i_{u+1}$ contributes $|V_{i_{u+1}} \setminus U_u| > h$ fresh variables outside $U_u$ (while the root $i_1$ is a long term and has $|V_{i_1}| > h$). In particular the first $m$ anchors span more than $mh$ variables, of which more than $(m - 1)h$ lie outside $V_{i_1}$.
\item \emph{Completion and size:} At termination (say at length $t$), every $T_j \in C$ satisfies $|V_j \setminus U_t| \le h$, and the completed union satisfies $|U_t| > 7h$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), consider the predecessor $v$ of $i_{u+1}$ on the chosen shortest path in $\mathcal{G}_\rho$ from $\{i_1, \dots, i_u\}$ to $i_{u+1}$. If $v \in \{i_1, \dots, i_u\}$, the distance is $1$. Otherwise $v$ lies strictly closer to $\{i_1, \dots, i_u\}$ than $i_{u+1}$, so by minimality of the path $|V_v \setminus U_u| \le h$. Because $v \in C$ is a long term ($|V_v| > h$), we must have $V_v \cap U_u \ne \emptyset$, meaning $v$ is adjacent in $\mathcal{G}_\rho$ to some anchor in $\{i_1, \dots, i_u\}$. Thus $i_{u+1}$ has distance at most $2$ from $\{i_1, \dots, i_u\}$.

Part (2) holds by the stopping rule $|V_{i_{u+1}} \setminus U_u| > h$ and induction on $m$. For (3), termination means $|V_j \setminus U_t| \le h$ for all $j \in C$; since $C$ is large, some $j^* \in C$ has $|V_{j^*}| > 8h$, forcing $|U_t| \ge |V_{j^*}| - |V_{j^*} \setminus U_t| > 8h - h = 7h$.
\end{proof}

For each large component $C$ we now fix one run and write $m_C \ge 1$ for its length:
\begin{itemize}[leftmargin=2em]
\item if $C$ is \emph{attached}, the root is the smallest-index member of $C$ sharing a variable with an original short term, and $m_C$ is the length of the completed run from this root;
\item if $C$ is \emph{detached}, $m_C$ is the \emph{minimum} length of a completed run over all possible roots $i_1 \in C$, and the root is the smallest-index minimizer.
\end{itemize}
Let $U_*(\rho) \subseteq [n]$ be the union of the original supports of all anchors of these chosen runs, over all large components of $\mathcal{G}_\rho$.

\subsection{One Weighted Moment for the Number of Anchors}
\label{subsec:halves-detached}

A frequency $A \subseteq R$ of the restricted function $g_\rho$ does not need every anchor in $U_*(\rho)$: a large detached component whose support misses $A$ can be dropped from the cover without uncovering anything. Accordingly, for $A \subseteq R$ define the number of anchors that $A$ \emph{needs},
\[
Z_\rho(A) := \sum_{\substack{C \text{ large,} \\ \text{attached}}} m_C \;+ \sum_{\substack{C \text{ large, detached,} \\ V(C) \cap A \ne \emptyset}} m_C.
\]
Attached components cannot be dropped, since they interact with the short terms; but there are few of them, because each must start next to one of the few short terms. Detached components can be numerous, but then $g_\rho$ factors across them, and a frequency meeting many of them is rare. The following inequality accounts for both effects.

\begin{lemma}[Weighted Anchor Count]
\label{lem:anchor-moment}
Suppose $G$, $D$, and $h$ satisfy \textup{(A1)--(A4)}, and let $g = 1 - G$. Then for a random half-restriction $\rho = (R, z)$,
\begin{equation}
\label{eq:anchor-moment}
\E_\rho\Big[\sum_{A \subseteq R} \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)}\Big] \le 2.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: factorization for a fixed restriction.} Fix $\rho = (R, z)$. On the free hypercube $\{-1,1\}^R$, the restricted failure indicator factors across pairwise disjoint variable blocks as
\begin{equation}
\label{eq:block-factor}
g_\rho(y) = g_0(y) \prod_{C} g_C(y),
\end{equation}
where $C$ ranges over the large detached components of $\mathcal{G}_\rho$, $g_C : \{-1,1\}^{R \cap V(C)} \to \{0,1\}$ indicates that all terms in $C$ fail, and $g_0$ indicates that all other surviving terms fail. The blocks are disjoint because a detached component shares no variable with a short term or with another component of $\mathcal{G}_\rho$ (terms that do not survive are identically $0$ under $\rho$ and play no role). Put $b_C := 1 - \E_y[g_C(y)] \in [0, 1]$, the conditional probability under $\rho$ that at least one term in $C$ is satisfied. Because $g_C$ is $\{0,1\}$-valued, its total squared mass is $\E[g_C] = 1 - b_C$, its constant Fourier mass is $\wh{g_C}(\emptyset)^2 = (1 - b_C)^2$, and its nonconstant Fourier mass is $b_C(1 - b_C)$.

Fourier coefficients multiply across disjoint coordinate blocks, and $Z_\rho(A)$ is the sum of the attached total $\sum_{C \text{ large, attached}} m_C$ and of $m_C$ over those large detached $C$ on whose block $A$ is nonempty. Summing over $A$ block by block, and using $\|g_0\|_2^2 \le 1$,
\[
\sum_{A \subseteq R} \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)} \le \prod_{\substack{C \text{ large,} \\ \text{attached}}} 2^{m_C} \cdot \prod_{\substack{C \text{ large,} \\ \text{detached}}} \Big((1 - b_C)^2 + 2^{m_C} b_C(1 - b_C)\Big).
\]
A detached factor with $m_C = 1$ equals $1 - b_C^2 \le 1$, and one with $m_C \ge 2$ is at most $1 + 2^{m_C} b_C$. For each term let $p_i(\rho) = \Pr_y[T_i \text{ satisfied} \mid \rho]$, which equals $2^{-|V_i \cap R|}$ if $T_i$ survives and $0$ otherwise, so that $\E_\rho[p_i(\rho)] = p_i$ and $b_C \le \sum_{i \in C} p_i(\rho)$ by the union bound. Bounding also $2^{m_C} \le 1 + 2^{m_C}$ for attached components, we arrive at
\begin{equation}
\label{eq:anchor-product}
\sum_{A \subseteq R} \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)} \le \prod_{\substack{C \text{ large,} \\ \text{attached}}} \big(1 + 2^{m_C}\big) \cdot \prod_{\substack{C \text{ large, detached,} \\ m_C \ge 2}} \Big(1 + 2^{m_C} \sum_{i \in C} p_i(\rho)\Big).
\end{equation}

\smallskip\noindent\emph{Step 2: a fixed family of anchor patterns.} The components on the right of~\eqref{eq:anchor-product} depend on $\rho$. We dominate the product by a sum over objects that do not. Let $\mathcal{G}^{(2)}$ be the graph on the long terms of $G$ in which two distinct terms are adjacent when they are at distance $1$ or $2$ in the intersection graph of the long terms; by (A2), every vertex of $\mathcal{G}^{(2)}$ has fewer than $(D - 1) + (D - 1)^2 < D^2$ neighbors. An \emph{anchor pattern} $P$ consists of a type (attached or detached), a long term $i$ (its root), and a set $M \ni i$ of $m \ge 1$ long terms that is connected in $\mathcal{G}^{(2)}$, with span $B_P := \bigcup_{j \in M} V_j$, subject to:
\begin{itemize}[leftmargin=2em]
\item \emph{attached patterns:} the root shares a variable with some short term, and $|B_P| > h\max(m, 7)$;
\item \emph{detached patterns:} $m \ge 2$ and $|B_P \setminus V_i| > (m - 1)h$.
\end{itemize}
To a pattern $P$ assign the random weight
\[
Y_P(\rho) := 2^m \cdot \ind\{\text{every term of } M \text{ survives } \rho\} \cdot
\begin{cases} 1 & \text{if } P \text{ is attached,} \\ p_i(\rho) & \text{if } P \text{ is detached,} \end{cases}
\]
which depends only on the restriction of $\rho$ to $B_P$.

\smallskip\noindent\emph{Step 3: charging the product to patterns.} Expand the right side of~\eqref{eq:anchor-product} into monomials. A monomial selects some set of large components and, for each selected detached component $C$, one index $i \in C$. To each selected component we associate a pattern:
\begin{itemize}[leftmargin=2em]
\item for a selected attached component $C$, the attached pattern whose root is the chosen root of $C$ and whose set $M$ is the set of all $m_C$ anchors of its run. By Lemma~\ref{lem:greedy-anchors}, $M$ is connected in $\mathcal{G}^{(2)}$ and spans more than $h\max(m_C, 7)$ variables;
\item for a selected detached component $C$ and index $i \in C$, the detached pattern with root $i$ whose set $M$ consists of the first $m_C$ anchors of the greedy run started at $i$. Such a prefix exists precisely because $m_C$ is the \emph{minimum} run length over all roots; this is the only place where the minimality is used. By Lemma~\ref{lem:greedy-anchors}(2), the anchors after $i$ contribute more than $(m_C - 1)h$ variables outside $V_i$.
\end{itemize}
In both cases all terms of $M$ survive $\rho$, so the weight $Y_P(\rho)$ is exactly the factor $2^{m_C}$, respectively $2^{m_C} p_i(\rho)$, contributed to the monomial. Patterns associated with different components have disjoint spans, and for fixed $\rho$ a pattern determines its component (the component of its root) and the selected index. Hence distinct monomials give distinct \emph{sets} of patterns with pairwise disjoint spans, and since all weights are nonnegative,
\[
\sum_{A \subseteq R} \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)} \le \sum_{j \ge 0} \; \sum_{\substack{\{P_1, \dots, P_j\} \\ \text{spans pairwise disjoint}}} \; \prod_{\ell = 1}^j Y_{P_\ell}(\rho).
\]

\smallskip\noindent\emph{Step 4: taking expectations.} For patterns with pairwise disjoint spans, the weights $Y_{P_\ell}$ are functions of the restriction on disjoint coordinate sets and are therefore independent. Writing each unordered set as $j!$ ordered tuples and then dropping the disjointness constraint,
\[
\E_\rho\Big[\sum_{A \subseteq R} \wh{g_\rho}(A)^2\, 2^{Z_\rho(A)}\Big] \le \sum_{j \ge 0} \frac{1}{j!}\Big(\sum_{P} \E_\rho[Y_P]\Big)^j = \exp\Big(\sum_P \E_\rho[Y_P]\Big).
\]
It remains to show $\sum_P \E_\rho[Y_P] < 1/2$, since $e^{1/2} < 2$.

\smallskip\noindent\emph{Step 5: counting patterns.} For a fixed root, the number of sets $M$ of size $m$ containing it and connected in $\mathcal{G}^{(2)}$ is at most $(4D^2)^{m-1}$: fix a spanning tree of $M$ rooted at the root, record its depth-first traversal as a sequence of $2(m-1)$ down/up steps, and record for each down step which of the fewer than $D^2$ neighbors is visited.

For an attached pattern, Lemma~\ref{lem:survival-decay} gives $\E[Y_P] \le 2^m (3/4)^{h\max(m,7)}$, and by (A4) there are at most $2^h D^3$ possible roots. For a detached pattern, apply Lemma~\ref{lem:survival-decay} to the coordinates $B_P \setminus V_i$ only; the resulting event is independent of $p_i(\rho)$, which is determined by $\rho$ on $V_i$ and has mean $p_i$, so $\E[Y_P] \le 2^m p_i (3/4)^{(m-1)h}$, and $\sum_{i \text{ long}} p_i \le D^2$ by (A3). Put $\theta := (3/4)^{h/2}$. Since $\log(4/3) > 2/5$, (A1) gives $\theta \le (2D)^{-25}$, and since $2 \cdot (3/4)^4 = 81/128 < 2^{-1/2}$, also $2^h\theta^8 \le 2^{-h/2} \le (2D)^{-64}$. Using $\max(m, 7) \ge (m + 7)/2$ and $8D^2\theta < 1/2$, the two totals are at most
\begin{align*}
2^h D^3 \sum_{m \ge 1} 2^m (4D^2)^{m-1}\theta^{m+7} &= \frac{2^{h+1} D^3\theta^8}{1 - 8D^2\theta} \le 4D^3(2D)^{-64}, \\
D^2 \sum_{m \ge 2} 2^m (4D^2)^{m-1}\theta^{2(m-1)} &= \frac{16 D^4\theta^2}{1 - 8D^2\theta^2} \le 32 D^4 (2D)^{-50},
\end{align*}
and their sum is less than $1/2$ for every $D \ge 1$.
\end{proof}

\subsection{Residual Degree, Two-Half Recombination, and Sparsity}
\label{subsec:halves-sparsity}

We now assemble Lemmas~\ref{lem:fourier-switching} and~\ref{lem:anchor-moment} to complete the proofs of Proposition~\ref{prop:halves-cover}, Theorem~\ref{thm:main-halves}, and Corollary~\ref{cor:main-learning}. Let $C_1$ be the constant of Lemma~\ref{lem:fourier-switching}(1) and put $C_0 := 8C_1$.

\begin{lemma}[Cover from Conditions \textup{(A1)--(A4)}]
\label{lem:halves-cover-general}
Suppose $G$, $D$, and $h$ satisfy \textup{(A1)--(A4)}, and let $g = 1 - G$ and $r \ge 1$. Then the $\mathcal{W}_g$-mass of frequencies $S \subseteq [n]$ for which no union $U$ of at most $2r$ term supports of $G$ satisfies $|S \setminus U| \le 2C_0 h r$ is at most $4 \cdot 2^{-r}$.
\end{lemma}

\begin{proof}
\emph{Step 1: Residual degree outside $U_*(\rho)$.}
Fix $\rho = (R, z)$. For any further assignment $y' \in \{-1,1\}^{R \cap U_*(\rho)}$ to the free anchor variables, consider the residual function $(g_\rho)_{R \setminus U_*(\rho),\, y'}$ on $R \setminus U_*(\rho)$. Every surviving term of $G$ either belongs to a large component of $\mathcal{G}_\rho$ (in which case Lemma~\ref{lem:greedy-anchors}(3) ensures it has at most $h$ variables outside $U_*(\rho)$), or belongs to a small component of $\mathcal{G}_\rho$ (original width $\le 8h$), or is a short term (original width $\le h$). Hence $(g_\rho)_{R \setminus U_*(\rho),\, y'}$ is the complement of a DNF of width at most $8h$. Note that $U_*(\rho)$ was fixed before $y'$ is assigned. Applying Lemma~\ref{lem:fourier-switching}(1) at width $a = 8h$ and Lemma~\ref{lem:fourier-marginal} on $\{-1,1\}^R$ (averaging over uniform $y' \sim \{-1,1\}^{R \cap U_*(\rho)}$) gives, for \emph{every} $\rho$,
\[
\sum_{A \subseteq R : |A \setminus U_*(\rho)| > C_0 h r} \wh{g_\rho}(A)^2 = \E_{y'}\Big[\sum_{\substack{B \subseteq R \setminus U_*(\rho) \\ |B| > 8 C_1 h r}} \wh{(g_\rho)_{R \setminus U_*(\rho),\, y'}}(B)^2\Big] \le 2^{-r}.
\]

\smallskip\noindent\emph{Step 2: Dropping the anchors a frequency does not need.}
For $A \subseteq R$, discard from $U_*(\rho)$ the anchors of every large detached component $C$ with $V(C) \cap A = \emptyset$. This removes only variables disjoint from $A$, leaving a union $U(\rho, A)$ of exactly $Z_\rho(A)$ \emph{original} term supports of $G$ with $|A \setminus U(\rho, A)| = |A \setminus U_*(\rho)|$. Since $Z_\rho(A)$ is an integer, $\ind\{Z_\rho(A) \ge r + 1\} \le 2^{Z_\rho(A) - r - 1}$, so Lemma~\ref{lem:anchor-moment} bounds the expected $\mathcal{W}_{g_\rho}$-mass of frequencies $A$ with $Z_\rho(A) > r$ by $2 \cdot 2^{-r-1} = 2^{-r}$.

\smallskip\noindent\emph{Step 3: Transfer to the original spectrum.}
For $R \subseteq [n]$ define $\mathcal{B}_R \subseteq 2^R$ to be the set of $A \subseteq R$ for which \emph{no} union $U_1$ of at most $r$ original term supports of $G$ satisfies $|A \setminus U_1| \le C_0 h r$. By Steps~1 and~2, $\E_\rho[\mathcal{W}_{g_\rho}(\mathcal{B}_R)] \le 2 \cdot 2^{-r}$. The family $\mathcal{B}_R$ is defined in terms of $R$, $A$, and the original formula $G$ only, and does not depend on $z$, even though the anchors that witnessed the cover were chosen after seeing $z$. Lemma~\ref{lem:fourier-marginal} therefore transfers the bound to $\mathcal{W}_g$:
\[
\E_R\big[\mathcal{W}_g(\{S \subseteq [n] : S \cap R \in \mathcal{B}_R\})\big] = \E_{R,z}\big[\mathcal{W}_{g_{R,z}}(\mathcal{B}_R)\big] \le 2 \cdot 2^{-r}.
\]
Because $\overline{R} = [n] \setminus R$ has the same distribution as $R$, we likewise have $\E_R[\mathcal{W}_g(\{S : S \cap \overline{R} \in \mathcal{B}_{\overline{R}}\})] \le 2 \cdot 2^{-r}$. For every $S \subseteq [n]$ and every $R \subseteq [n]$, if $S \cap R \notin \mathcal{B}_R$ (covered up to $C_0 hr$ exceptions by $U_1$ of $\le r$ terms) and $S \cap \overline{R} \notin \mathcal{B}_{\overline{R}}$ (covered up to $C_0 hr$ exceptions by $U_2$ of $\le r$ terms), then $U = U_1 \cup U_2$ is a union of at most $2r$ original term supports of $G$ satisfying $|S \setminus U| \le 2 C_0 h r$. So a frequency $S$ with no such cover fails on one of its two halves for \emph{every} $R$, and summing the two expectations bounds the mass of such $S$ by $4 \cdot 2^{-r}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:halves-cover}]
If $\E[g] \le \delta$, the total mass $\mathcal{W}_g(2^{[n]}) = \E[g]$ is at most $\delta$ and there is nothing to prove. Otherwise Lemma~\ref{lem:halves-conditions} supplies (A1)--(A4), and Lemma~\ref{lem:halves-cover-general} gives the claim with $C = 2C_0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-halves}]
We use the parameters and the truncated DNF $G$ of Section~\ref{subsec:halves-setup}.

\smallskip\noindent\emph{$\ell_1$-sparsity on covered frequencies.}
Fix any subset $U \subseteq [n]$ and integer $t \ge 0$. We claim that
\begin{equation}
\label{eq:covered-l1}
\sum_{S \subseteq [n] : |S \setminus U| \le t} |\wh{g}(S)| \le 2^{|U|} \cdot 2(20w)^t.
\end{equation}
Indeed, write $S = A_U \cup B$ with $A_U = S \cap U \subseteq U$ and $B = S \setminus U \subseteq \overline{U}$, $|B| \le t$. By~\eqref{eq:restricted-coeff} (with $\overline{U}$ free and $U$ fixed to $z \in \{-1,1\}^U$, multiplying by $\chi_{A_U}(z)$ and averaging over $z$), $\wh{g}(A_U \cup B) = \E_{z \sim \{-1,1\}^U}[\wh{g_{\overline{U}, z}}(B)\chi_{A_U}(z)]$. For every $z \in \{-1,1\}^U$, $g_{\overline{U}, z}$ is the complement of a DNF of width at most $w$, so Lemma~\ref{lem:fourier-switching}(2) and the triangle inequality give $\sum_{|B| \le t} |\wh{g}(A_U \cup B)| \le \E_z[\sum_{|B| \le t} |\wh{g_{\overline{U}, z}}(B)|] \le 2(20w)^t$ for each of the $2^{|U|}$ choices of $A_U \subseteq U$, proving~\eqref{eq:covered-l1}.

Now put $t = \lceil C h r \rceil$ with $C$, $h$ as in Proposition~\ref{prop:halves-cover}. There are at most $(s + 1)^{2r}$ unions $U$ of at most $2r$ term supports of $G$ (choosing $2r$ indices from $\{0, 1, \dots, s\}$, with $0$ representing the empty set), and each has $|U| \le 2rw$. Let $\mathcal{C}_{\mathrm{cov}}$ denote the set of all frequencies $S \subseteq [n]$ satisfying~\eqref{eq:halves-cover} for at least one such $U$. Summing~\eqref{eq:covered-l1} over all covers yields $\sum_{S \in \mathcal{C}_{\mathrm{cov}}} |\wh{g}(S)| \le M$, where
\[
M := (s + 1)^{2r} \cdot 2^{2rw} \cdot 2(20w)^{\lceil C h r \rceil}, \qquad \log M = O\big(r[w + h\log(2w)]\big) = O\big(r[w + \log(2wk)\log(2w)]\big),
\]
using $\log(s+1) \le w$ and $h = O(\log(2D)) = O(\log(2wk))$.

\smallskip\noindent\emph{Thresholding and return to $f = 2F - 1$.}
Define $\mathcal{A}_0 := \{S \in \mathcal{C}_{\mathrm{cov}} : |\wh{g}(S)| \ge \delta / M\}$ and $\mathcal{A} := \mathcal{A}_0 \cup \{\emptyset\}$. Since $|\mathcal{A}_0| \cdot (\delta / M) \le \sum_{S \in \mathcal{C}_{\mathrm{cov}}} |\wh{g}(S)| \le M$, we have $|\mathcal{A}| \le 1 + M^2/\delta$, so $\log|\mathcal{A}| \le O(r[w + \log(2wk)\log(2w)])$. Meanwhile, the covered frequencies omitted from $\mathcal{A}_0$ have squared sum
\[
\sum_{S \in \mathcal{C}_{\mathrm{cov}} \setminus \mathcal{A}_0} \wh{g}(S)^2 < \frac{\delta}{M} \sum_{S \in \mathcal{C}_{\mathrm{cov}}} |\wh{g}(S)| \le \delta.
\]
Combined with Proposition~\ref{prop:halves-cover}, the orthogonal projection $g_{\mathcal{A}} = \sum_{S \in \mathcal{A}} \wh{g}(S)\chi_S$ satisfies $\|g - g_{\mathcal{A}}\|_2^2 \le 4\delta + \delta = 5\delta$. Finally, since $\emptyset \in \mathcal{A}$, the function $\wt{f} = 1 - 2g_{\mathcal{A}}$ is supported on $\mathcal{A}$, and comparing $f = 2F - 1$ against $2G - 1 = 1 - 2g$ by the $L_2$ triangle inequality gives
\[
\Big(\sum_{S \notin \mathcal{A}} \wh{f}(S)^2\Big)^{1/2} \le \|f - \wt{f}\|_2 \le 2\|F - G\|_2 + 2\|g - g_{\mathcal{A}}\|_2 \le 2(1 + \sqrt{5})\sqrt{\delta},
\]
whose square is less than $42\delta \le \frac{42}{1024}\epsilon < \epsilon$. Since $s \ge 4$ and $0 < \epsilon \le 1/2$, we have $r = \Theta(\log(1/\epsilon))$, $w = \Theta(\log(s/\epsilon))$, and $\log(2wk)\log(2w) = \log k \cdot \Theta(\log\log(s/\epsilon)) + O(\log^2\log(s/\epsilon))$, where $\log^2\log(s/\epsilon) = O(w)$ is absorbed into $w$. Thus $\log|\mathcal{A}| \le O(\log(1/\epsilon)[\log(s/\epsilon) + \log k \log\log(s/\epsilon)])$, which is~\eqref{eq:main-halves}; when $k \le s^{c/\log\log s}$, $\log k \log\log(s/\epsilon) \le O_c(\log s + w) = O_c(w)$, giving $|\mathcal{A}| \le (s/\epsilon)^{O_c(\log(1/\epsilon))}$. This completes the proof of Theorem~\ref{thm:main-halves}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:main-learning}]
We use the theorem of Gopalan, Kalai, and Klivans \cite{GKK08} in the following form (see \cite[Theorem~14]{KLW10}). Let $\mathcal{C}$ be a class of functions $\{-1,1\}^n \to \{-1,1\}$ such that for every $c \in \mathcal{C}$ there is a polynomial $p$ with $\sum_S |\wh{p}(S)| \le M_1$ and $\E[(p(x) - c(x))^2] \le \epsilon^2/2$. Then there is an algorithm that, given membership-query access to an arbitrary function $\phi : \{-1,1\}^n \to \{-1,1\}$, runs in time $\mathrm{poly}(n, M_1, 1/\epsilon)$ and outputs a hypothesis $h$ with $\Pr_x[h(x) \ne \phi(x)] \le \mathrm{opt} + \epsilon$, where $\mathrm{opt} = \min_{c \in \mathcal{C}}\Pr_x[c(x) \ne \phi(x)]$.

Let $F$ be an $s$-term read-$k$ DNF and $f = 2F - 1$. Theorem~\ref{thm:main-halves} with spectral error $\epsilon' = \epsilon^2/2$ gives a set $\mathcal{A}$ with $\sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon^2/2$ and $|\mathcal{A}| \le N_0 := (s/\epsilon')^{O(\log(1/\epsilon'))} k^{O(\log(1/\epsilon')\log\log(s/\epsilon'))}$. The polynomial $p = \sum_{S \in \mathcal{A}} \wh{f}(S)\chi_S$ satisfies $\E[(p - f)^2] = \sum_{S \notin \mathcal{A}} \wh{f}(S)^2 \le \epsilon^2/2$, and by the Cauchy--Schwarz inequality and Parseval's identity $\sum_{S \in \mathcal{A}} |\wh{f}(S)| \le |\mathcal{A}|^{1/2} \le N_0^{1/2}$. Since $\epsilon \le 1/2$ and $s \ge 4$, we have $\log(1/\epsilon') \le 3\log(1/\epsilon)$ and $s/\epsilon' \le (s/\epsilon)^2$, so $N_0$ is at most the second and third factors of~\eqref{eq:main-learning}, and the corollary follows with $M_1 = N_0^{1/2}$. The same argument applies to the class of formulas in Theorem~\ref{thm:main-extensions}, with $N_0$ given by~\eqref{eq:main-extensions}.
\end{proof}

\begin{remark}[The Case $k = s^\alpha$]
\label{rem:halves-limit}
Consider~\eqref{eq:covered-l1} when $k = s^\alpha$ for a fixed $\alpha > 0$ and $\epsilon$ is constant, the neighborhood threshold $h = \Theta(\log(2wk))$ reaches $\Theta(\log s)$, so the uncovered exception budget $t = \lceil Chr \rceil$ is $\Theta(\log s)$. Although $|U| = O(rw) = O(\log s)$ is small, the factor $(20w)^t = (\Theta(\log s))^{\Theta(\log s)} = s^{\Theta(\log\log s)}$ in~\eqref{eq:covered-l1} reintroduces Mansour's $\log\log s$ loss in the exponent.
\end{remark}

\subsection{High-Read Variable Pools, Short DNFs, and Multi-Scale Fourier Entropy}
\label{subsec:halves-extensions-entropy}

Using Lemma~\ref{lem:fourier-marginal} and Corollary~\ref{cor:dnf-compression} from Section~\ref{sec:toolkit}, Theorems~\ref{thm:main-extensions} and~\ref{thm:main-entropy} now follow.

\begin{proof}[Proof of Theorem~\ref{thm:main-extensions}]
First suppose $F_{\mathrm{short}}$ is absent ($F = F_{\mathrm{main}}$). Truncate terms wider than $w$ as before to obtain $G$ ($\|F - G\|_2^2 \le \delta$) and set $g = 1 - G$. For every fixing $z_H \in \{-1,1\}^H$ of the designated variables $H$, the restricted DNF $G_{\overline{H}, z_H}$ on $\overline{H} = [n] \setminus H$ has width at most $w$ and read at most $k$, and every term support of $G_{\overline{H}, z_H}$ is $V_j \cap \overline{H}$ for an original term $T_j$ of $G$. Apply Proposition~\ref{prop:halves-cover} to $G_{\overline{H}, z_H}$ for each $z_H$; recall that the proposition requires no lower bound on $\Pr[G_{\overline{H}, z_H} = 0]$, which may be very small for some $z_H$. Let $\mathcal{B} \subseteq 2^{\overline{H}}$ be the set of $A \subseteq \overline{H}$ for which no union of at most $2r$ of the projected supports $V_j \cap \overline{H}$, with $T_j$ ranging over \emph{all} terms of $G$, covers $A$ up to $Chr$ exceptions. Allowing all projected original supports only makes covering easier, so $\mathcal{W}_{g_{\overline{H}, z_H}}(\mathcal{B}) \le 4\delta$ for every $z_H$, and $\mathcal{B}$ does not depend on $z_H$. Averaging over $z_H$ via Lemma~\ref{lem:fourier-marginal} shows that outside $\mathcal{W}_g$-mass $4\delta$, $S \cap \overline{H}$ is covered by $2r$ original supports of $G$ with at most $Chr$ exceptions. Next, fix $\overline{H}$ uniformly to $z_{\overline{H}} \in \{-1,1\}^{\overline{H}}$: every term of $G$ uses at most $b$ variables in $H$, so $g_{H, z_{\overline{H}}}$ has width at most $b$ (if $b = 0$, $g_{H, z_{\overline{H}}}$ is constant so $S \cap H = \emptyset$; if $b \ge 1$, Lemma~\ref{lem:fourier-switching}(1) and Lemma~\ref{lem:fourier-marginal} show that $|S \cap H| > C_1 b r$ has $\mathcal{W}_g$-mass at most $\delta$). Combining the two gives $|S \setminus U| \le |(S \cap \overline{H}) \setminus U| + |S \cap H| \le Chr + C_1 br$ outside $\mathcal{W}_g$-mass $5\delta$. Repeating~\eqref{eq:covered-l1} with $t = \lceil(Ch + C_1 b)r\rceil$ loses $\delta$ on small covered coefficients, giving total sign error $\|f - \wt{f}\|_2^2 \le 4(1 + \sqrt{6})^2 \delta < 48\delta < \epsilon$ and $\log|\mathcal{A}| \le O(r[w + (b + \log(2wk))\log(2w)])$.

Now include the arbitrary width-$d$ DNF $F_{\mathrm{short}}$ ($1 \le d \le w$). Apply Corollary~\ref{cor:dnf-compression} to replace $F_{\mathrm{short}}$ by a sub-DNF $\wt{F}_{\mathrm{short}}$ of at most $2^{C_2 d\log(2+r/d)}$ terms with $\|F_{\mathrm{short}} - \wt{F}_{\mathrm{short}}\|_2^2 \le \delta$, and truncate $F_{\mathrm{main}}$ at width $w$ to get $G_{\mathrm{main}}$ ($\|F_{\mathrm{main}} - G_{\mathrm{main}}\|_2^2 \le \delta$). Put $G = G_{\mathrm{main}} \vee \wt{F}_{\mathrm{short}}$ and $g = 1 - G$. Keep $D = 1 + wk$ and increase the short/long threshold to $h' := \lceil 128\log(2D) + C_2 d\log(2 + r/d) \rceil$, so $h' \ge d$ and $\wt{F}_{\mathrm{short}}$ has at most $2^{h'}$ terms.

Fix $H$ to $z_H$ and write $G' = G_{\overline{H}, z_H}$ and $g' = 1 - G'$. If $\E[g'] \le \delta$, the whole spectral mass of $g'$ is at most $\delta$. Otherwise we check conditions (A1)--(A4) of Section~\ref{subsec:halves-setup} for $G'$ with $D$ and the threshold $h'$. Condition (A1) holds by the choice of $h'$. All terms of $\wt{F}_{\mathrm{short}}$ have width $\le d \le h'$ and are therefore short, so every long term belongs to $G_{\mathrm{main}}$; since $(G_{\mathrm{main}})_{\overline{H}, z_H}$ has width at most $w$ and read at most $k$, (A2) holds. Lemma~\ref{lem:greedy-coloring} applied \emph{only} to $(G_{\mathrm{main}})_{\overline{H}, z_H}$, whose failure probability is at least $\E[g'] > \delta$, bounds the total weight of its terms by $D\ln(1/\delta) \le D^2$, which is (A3). The same bound leaves at most $2^{h'} D^2$ short terms from $G_{\mathrm{main}}$, plus at most $2^{h'}$ from $\wt{F}_{\mathrm{short}}$. If $h' \ge w$ there are no long terms and (A4) is vacuous; if $h' < w$, every short term has width $\le h' \le w - 1$ on $\overline{H}$ and each of its variables appears in at most $k$ terms of $G_{\mathrm{main}}$, so it shares a variable with at most $(w - 1)k < D - 1$ long terms, and the number of long terms next to a short term is at most $2^{h'}(D^2 + 1)(D - 1) < 2^{h'} D^3$, which is (A4). Lemma~\ref{lem:halves-cover-general} therefore applies to $G'$ with $h'$ in place of $h$, and exactly as in the first part, outside $\mathcal{W}_g$-mass $4\delta$ the set $S \cap \overline{H}$ is covered by $2r$ original supports with at most $2C_0 h' r$ exceptions. Fixing $\overline{H}$ leaves a DNF of width at most $\max(b, d) \le b + d$ on $H$, giving $|S \cap H| \le C_1(b + d)r$ outside mass $\delta$. Repeating the $\ell_1$ step with $t = O((h' + b + d)r) = O((h + b + d\log(2 + r/d))r)$ yields~\eqref{eq:main-extensions}, with total sign error at most $4(2 + \sqrt{6})^2 \delta < 80\delta < \epsilon$.
\end{proof}

Next we deduce the Shannon Fourier entropy bound (Theorem~\ref{thm:main-entropy}). A single spectral cover at constant error does not bound the Shannon entropy: an omitted mass of $\epsilon = 1/10$ spread uniformly over $2^n$ characters contributes $\frac{1}{10}n$ bits of entropy. The multi-scale summation below converges because $\log|\mathcal{A}|$ in Theorem~\ref{thm:main-halves} grows only polynomially in $r = \Theta(\log(1/\epsilon))$.

\begin{proof}[Proof of Theorem~\ref{thm:main-entropy}]
Let $\nu(S) = \wh{f}(S)^2$ be the spectral probability distribution of the fixed sign function $f = 2F - 1$ on $2^{[n]}$. Write $L_s = \log(2s) \ge 1$ and $B = L_s + \log(2k)\log(2L_s)$. For every integer $j \ge 1$, apply Theorem~\ref{thm:main-halves} to $F$ at error $\epsilon_j = 2^{-j}$ to obtain a family $\mathcal{A}_j \subseteq 2^{[n]}$ satisfying $\sum_{S \notin \mathcal{A}_j} \nu(S) \le 2^{-j}$ (no nesting among the $\mathcal{A}_j$ is needed, and the internal width truncation $w_j$ used inside the proof of Theorem~\ref{thm:main-halves} varies freely with $j$).

At scale $j$, we have $r_j = O(j)$ and $w_j = O(L_s + j)$. Using $\log(2(L_s + j)) \le \log(2L_s) + j$ and $\log^2(2L_s) = O(L_s)$, we bound
\begin{align*}
\log|\mathcal{A}_j|
&\le O\!\Big(j\Big[L_s + j + \big(\log(2k) + \log(2(L_s + j))\big)\log(2(L_s + j))\Big]\Big) \\
&\le O\!\Big(j\Big[L_s + \log(2k)\log(2L_s) + \log^2(2L_s) + j\big(\log(2k) + \log(2L_s) + j\big)\Big]\Big)
\le O(j^3 B).
\end{align*}
Draw a random frequency $S \sim \nu$ and define the scale random variable $J := \min\{j \ge 1 : S \in \mathcal{A}_j\}$. For every $j \ge 1$, $\Pr[J > j] \le \Pr[S \notin \mathcal{A}_j] \le 2^{-j}$ (so $J < \infty$ almost surely), and $\E[J] = \sum_{j=0}^\infty \Pr[J > j] \le 1 + \sum_{j=1}^\infty 2^{-j} = 2$. Encoding the positive integer $J$ by the prefix-free unary code $0^{J-1}1$ of bit length $J$ gives $H(J) \le \E[J] \le 2$ by Shannon's source-coding inequality. Conditioned on the event $\{J = j\}$ (which has probability $\Pr[J = j] \le \Pr[J > j - 1] \le 2^{1-j}$), $S$ takes values inside $\mathcal{A}_j$, so $H(S \mid J = j) \le \log|\mathcal{A}_j|$. By the chain rule for Shannon entropy,
\[
\mathbf{H}[\wh{f}^2] = H(S) \le H(S, J) = H(J) + \sum_{j=1}^\infty \Pr[J = j]\, H(S \mid J = j) \le 2 + \sum_{j=1}^\infty 2^{1-j} O(j^3 B) = O(B).
\]
For the extended formulas of Theorem~\ref{thm:main-extensions} with $b, d \le O(L_s / \log(2L_s))$ and $k \le 2^{O(L_s / \log(2L_s))}$, note that $d\log(2 + r_j/d) \le O(d + r_j) = O(d + j)$ (using $x\log(2 + y/x) \le 2x + y$ for $x, y > 0$), so $\log|\mathcal{A}_j| \le O(j^3 L_s)$ and the same dyadic sum gives $\mathbf{H}[\wh{f}^2] = O_c(\log s)$.
\end{proof}

\subsection{An Explicit Algebraic Alternative via Local Witnesses}
\label{subsec:local-witnesses}

We now give a complete proof of Theorem~\ref{thm:main-local}. Theorem~\ref{thm:main-halves} covers a strictly wider read range, but the argument here is of a different kind: whereas the proof of Theorem~\ref{thm:main-halves} averages over random half-restrictions without writing down an explicit approximant, the proof of Theorem~\ref{thm:main-local} constructs an explicit algebraic approximation to $1 - G$ as a signed sum of disjoint base-term conjunctions times small residual CNFs. It controls inclusion--exclusion through local witnesses and spanning forests, and it uses a pointwise Cauchy--Schwarz inequality to avoid the loss of a factor $s^r$ that an $L_2$ triangle inequality would incur. Comparing the two proofs also shows where the two-half restriction method saves a factor of $\log(wk)$ in the exponent.

\begin{proof}[Proof of Theorem~\ref{thm:main-local}]
Put $\eta = \epsilon / 100$, $u = \log(2/\epsilon)$, $w = \lceil\log(100s/\epsilon)\rceil$, and $v = \log(2wk/\epsilon)$. Discard contradictory/duplicate terms and terms wider than $w$ from $F$ to obtain $G$ ($\|F - G\|_2^2 \le s 2^{-w} \le \eta$). If $\Pr[G = 0] \le \eta$, approximating $G$ by $1$ gives $\|f - 1\|_2^2 \le 4(\sqrt{\eta} + \sqrt{\eta})^2 = 16\eta < \epsilon$ with $\mathcal{A} = \{\emptyset\}$; hence assume $\Pr[G = 0] > \eta$.

Let $D = wk + 1$ bound closed-neighborhood sizes in $\mathcal{G}(G)$, and define
\[
P = \sum_i p_i, \qquad L_0 = \lceil \log(2/\eta) \rceil, \qquad r_0 = 128 L_0, \qquad B_0 = \lceil 100 r_0 D / \eta \rceil.
\]
By Lemma~\ref{lem:greedy-coloring}, $P \le D\ln(1/\eta) \le B_0^2$. Call a term $T_i$ of $G$ \emph{short} if $p_i > B_0^{-20}$ and \emph{long} if $p_i \le B_0^{-20}$. Let $A_{\mathrm{sh}}$ be the disjunction of all short terms; by $P \le B_0^2$, $A_{\mathrm{sh}}$ has at most $B_0^{22}$ terms.

\smallskip\noindent\emph{Step 1: Local witnesses and distance-three independence.}
Fix an arbitrary total order on the long terms, and write $j \sim i$ when distinct long terms $T_j, T_i$ share a variable. Define the \emph{local witness} indicators and total witness count
\[
W_i := T_i \prod_{j < i,\, j \sim i} (1 - T_j), \qquad X := \sum_{i \text{ long}} W_i, \qquad q_i := \E[W_i], \qquad \lambda := \sum_{i \text{ long}} q_i.
\]
If at least one long term is true on $x$, the \emph{first} true long term $i$ has $T_j(x) = 0$ for every $j < i$, hence $W_i(x) = 1$ and $X(x) \ge 1$; conversely, if all long terms fail, $X(x) = 0$. Thus we have the exact identity
\[
1 - G = (1 - A_{\mathrm{sh}})\ind_{\{X = 0\}}.
\]
The proof uses two structural properties of $\{W_i\}$:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item \emph{Disjoint simultaneous bases:} Whenever $i \sim j$ with $j < i$, $W_j W_i \equiv 0$ because $W_i$ contains $1 - T_j$. Hence any set $I$ of long indices with $\prod_{i \in I} W_i \not\equiv 0$ has pairwise disjoint base supports $V_i$, implying $\E[\prod_{i \in I} W_i] \le \E[\prod_{i \in I} T_i] = \prod_{i \in I} p_i$.
\item \emph{Distance-three independence:} Let $\mathcal{H}$ be the graph on long indices joining distinct $i, j$ at distance $\le 3$ in the long-term intersection graph. Each closed $\mathcal{H}$-neighborhood has size at most $1 + (D-1) + (D-1)^2 + (D-1)^3 \le D^3$. Because $W_i$ depends only on variables in $V_i \cup \bigcup_{j \sim i} V_j$, any two sets of long indices with no common vertex and no $\mathcal{H}$-edge between them (hence at distance $\ge 4$ in the long-term graph) depend on disjoint variable sets and have mutually independent witness vectors.
\end{enumerate}

\smallskip\noindent\emph{Step 2: Bounding the mean $\lambda \le L_0$ and factorial moments $\E[(X)_j] \le (\lambda + 1)^j$.}
In the chosen long-term order, let $E_i = \{\forall j < i,\, W_j = 0\}$, and let $E'_i = \{\forall j < i \text{ with } j \notin N_{\mathcal{H}}(i),\, W_j = 0\}$, where $N_{\mathcal{H}}(i)$ is the set of earlier $\mathcal{H}$-neighbors of $i$ ($|N_{\mathcal{H}}(i)| \le D^3$). By property~(b), $W_i$ is independent of $E'_i$, while $E'_i \setminus E_i \subseteq \bigcup_{j \in N_{\mathcal{H}}(i)} \{W_j = 1\}$. Hence
\[
\big|\Pr[W_i = 1, E_i] - q_i\Pr[E_i]\big| \le \sum_{j \in N_{\mathcal{H}}(i)} \big(\E[W_i W_j] + q_i q_j\big) \le \sum_{j \in N_{\mathcal{H}}(i)} 2 p_i p_j \le 2 p_i D^3 B_0^{-20}.
\]
Using $\Pr[E_{i+1}] = \Pr[E_i] - \Pr[W_i = 1, E_i] \le (1 - q_i)\Pr[E_i] + 2p_i D^3 B_0^{-20}$ and $0 \le 1 - q_i \le 1$, induction over all long terms yields
\[
\eta < \Pr[G = 0] \le \Pr[X = 0] \le \prod_{i \text{ long}} (1 - q_i) + 2 P D^3 B_0^{-20} \le e^{-\lambda} + 2 B_0^{-15} \le e^{-\lambda} + \frac{\eta}{2},
\]
so $e^{-\lambda} > \eta/2$ and $\lambda < \ln(2/\eta) \le L_0$.

Next, for $1 \le j \le 2r_0$, expand the falling factorial $(X)_j = X(X-1)\cdots(X-j+1)$ over ordered $j$-tuples $(i_1, \dots, i_j)$ of distinct long indices. Partition the $j$ positions into the $j - b$ positions that are isolated vertices in the induced $\mathcal{H}$-subgraph on $\{i_1, \dots, i_j\}$ and the remaining $b$ non-isolated positions ($0 \le b \le j$). By property~(b), the $j - b$ isolated witnesses are mutually independent of one another and of the non-isolated witnesses, contributing $\prod_{t \text{ isolated}} q_{i_t}$, while by property~(a) the conditional/unconditional expectation on the $b$ non-isolated witnesses is at most $\prod_{t \text{ non-iso}} p_{i_t}$. Dropping cross-group non-adjacency constraints, summing over the $j - b$ isolated indices costs at most $\lambda^{j-b}$ for each of the $\binom{j}{b}$ location subsets.

We claim the sum of $\prod_{u=1}^b p_{m_u}$ over all $b$-tuples $(m_1, \dots, m_b)$ of distinct long indices whose induced $\mathcal{H}$-graph has \emph{no isolated vertices} is at most $1$. For $b = 0$ the empty product is $1$, and $b = 1$ is vacuous ($0$). For $b \ge 2$, any $b$-vertex graph without isolated vertices admits a spanning forest of $c \le \lfloor b/2 \rfloor$ rooted trees, each of size $\ge 2$. Recording for each position in $[b]$ either its parent in $[b]$ or a root marker $0$ yields at most $(b + 1)^b$ possible rooted forests. For a fixed forest, sum first over the $c$ root labels at cost $\le P^c \le B_0^{2c}$, and then top-down over each of the $b - c$ child labels (which must lie in the closed $\mathcal{H}$-neighborhood of its parent, costing $\le D^3 B_0^{-20} \le B_0^{-17}$ each). Since $c \le b/2$, $2c - 17(b - c) = 19c - 17b \le -15b/2$, and $b + 1 \le 2r_0 + 1 \le B_0$, summing over all forests gives at most $(b+1)^b B_0^{2c - 17(b-c)} \le B_0^{b - 15b/2} \le 1$. Therefore
\begin{equation}
\label{eq:local-factorial}
\E[(X)_j] \le \sum_{b=0}^j \binom{j}{b} \lambda^{j-b} \cdot 1 = (\lambda + 1)^j \qquad (1 \le j \le 2r_0).
\end{equation}

\smallskip\noindent\emph{Step 3: Truncated inclusion--exclusion and base-subcube CNFs.}
Define the degree-$(r_0 - 1)$ truncated inclusion--exclusion approximant
\[
P_{\mathrm{IE}} := (1 - A_{\mathrm{sh}}) \sum_{j=0}^{r_0 - 1} (-1)^j \binom{X}{j}.
\]
At $X = 0$, $P_{\mathrm{IE}} = 1 - A_{\mathrm{sh}} = 1 - G$ is exact; for integers $X \ge 1$, the alternating binomial identity $\sum_{j=0}^{r_0-1}(-1)^j\binom{X}{j} = (-1)^{r_0-1}\binom{X-1}{r_0-1}$ bounds $|1 - G - P_{\mathrm{IE}}| \le \binom{X-1}{r_0-1} \le \binom{X}{r_0}$ pointwise. Counting ordered pairs of $r_0$-subsets by the size $j \in \{r_0, \dots, 2r_0\}$ of their union gives $\binom{X}{r_0}^2 = \sum_{j=r_0}^{2r_0} \binom{j}{r_0}\binom{r_0}{2r_0 - j}\binom{X}{j}$, where $\binom{j}{r_0}\binom{r_0}{2r_0 - j} \le 2^j \cdot 2^{r_0} \le 8^{r_0}$. Applying~\eqref{eq:local-factorial}, $\lambda + 1 \le 2L_0$, $r_0 = 128 L_0$, and $r_0! \ge (r_0/e)^{r_0}$ gives
\[
\|1 - G - P_{\mathrm{IE}}\|_2^2 \le 8^{r_0} \sum_{j=r_0}^{2r_0} \frac{(\lambda + 1)^j}{j!} \le 2\left(\frac{8e(\lambda + 1)}{r_0}\right)^{r_0} \le 2\left(\frac{e}{8}\right)^{r_0} \le \eta.
\]

Now expand $\binom{X}{j} = \sum_{|I| = j} \prod_{i \in I} W_i$. By property~(a), only the family $\mathcal{I}$ of subsets $I$ of $< r_0$ long indices with \emph{pairwise disjoint base supports} can have nonzero product, giving
\[
P_{\mathrm{IE}} = \sum_{I \in \mathcal{I}} (-1)^{|I|} B_I C_I, \qquad B_I := \prod_{i \in I} T_i, \qquad C_I := (1 - A_{\mathrm{sh}})\prod_{i \in I}\prod_{j < i,\, j \sim i}(1 - T_j).
\]
Each $C_I$ is a CNF of at most $B_0^{22} + r_0 D \le B_0^{23}$ clauses. On the base subcube $\{B_I = 1\}$, fixing the base variables $\vars(B_I)$ turns $C_I$ into a CNF $C_I^*$ on the remaining uniform coordinates. Applying Mansour's concentration theorem \cite{Man95} (see \cite[p.~1]{LT21}) to $C_I^*$ at squared error $\xi := B_0^{-40r_0}$ yields a Fourier polynomial $Q_I$ on $\vars(C_I^*)$ with $\E[(C_I^* - Q_I)^2] \le \xi$ and Fourier support size at most
\[
2^{O(\log(B_0^{23}/\xi)\log\log(B_0^{23}/\xi)\log(1/\xi))} = 2^{O(r_0^2 \log^2 B_0 \log(2r_0 \log B_0))}.
\]

\smallskip\noindent\emph{Step 4: Pointwise Cauchy--Schwarz error accumulation.}
Set $e_I(x) := B_I(x)(C_I^*(x) - Q_I(x))$ on $\{-1,1\}^n$. Because $|\mathcal{I}|$ can be as large as $s^{r_0}$, a naive $L_2$ triangle inequality $(\sum_{I \in \mathcal{I}} \|e_I\|_2)^2$ would lose a factor of $s^{r_0}$ (forcing $\xi \le s^{-r_0}$ and hence a much larger support for $Q_I$). Instead we use that $B_I(x) \in \{0,1\}$, so $e_I(x) = B_I(x) e_I(x)$ vanishes outside its own base subcube $\{B_I(x) = 1\}$. Letting $M_{\mathrm{base}}(x) := \sum_{J \in \mathcal{I}} B_J(x)$, pointwise Cauchy--Schwarz on $\sum_{I \in \mathcal{I}} B_I(x) \cdot (-1)^{|I|} e_I(x)$ gives
\[
\Big(\sum_{I \in \mathcal{I}} (-1)^{|I|} e_I(x)\Big)^2 \le M_{\mathrm{base}}(x) \sum_{I \in \mathcal{I}} e_I(x)^2.
\]
For each fixed $I \in \mathcal{I}$, $e_I(x)^2$ is determined by the variable set $V_I = \vars(B_I) \cup \vars(C_I^*)$, which has size $|V_I| \le w(r_0 + B_0^{23}) \le B_0^{25}$ and therefore touches at most $k|V_I| \le B_0^{26}$ long terms. Under \emph{any} assignment $x_{V_I}$, touched long terms have conditional truth probability $\le 1$, untouched long terms keep probability $p_j$, and for every $J \in \mathcal{I}$ the disjoint base terms $\{T_j\}_{j \in J}$ remain conditionally independent. Hence
\[
\E\big[M_{\mathrm{base}} \mid x_{V_I}\big] \le \sum_{j=0}^{r_0 - 1} \frac{(B_0^{26} + P)^j}{j!} \le B_0^{28 r_0}.
\]
Meanwhile, $\E[e_I^2] = \xi \prod_{i \in I} p_i$, so $\sum_{I \in \mathcal{I}} \E[e_I^2] \le \xi \sum_{j=0}^{r_0 - 1} P^j / j! \le \xi B_0^{3r_0}$. Multiplying by $e_I^2$, conditioning on $x_{V_I}$ first, and summing over $I \in \mathcal{I}$ bounds the total squared accumulation error by
\[
\E\Big[\Big(\sum_{I \in \mathcal{I}} (-1)^{|I|} e_I\Big)^2\Big] = \sum_{I \in \mathcal{I}} \E\big[e_I^2\, \E[M_{\mathrm{base}} \mid x_{V_I}]\big] \le B_0^{28r_0} \cdot \xi B_0^{3r_0} = B_0^{31r_0} \xi \le \eta.
\]
Putting $\wt{P} = \sum_{I \in \mathcal{I}} (-1)^{|I|} B_I Q_I$, each $B_I$ depends on $\le r_0 w$ variables (Fourier support $\le 2^{r_0 w}$) and $|\mathcal{I}| \le (s+1)^{r_0}$, so $1 - 2\wt{P}$ has Fourier support $\log|\mathcal{A}| \le O(r_0 w + r_0^2 \log^2 B_0 \log(2r_0 \log B_0)) = O(uw + u^2 v^2 \log(2uv))$, while $\|f - (1 - 2\wt{P})\|_2^2 \le 4(\sqrt{\eta} + \sqrt{\eta} + \sqrt{\eta})^2 = 36\eta < \epsilon$.
\end{proof}

\section{Deterministic Counting}
\label{sec:counting}

This section proves Theorems~\ref{thm:main-counting}, \ref{thm:main-conditioned}, \ref{thm:main-affine}, and~\ref{thm:main-sampler}. Throughout this section we write $N = n + s + 2$ and $L = \lceil\log N\rceil$, and normalize input DNFs by discarding contradictory terms, collapsing repeated literals within each term, returning $0$ if no terms remain, and returning $1$ if an empty width-$0$ term is present (so every remaining term $T_i$ has width $w_i = |V_i| \ge 1$ and satisfaction probability $p_i = 2^{-w_i}$).

The section has two parts:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Sections~\ref{subsec:counting-cluster} and~\ref{subsec:counting-private} handle arbitrary precision $\epsilon = 2^{-r}$ and unrestricted-read core variables: Section~\ref{subsec:counting-cluster} builds a $2^{O(L + kr)}$-time relative counter for arbitrary-width read-$k$ DNFs, and more generally for unions of affine subspaces, via Chebyshev polynomials and a width-weighted cluster expansion, proving Theorem~\ref{thm:main-counting}(i) (including the constant-read deterministic FPTAS) and Theorem~\ref{thm:main-affine}; Section~\ref{subsec:counting-private} extends relative counting to unrestricted-read core variables by conditioning on the first satisfied term and integrating private or read-$\le k$ tail variables, proving Theorem~\ref{thm:main-conditioned}.
\item Sections~\ref{subsec:counting-sampler} and~\ref{subsec:counting-peeling} extend polynomial-time counting to subexponential reads $k \le 2^{O(\sqrt{L\log L})}$ at inverse-polylogarithmic relative error $\epsilon \ge L^{-a}$: Section~\ref{subsec:counting-sampler} builds a formula-independent sample family for first-hit distributions, and from it a $2^{O_a(P)}$-time relative counter at width $P$, via the Lovett--Wu--Zhang first-hit moment bound; Section~\ref{subsec:counting-peeling} removes the width bound by peeling concentric symmetric-difference balls, proving Theorem~\ref{thm:main-counting}(ii); and Section~\ref{subsec:counting-search} uses the resulting additive counter to find satisfying assignments of dense CNFs, completing the proof of Theorem~\ref{thm:main-sampler}.
\end{enumerate}

\subsection{Relative Counting for Bounded Read: Chebyshev Polynomials, Dependence Sets, and Cluster Expansion}
\label{subsec:counting-cluster}

High-precision counting ($|\wh{\mu} - \mu(F)| \le 2^{-r}\mu(F)$ for large $r$, say $r = \Theta(L)$) for read-$k$ DNFs is not handled by truncation. For \emph{additive} error one may truncate terms wider than $O(L + r)$, but this leaves width $\Theta(L)$, where width-sensitive counters (such as Theorem~\ref{thm:width-sampler} or \cite{GMR13}) take time $2^{\Omega(r\log r)}$ or $2^{\Omega(L\log r)}$; for \emph{relative} error truncation is not available at all, since every term may be wide. Instead, we approximate the zero-hit indicator $\ind_{\{X = 0\}}$ ($X = \sum_{i=1}^s T_i$) by a polynomial in $X$ of degree $O(kr/\log(2k))$ whose error is proportional to $\Pr[X > 0]$, and recover its binomial moments in time linear in $s$ via a bivariate cluster expansion.

The argument never uses that the $T_i$ are conjunctions. It needs bounded read and a way to localize dependence, and we state it in that generality, which also covers unions of affine subspaces (Theorem~\ref{thm:main-affine}).

\paragraph{Setting.}
Let $T_1, \dots, T_s : \{-1,1\}^n \to \{0,1\}$ be events on a uniform input $x$, where $T_i$ depends only on the coordinates in a given set $V_i \subseteq [n]$ and every coordinate lies in at most $k$ of the sets $V_i$. Write
\[
X = \sum_{i=1}^s T_i, \qquad \mu = \Pr[X > 0], \qquad p(C) = \E\Big[\prod_{i \in C} T_i\Big] \quad (C \subseteq [s],\ p(\emptyset) = 1), \qquad p_i = p(\{i\}).
\]
Discard events with $p_i = 0$, return $0$ if none remain, and return $1$ if some $p_i = 1$. For the remaining events put $w_i := \lceil\log(1/p_i)\rceil \ge 1$ and $w(C) := \sum_{i \in C} w_i$, so that $p_i \le 2^{1 - w_i}$. When the $T_i$ are the terms of a normalized DNF, $w_i = |V_i|$ is the width, in agreement with our earlier notation. We write $N_{\mathrm{in}} \ge n + s + 2$ for the bit length of the input, and keep $L = \lceil\log(n + s + 2)\rceil$.

\begin{definition}[Dependence Sets]
\label{def:dependence-sets}
A family $(P(C))_{C \subseteq [s]}$ of subsets of $[n]$ is a \emph{system of dependence sets of slack $b \ge 1$} for the events $T_1, \dots, T_s$ if for all $C \subseteq D \subseteq [s]$:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item $P(C) \subseteq P(D)$ and $|P(C)| \le b\, w(C)$;
\item the random vector $(T_i)_{i \in C}$ is independent of the coordinates $(x_v)_{v \notin P(C)}$.
\end{enumerate}
\end{definition}

For the terms of a DNF one takes $P(C) = \bigcup_{i \in C} V_i$, which has slack $1$. The point of the definition is that $P(C)$ may be much smaller than the union of the supports: a parity of $n$ bits depends on all of them, yet it is independent of any $n - 1$ of them, so a single coordinate serves as its dependence set.

\begin{theorem}[Relative Counting with Dependence Sets]
\label{thm:dependence-sets}
Fix integers $k, r, b \ge 1$. Suppose the events $T_1, \dots, T_s$ above have read at most $k$ and admit a system of dependence sets of slack $b$, and that $P(C)$ and the dyadic rational $p(C)$ can be computed in time $2^{O(|C|)} N_{\mathrm{in}}^{O(1)}$. Then one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu| \le 2^{-r}\mu$ in time
\[
N_{\mathrm{in}}^{O(1)} \cdot 2^{O\left(bk \,+\, kr\,\frac{\log(2kb)}{\log(2k)}\right)}.
\]
\end{theorem}

Before the proof we record the two applications.

\begin{theorem}[Unions of Affine Subspaces]
\label{thm:affine-unions}
Let $A_1 y = b_1, \dots, A_s y = b_s$ be systems of linear equations over $\F_2$ in variables $y \in \F_2^n$ such that every variable has a nonzero coefficient in at most $k \ge 1$ of the systems, and let $\mu$ be the probability that a uniform $y$ satisfies at least one system. For every integer $r \ge 1$, one can deterministically compute $\wh{\mu}$ with $|\wh{\mu} - \mu| \le 2^{-r}\mu$ in time $N_{\mathrm{in}}^{O(1)} \cdot 2^{O(kr)}$. There is no restriction on the ranks of the systems or on the number of variables in an equation.
\end{theorem}

\begin{proof}
Identify $\F_2^n$ with $\{-1,1\}^n$ via $x_v = (-1)^{y_v}$, let $T_i$ indicate $A_i y = b_i$, and let $V_i$ be the set of nonzero columns of $A_i$. For $C \subseteq [s]$ let $A_C$ be the matrix obtained by stacking the rows of all $A_i$, $i \in C$. Gaussian elimination decides whether the stacked system is consistent and gives $p(C) = 2^{-\mathrm{rank}(A_C)}$ if it is and $p(C) = 0$ otherwise; in particular $w_i = \mathrm{rank}(A_i)$ for every retained system.

Scan the columns of $A_C$ from left to right and let $P(C)$ be the set of \emph{pivot columns}: those columns not in the span of the columns to their left. If $C \subseteq D$, a column of $A_D$ in the span of its predecessors remains so after deleting the rows outside $A_C$, so $P(C) \subseteq P(D)$; and $|P(C)| = \mathrm{rank}(A_C) \le \sum_{i \in C}\mathrm{rank}(A_i) = w(C)$. This is (D1) with $b = 1$. For (D2), the pivot columns form a basis of the column space $W$ of $A_C$. Fix the coordinates of $y$ outside $P(C)$ arbitrarily; their contribution to $A_C y$ is some vector $c \in W$, while the contribution of the uniform pivot coordinates is uniform on $W$. Hence $A_C y$ is uniform on $c + W = W$ whatever the fixing, and so the joint law of $(T_i)_{i \in C}$, which is a function of $A_C y$, does not depend on it. Theorem~\ref{thm:dependence-sets} with $b = 1$ gives time $N_{\mathrm{in}}^{O(1)} 2^{O(k + kr)}$.
\end{proof}

\begin{remark}[The Joint Condition and the Succinctness of Affine Systems]
\label{rem:affine-remarks}
Condition (D2) cannot be replaced by a condition on single events. Consider the three parity tests $y_1 + y_2 = 0$, $y_1 + y_3 = 0$, and $y_2 + y_3 = 0$. Any two are independent, yet the first two determine the third. In isolation each of the first two has pivot set $\{1\}$, which the third test's support $\{2, 3\}$ avoids; but their stack has pivots $\{1, 2\}$, which exposes the third test through coordinate $2$. The joint probability is $1/4$, not $1/8$.

The affine representation can be exponentially more succinct than a DNF: prescribing one parity on each of two disjoint blocks of $m$ bits is a single system of two equations, while any DNF for it needs $2^{2m-2}$ terms, since every term implying both parities must fix all $2m$ bits. Even when each equation involves many variables, the rank bounds the number of coordinates through which other systems can interact with a given one, and this is all the algorithm uses.
\end{remark}

\begin{corollary}[Read-$k$ DNFs: Proof of Theorem~\ref{thm:main-counting}(i)]
\label{cor:readk-fptas}
For an arbitrary-width DNF $F$ of $s$ terms on $n$ variables with read at most $k$ and every $0 < \epsilon \le 1/2$, deterministic relative $\epsilon$-approximate counting runs in time $(ns)^{O(1)} (1/\epsilon)^{O(k)}$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:dependence-sets} to the terms of $F$ with $P(C) = \bigcup_{i \in C} V_i$ (so $b = 1$, and $p(C)$ is $2^{-|P(C)|}$ or $0$) and $r = \lceil\log(1/\epsilon)\rceil$; equivalently, view each term as a system of single-variable equations in Theorem~\ref{thm:affine-unions}.
\end{proof}

\begin{theorem}[High-Precision Read-$k$ Additive Counter]
\label{thm:readk-additive}
Given an arbitrary-width DNF $F = \bigvee_{i=1}^s T_i$ on $n$ variables of read at most $k \ge 1$ and an integer $r \ge 1$, one can deterministically compute $\wh{\mu} \in [0,1]$ satisfying $|\wh{\mu} - \mu(F)| \le 2^{-r}$ in time
\[
T_k(N, r) = 2^{O(L + k r)}.
\]
\end{theorem}

\begin{proof}
This is Corollary~\ref{cor:readk-fptas} with $\epsilon = 2^{-r}$, since $\mu(F) \le 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dependence-sets}]
Let $S = \sum_{i=1}^s p_i$, $u = S/k$, and $R = r + 3$.

\smallskip\noindent\emph{Step 0: The dense case, and an exponential moment charged to $\mu$.}
By Lemma~\ref{lem:readk-holder}(1) and (4), for every $\theta \ge 0$ and $a := e^{k\theta}$,
\[
1 - \mu = \Pr[X = 0] \le e^{-u}, \qquad \E[e^{\theta X}] \le e^{(a - 1)u}.
\]
If $u \ge R$, return $\wh{\mu} = 1$: then $1 - \mu \le e^{-R}$, so the relative error is at most $e^{-R}/(1 - e^{-R}) = 1/(e^R - 1) < 2^{-r}$. Assume henceforth $u < R$. Subtracting the atom at $X = 0$ and using $1 - e^{-u} \ge u e^{-u}$ and $e^v - 1 \le v e^v$ for $v \ge 0$,
\begin{equation}
\label{eq:relative-mgf}
\E\big[e^{\theta X}\ind_{\{X > 0\}}\big] = \mu + \E[e^{\theta X}] - 1 \le \mu + (a - 1)u\, e^{(a-1)u} \le \mu + (a - 1)\mu\, e^{au} \le \mu\, a\, e^{aR}.
\end{equation}
This is the source of \emph{relative} error: every tail estimate below is taken on the event $\{X > 0\}$ and is therefore proportional to $\mu$.

\smallskip\noindent\emph{Step 1: A polynomial that is small at every positive integer.}
We need a polynomial $\Psi$ with $\Psi(0) = 1$ that is small on all positive integers in a range of length $\Theta(k^2 r/\log^2(2k))$ and has degree only $O(kr/\log(2k))$; this is the degree scale of approximate OR \cite{dW08}. Let $\mathrm{Ch}_m$ denote the Chebyshev polynomial of degree $m$, determined by $\mathrm{Ch}_0 = 1$, $\mathrm{Ch}_1(y) = y$, $\mathrm{Ch}_{m+1} = 2y\,\mathrm{Ch}_m - \mathrm{Ch}_{m-1}$, so that $\mathrm{Ch}_m(\cos v) = \cos(mv)$ and $\mathrm{Ch}_m(\cosh v) = \cosh(mv)$. Put
\[
\ell = \lceil\log(2k)\rceil, \qquad \lambda = \lceil 2048k/\ell\rceil, \qquad B = R\lambda^2, \qquad \Lambda_j = 2^j R, \qquad m_j = \big\lceil 4R\sqrt{B/\Lambda_j}\,\big\rceil,
\]
using all scales $j \ge 0$ with $\Lambda_j < B$, and define
\[
\Psi(x) := \prod_{i=1}^{R}\Big(1 - \frac{x}{i}\Big) \cdot \prod_{j : \Lambda_j < B} \frac{\mathrm{Ch}_{m_j}\big((B + \Lambda_j - 2x)/(B - \Lambda_j)\big)}{\mathrm{Ch}_{m_j}\big((B + \Lambda_j)/(B - \Lambda_j)\big)}, \qquad d := \deg\Psi = R + \sum_j m_j.
\]
The first product forces $\Psi(0) = 1$ and $\Psi(1) = \dots = \Psi(R) = 0$; the factor at scale $j$ takes over once $x \ge \Lambda_j$. We claim:
\begin{enumerate}[label=(P\arabic*),leftmargin=3em]
\item $|\Psi(x)| \le 2^{-7R}$ for every integer $R < x \le B$, and $|\Psi(x)| \le 1$ for every integer $0 \le x \le B$;
\item $R \le d \le 19R\lambda$, hence $d = O(kr/\ell)$, $d \le B$, and $100kd \le \ell B$;
\item $|\Psi(x)| \le (4ex/B)^d$ for every real $x > B$;
\item $\Psi(x) = \sum_{j=0}^d c_j\binom{x}{j}$ with $|c_j| \le 2^j$.
\end{enumerate}
For (P1), the argument of the $j$-th numerator decreases from $(B + \Lambda_j)/(B - \Lambda_j)$ at $x = 0$ through $1$ at $x = \Lambda_j$ to $-1$ at $x = B$, so each ratio has magnitude at most $1$ on $[0, B]$, and on $[\Lambda_j, B]$ its numerator has magnitude at most $1$. Writing $y = \Lambda_j/B$, we have $\mathrm{arcosh}\frac{1+y}{1-y} = \ln\frac{1 + \sqrt{y}}{1 - \sqrt{y}} \ge 2\sqrt{y}$, so the denominator is $\cosh\big(m_j\,\mathrm{arcosh}\frac{1+y}{1-y}\big) \ge \frac{1}{2}e^{2m_j\sqrt{y}} \ge \frac{1}{2}e^{8R}$. For an integer $R < x \le B$ let $q \ge 1$ be the number of scales with $\Lambda_j \le x$; then $x/R \le 2^q$, and since $\prod_{i=1}^R |1 - x/i| = \binom{x-1}{R} \le (ex/R)^R$,
\[
|\Psi(x)| \le \binom{x - 1}{R}\big(2e^{-8R}\big)^q \le (e 2^q)^R\, 2^{-10Rq} \le 2^{-7R}.
\]
For (P2), $\sqrt{B/\Lambda_j} = \lambda 2^{-j/2} > 1$ gives $m_j \le 5R\lambda 2^{-j/2}$, so $d \le R + 5R\lambda/(1 - 2^{-1/2}) \le 19R\lambda$; then $100kd \le 1900kR\lambda \le \ell R\lambda^2$ because $\ell\lambda \ge 2048k$, and $d \le B$ because $\lambda \ge 19$. For (P3), interpolate $\Psi$ at the $d + 1$ integer nodes $j\lfloor B/d\rfloor$, $0 \le j \le d$, which lie in $[0, B]$ and have spacing at least $B/(2d)$. In the Lagrange formula the $j$-th denominator has magnitude at least $(B/(2d))^d j!(d - j)!$, each numerator is at most $x^d$, and $|\Psi| \le 1$ at the nodes by (P1), so
\[
|\Psi(x)| \le \Big(\frac{2dx}{B}\Big)^d \sum_{j=0}^d \frac{1}{j!(d-j)!} = \Big(\frac{2dx}{B}\Big)^d\frac{2^d}{d!} \le \Big(\frac{4ex}{B}\Big)^d.
\]
For (P4), Newton's forward-difference formula gives $c_j = \sum_{i=0}^j (-1)^{j-i}\binom{j}{i}\Psi(i)$, and $|\Psi(i)| \le 1$ for the integers $0 \le i \le d \le B$.

Now take $\theta := \ln(2k)/(2k)$, so $a = \sqrt{2k}$. Since $\ell \le 2\log(2k)$ we have $\theta \ge \ell/(6k)$, and so $\theta B \ge 100d/6$ by (P2); also $\ell \le 3\sqrt{k}$ gives $\theta B \ge 2048^2 kR/(6\ell) \ge 16aR$. In particular $d\ln(x/B) \le \theta(x - B)$ for $x > B$. Because $\Psi(0) = 1$ and $\Psi$ vanishes at $1, \dots, R$, (P1), (P3), and~\eqref{eq:relative-mgf} give
\begin{equation}
\label{eq:cheb-error}
\begin{aligned}
\big|\E[\Psi(X)] - (1 - \mu)\big| = \big|\E[\Psi(X)\ind_{\{X > 0\}}]\big| &\le 2^{-7R}\mu + (4e)^d e^{-\theta B}\,\E\big[e^{\theta X}\ind_{\{X > 0\}}\big] \\
&\le \mu\big(2^{-7R} + e^{3d + 2aR - \theta B}\big) < 2^{-r-2}\mu,
\end{aligned}
\end{equation}
since $3d + 2aR - \theta B \le 3d - \frac{7}{8}\theta B \le -11d \le -11R$. By (P4), it therefore suffices to compute the binomial moments $\E\binom{X}{j}$, $0 \le j \le d$, to a precision fixed in Step~5. The coefficients of $\Psi$ are rationals of bit length polynomial in $k$ and $r$, obtained by running the three-term recurrence on the polynomials $(B - \Lambda_j)^m\,\mathrm{Ch}_m\big((B + \Lambda_j - 2x)/(B - \Lambda_j)\big)$, which have integer coefficients; $m_j$ is the least integer with $m_j^2\Lambda_j \ge 16R^2 B$.

\smallskip\noindent\emph{Step 2: The case where every event is very rare.}
Put $\Gamma := L + d\lceil\log(2kb)\rceil$. The moment computation below loses an additive error of order $2^{-O(\Gamma)}$, which is acceptable only if $\mu \ge 2^{-O(\Gamma)}$. Suppose instead that $\max_i p_i < 2^{-8\Gamma}$. Order the events by increasing $p_i$, and for each $i$ let
\[
H_i := \big\{j < i : |V_j \cap P(\{i\})| \ge \tfrac{1}{2}\log(1/p_i)\big\}, \qquad \wh{\mu} := \sum_{i=1}^s \Pr\big[T_i = 1 \text{ and } T_j = 0 \text{ for all } j \in H_i\big].
\]
Each coordinate of $P(\{i\})$ lies in at most $k$ supports, so $\sum_j |V_j \cap P(\{i\})| \le kb\,w_i \le 2kb\log(1/p_i)$, whence $|H_i| \le 4bk$. Each summand equals $\sum_{J \subseteq H_i} (-1)^{|J|} p(J \cup \{i\})$, so $\wh{\mu}$ is computed in time $2^{O(bk)} N_{\mathrm{in}}^{O(1)}$. The exact first-hit decomposition $\mu = \sum_i \Pr[T_i = 1,\ T_j = 0\ \forall j < i]$ shows $\wh{\mu} \ge \mu$, with excess at most $\sum_i \sum_{j < i,\, j \notin H_i} \Pr[T_i = T_j = 1]$. Fix such a pair and let $m = |V_j \cap P(\{i\})| < \frac{1}{2}\log(1/p_i)$. By (D2) the coordinates outside $P(\{i\})$ remain uniform given $T_i = 1$; for each fixing of them, the maximum of $T_j$ over the $2^m$ settings of its remaining coordinates is at most the sum over those settings, and averaging this sum gives $2^m p_j$. Hence
\[
\Pr[T_j = 1 \mid T_i = 1] \le 2^m p_j \le p_i^{-1/2} p_i = \sqrt{p_i} < 2^{-4\Gamma},
\]
and since $p_i \le \mu$, summing over at most $s^2 \le 2^{2L}$ pairs gives $0 \le \wh{\mu} - \mu \le s^2 2^{-4\Gamma}\mu < 2^{-r}\mu$. In the remaining case, which we assume from now on, $\mu \ge \max_i p_i \ge 2^{-8\Gamma}$.

\smallskip\noindent\emph{Step 3: Exploring dependence, and a ratio bound in a weighted coefficient norm.}
Computing $\E\binom{X}{j}$ by summing over all $j$-subsets of $[s]$ would take $s^{\Theta(d)}$ time. To restrict to ``connected'' subsets and to prune events of small probability automatically, introduce an auxiliary variable $z$ recording the weight $w$ and define, for every $U \subseteq [s]$,
\[
Z_U(t, z) := \E\!\left[\prod_{i \in U} \big(1 + t z^{w_i} T_i(x)\big)\right] = \sum_{I \subseteq U} t^{|I|} z^{w(I)} p(I),
\]
so that $Z_{[s]}(t, 1) = \E[(1 + t)^X] = \sum_{j} \E\binom{X}{j} t^j$. We work throughout with polynomials in $z$ and $t$ modulo $t^{d+1}$; inverses, logarithms, and exponentials are the finite formal series in $t$ around the constant term $1$.

For $U \subseteq [s]$, $i \in U$, and $I \subseteq U$ containing $i$, the following \emph{exploration} decides which events must be examined together with $i$. Start with $C = \{i\}$ and $D = \emptyset$. While some $j \in U \setminus (C \cup D)$ has $V_j \cap P(C) \ne \emptyset$, take the least such $j$, and add it to $C$ if $j \in I$ and to $D$ otherwise. Let $(C, D)$ be the final pair. Three facts follow from (D1)--(D2):
\begin{enumerate}[label=(E\arabic*),leftmargin=3em]
\item Every examined index has a support meeting the final $P(C)$, since the sets $P(\cdot)$ only grow. As each coordinate lies in at most $k$ supports, $|C| + |D| - 1 \le k|P(C)| \le bk\,w(C)$.
\item Rerunning the exploration with $I$ replaced by the final $C$ asks the same questions and receives the same answers. Hence $D = D(C)$ is determined by $C$ (given $U$ and $i$), and the sets $I$ leading to the final set $C$ are exactly $I = C \cup J$ with $J \subseteq U \setminus (C \cup D(C))$.
\item For such $I$, every $j \in J$ has $V_j \cap P(C) = \emptyset$, so $(T_j)_{j \in J}$ is a function of coordinates outside $P(C)$ and is independent of $(T_i)_{i \in C}$. Hence $p(I) = p(C)\,p(J)$.
\end{enumerate}
Grouping the subsets $I \ni i$ of $U$ by the outcome $C$ of their exploration therefore gives the exact identity
\begin{equation}
\label{eq:cluster-identity}
\frac{Z_U}{Z_{U \setminus \{i\}}} - 1 = \sum_{C} t^{|C|} z^{w(C)} p(C)\,\frac{Z_{U \setminus (C \cup D(C))}}{Z_{U \setminus \{i\}}},
\end{equation}
the sum being over all possible outcomes $C$. Set
\[
\tau := \frac{1}{1000\,bk^2}, \qquad \rho := 2^{1/(2k)}, \qquad \|G\|_* := \sum_{j, m} \big|[t^j z^m]G\big|\,\tau^j\rho^m,
\]
where $[t^j z^m]G$ denotes a coefficient. The norm $\|\cdot\|_*$ is submultiplicative, and truncation modulo $t^{d+1}$ only discards terms. We prove by induction on $|U|$ that
\begin{equation}
\label{eq:ratio-bound}
\Big\|\frac{Z_U}{Z_{U \setminus \{i\}}} - 1\Big\|_* \le 2\tau \qquad \text{for all } i \in U \subseteq [s].
\end{equation}
In~\eqref{eq:cluster-identity}, delete the elements of $(C \cup D(C)) \setminus \{i\}$ from $U \setminus \{i\}$ one at a time. This writes the last ratio as a product of at most $bk\,w(C)$ inverses of ratios on smaller sets (none at all if $U = \{i\}$), each of norm at most $(1 - 2\tau)^{-1}$ by the induction hypothesis and the geometric series. By Lemma~\ref{lem:readk-holder}(5), $p(C) \le \prod_{i \in C} p_i^{1/k} \le 2^{(|C| - w(C))/k}$. Using $-\ln(1 - 2\tau) \le 4\tau$, the summand for $C$ has norm at most
\[
\tau^{|C|}\rho^{w(C)}\, 2^{(|C| - w(C))/k}\, e^{4\tau bk\,w(C)} \le (2\tau)^{|C|}\exp\Big(\Big(-\frac{\ln 2}{2k} + 4\tau bk\Big)w(C)\Big) \le (2\tau)^{|C|} e^{-w(C)/(4k)}.
\]
To sum over $C$, consider the following experiment: include $i$, and include every other index of $U$ in a random set $I$ independently with probability $2\tau$. By (E2), the exploration of $I$ ends with a given $C$ exactly when the examined indices in $C$ are included and those in $D(C)$ are not, which has probability
\[
(2\tau)^{|C| - 1}(1 - 2\tau)^{|D(C)|} \ge (2\tau)^{|C|-1} e^{-4\tau bk\,w(C)} \ge (2\tau)^{|C| - 1} e^{-w(C)/(4k)},
\]
using (E1) and $4\tau bk \le 1/(4k)$. So each summand has norm at most $2\tau$ times the probability of its outcome, and these probabilities sum to at most $1$. This proves~\eqref{eq:ratio-bound}. Telescoping $Z_{[s]}$ down to $Z_\emptyset = 1$ writes $\ln Z_{[s]}$ as a sum of $s$ logarithms of ratios, each of norm at most $\sum_{j \ge 1}(2\tau)^j/j \le 4\tau$, so
\begin{equation}
\label{eq:log-norm}
\big\|\ln Z_{[s]}\big\|_* \le 4s\tau.
\end{equation}

\smallskip\noindent\emph{Step 4: Subset inversion and which subsets contribute.}
For nonempty $C \subseteq [s]$ define $Q_C(t, z) := \sum_{U \subseteq C} (-1)^{|C| - |U|} \ln Z_U(t, z)$, so that $\ln Z_{[s]} = \sum_{\emptyset \ne C \subseteq [s]} Q_C$ by subset inversion; the use of the logarithm to isolate connected contributions follows \cite{PR17}. Two cancellations hold:
\begin{enumerate}[label=(Q\arabic*),leftmargin=3em]
\item Expanding $\ln Z_U = \sum_{j \ge 1} (-1)^{j+1}(Z_U - 1)^j/j$, any product of nonempty subsets whose union omits some element $v \in C$ appears for both choices of whether $v \in U$, with opposite signs. Hence every surviving monomial of $Q_C$ has $t$-degree at least $|C|$ and $z$-degree at least $w(C)$.
\item If $C = C_1 \sqcup C_2$ with both parts nonempty and $(T_i)_{i \in C_1}$ independent of $(T_i)_{i \in C_2}$, then $Z_U = Z_{U \cap C_1} Z_{U \cap C_2}$ for every $U \subseteq C$, the logarithm is additive, and each of its two pieces cancels in the alternating sum over the other part. Hence $Q_C = 0$.
\end{enumerate}
Now run the exploration in $U = [s]$ from the root $i = \min C$ with $I = C$. If it ends with a set $C' \subsetneq C$, the indices in $C \setminus C'$ were never examined, so their supports avoid $P(C')$ and by (D2) the events in $C \setminus C'$ are independent of those in $C'$; by (Q2), $Q_C = 0$. Therefore $Q_C \ne 0$ only if the exploration of $C$ recovers all of $C$, and such a $C$ is determined by its root together with its sequence of yes/no answers, which by (E1) has length at most $bk\,w(C)$ and contains $|C| - 1$ yes answers.

\smallskip\noindent\emph{Step 5: Truncation, enumeration, and precision.}
Set $M := 200k\Gamma$. Compute $\ln Z_{[s]}$ modulo $(t^{d+1}, z^{M+1})$, set $z = 1$, and exponentiate modulo $t^{d+1}$. By (Q1) only sets $C$ with $|C| \le d$ and $w(C) \le M$ contribute. Enumerate a root in $[s]$ and the positions of at most $d$ yes answers in a string of $bkM$ answers padded with no answers; replay the exploration against each string, and keep a string only if the exploration stops within the budgets $|C| \le d$ and $w(C) \le M$, its root is $\min C$, and all unread answers are no. Each contributing $C$ is kept exactly once, and the number of candidates is at most
\[
s(d+1)\left(\frac{e\,bkM}{d}\right)^d = 2^{O(\Gamma)},
\]
using $M/d = 200k(L/d + \lceil\log(2kb)\rceil)$ and $d\log(1 + L/d) = O(L)$. For each kept $C$, compute $Q_C$ modulo $(t^{d+1}, z^{M+1})$ from the at most $3^d$ pairs $I \subseteq U \subseteq C$ in exact rational arithmetic, in time $2^{O(d)}\mathrm{poly}(N_{\mathrm{in}}, M)$ including the calls for $P(\cdot)$ and $p(\cdot)$. All probabilities have denominator $2^n$, the truncated logarithms admit the common denominator $2^{nd}d!$, and all bit lengths stay polynomial.

For the precision, every discarded monomial of $\ln Z_{[s]}$ has $t$-degree at most $d$ and $z$-degree greater than $M$, so by~\eqref{eq:log-norm} the discarded series $E(t)$, after setting $z = 1$, has coefficient $\ell_1$-norm
\[
\|E\|_1 \le 4s\tau\cdot\tau^{-d}\rho^{-M} \le 2^{-90\Gamma},
\]
because $4s\tau \le 2^L$, $\log(1/\tau) \le 10\lceil\log(2kb)\rceil$, and $\rho^{-M} = 2^{-100\Gamma}$. The computed series is $Z_{[s]}(t, 1)\exp(-E(t))$ modulo $t^{d+1}$. The exact moment vector has $\ell_1$-norm
\[
\sum_{j=0}^d \E\binom{X}{j} \le k^d\,\E\big[(1 + 1/k)^X\big] \le k^d \exp\big(((1 + 1/k)^k - 1)u\big) \le k^d e^{2R}
\]
by Lemma~\ref{lem:readk-holder}(4), so by submultiplicativity and (P4) the resulting error in $\E[\Psi(X)]$ is at most
\[
2^d k^d e^{2R}\big(e^{\|E\|_1} - 1\big) \le 2^{5\Gamma + 1}\|E\|_1 \le 2^{-r-2}\mu,
\]
using $k^d \le 2^\Gamma$, $R \le d \le \Gamma$, and $\mu \ge 2^{-8\Gamma}$ from Step~2. Return one minus the computed value of $\E[\Psi(X)]$, clipped to $[0,1]$. With~\eqref{eq:cheb-error} the total error is below $2^{-r}\mu$. The running time is $N_{\mathrm{in}}^{O(1)} 2^{O(\Gamma + bk)}$, and substituting $\Gamma = L + d\lceil\log(2kb)\rceil$ with $d = O(kr/\log(2k))$ gives the theorem. The logarithm is used only for formal power series around $t = 0$: no zero-free region is required.
\end{proof}

\begin{remark}[The Orthogonal-Polynomial Alternative]
\label{rem:meixner}
A shorter route to \emph{additive} error uses normalized partial sums of the Meixner polynomials $M_j(x) = \sum_{i=0}^j \binom{j}{i}(-1/k)^i\binom{x}{i}$, which are orthogonal under the geometric weight $q^x$ with $q = \frac{k}{k+1}$: $\sum_{x \ge 0} q^x M_j(x) M_l(x) = \ind_{\{j = l\}}\,q^{-j}/(1 - q)$. With $R_d(x) := \sum_{j=0}^d q^j M_j(x) / \sum_{j=0}^d q^j$ one gets $R_d(0) = 1$ and $\sum_{x \ge 1} q^x R_d(x)^2 = q^{d+1}/(1 - q^{d+1})$, and combining the envelope $\Pr[X = x] \le \E[q^{-X}]\,q^x \le e^{2S/k} q^x$ from Lemma~\ref{lem:readk-holder}(3) with the Cauchy--Schwarz inequality gives $|\E[R_d(X)] - \Pr[X = 0]| < 2^{-r-3}$ at degree $d = 32k(r+3)$ whenever $S < k(r+3)$ (larger $S$ being the dense case). This bound is a mean-square estimate against a fixed envelope and is not proportional to $\Pr[X > 0]$; the polynomial $\Psi$ of Step~1 is instead small \emph{pointwise} at every positive integer, which is what makes the error relative, and its degree is smaller by a factor $\log(2k)$. The same orthogonal-polynomial idea, with binomial in place of geometric weights, returns in Section~\ref{sec:moments}.
\end{remark}

\subsection{Beyond Bounded Read by Term Conditioning: Private Variables and Bounded-Read Tails}
\label{subsec:counting-private}

Theorem~\ref{thm:dependence-sets} gives relative counting when every variable has bounded read. To achieve relative error $2^{-r}$ ($r = \lceil\log(1/\epsilon)\rceil$) for formulas with unrestricted-read core variables (Theorem~\ref{thm:main-conditioned}), where no global read bound is available, we condition on the first satisfied term in a greedy peeling order and integrate out low-occurrence variables, using the additive form (Theorem~\ref{thm:readk-additive}) as a subroutine on the bounded-read tails.

\paragraph{1. Greedy ordering and first-true-term relative accounting.}
Recall from~\eqref{eq:H-load-def} that for $S \subseteq [s]$ and $i \in S$, setting $T_i = 1$ restricts surviving terms $j \in S \setminus \{i\}$ to the free variables $[n] \setminus V_i$ (keeping duplicates and empty survivors without merging); letting $b_{ij}(S)$ count private variables of survivor $j$ (free variables appearing in no other survivor), we set $h(i, S) := \sum_{j \in S \setminus \{i\}\text{ surviving}} 2^{-b_{ij}(S)}$. Deleting a competitor $l \in S \setminus \{i\}$ removes summands and can only increase $b_{ij}$ for remaining survivors, so $h(i, S') \le h(i, S)$ whenever $i \in S' \subseteq S$. Repeatedly placing a minimizer $\arg\min_{i \in S} h(i, S)$ last among the remaining positions and deleting it from $S$ therefore computes an optimal ordering $\pi$ in $\mathrm{poly}(n, s)$ time, achieving the minimax duality
\begin{equation}
\label{eq:H-minimax}
H = \min_{\pi} \max_{i \in [s]} h(i, S_i^\pi) = \max_{\emptyset \ne S \subseteq [s]} \min_{i \in S} h(i, S).
\end{equation}
(Indeed, in any order $\sigma$, the last element $i^*$ of $S$ satisfies $S \subseteq S_{i^*}^\sigma$, so $h(i^*, S_{i^*}^\sigma) \ge h(i^*, S) \ge \min_{i \in S} h(i, S)$.)

Relabel $T_1, \dots, T_s$ in this greedy order, so $S_i = [i]$ and $h(i, [i]) \le H$. Write $P = \sum_{i=1}^s p_i$, $X = \sum_{i=1}^s T_i$, and $q_i := \Pr[\forall j < i,\, T_j = 0 \mid T_i = 1]$. Partitioning $\{F = 1\}$ by the first satisfied term gives $\mu(F) = \sum_{i=1}^s p_i q_i$. Moreover, every surviving predecessor $j < i$ requires at least its $b_{ij}([i])$ private literals under $T_i = 1$, so $\sum_{j < i} \Pr[T_j = 1 \mid T_i = 1] \le h(i, [i]) \le H$ and hence
\[
\E[X^2] = P + 2\sum_{i=1}^s p_i \sum_{j < i} \Pr[T_j = 1 \mid T_i = 1] \le (1 + 2H)P.
\]
By Cauchy--Schwarz on $X\ind_{\{X > 0\}}$, $P^2 \le \E[X^2]\Pr[X > 0] \le (1 + 2H)P\,\mu(F)$, giving
\begin{equation}
\label{eq:P-relative-bridge}
P = \sum_{i=1}^s p_i \le (1 + 2H)\,\mu(F) \qquad (\text{and always } P \le s\,\mu(F)).
\end{equation}
Consequently, approximating every conditional no-hit probability $q_i$ to \emph{additive} error $\delta = 2^{-u}$ with $u = r + \lceil\log(1 + 2H)\rceil + 3$ yields $|\sum_{i=1}^s p_i \wh{q}_i - \mu(F)| \le \delta P \le 2^{-r-3}\mu(F) \le 2^{-r}\mu(F)$, with no dependence on the probability of the shortest term.

\paragraph{2. Exact private-bit integration, grouped Fourier budgets, and active-tail small bias.}
We now prove Theorem~\ref{thm:main-conditioned}(a). Fix $i \in [s]$ in a chosen ordering. If any surviving predecessor $j < i$ under $T_i = 1$ is empty, $q_i = 0$; if no predecessors survive, $q_i = 1$. Otherwise split the free coordinates $[n] \setminus V_i$ into the private coordinates $y$ (each appearing in exactly one survivor) and the remaining coordinates $x$. Each survivor $j$ factors as $A_j(x) B_j(y)$ where the private conjunctions $B_j(y)$ occupy pairwise disjoint coordinate sets and have probabilities $p_j' = \Pr_y[B_j(y) = 1] = 2^{-b_{ij}(S_i)}$. Integrating $y$ conditionally on $x$ reduces $q_i$ to the exact expectation
\begin{equation}
\label{eq:private-integrated-product}
q_i = \E_x\big[g_i(x)\big], \qquad g_i(x) := \prod_{j \text{ surviving}} \big(1 - p_j' A_j(x)\big) = \prod_{A} \big(1 - \lambda_A A(x)\big),
\end{equation}
where the final product groups survivors sharing the same nonprivate conjunction $A(x) \in \{0,1\}$, with $\lambda_A := 1 - \prod_{j : A_j = A} (1 - p_j') \in [0,1]$.

For any conjunction $A$ of width $v = |A|$, expanding $A(x) = \prod_{w \in \vars(A)} \frac{1 \pm x_w}{2}$ gives constant Fourier coefficient $1 - \lambda_A 2^{-v} \ge 0$ and $2^v - 1$ nonconstant coefficients of magnitude $\lambda_A 2^{-v}$, so $\|\wh{1 - \lambda_A A}\|_1 = 1 + (1 - 2^{1-v})\lambda_A$ for $v \ge 1$ (this equals $1$ when $v = 1$) and $1 - \lambda_\emptyset \le 1$ when $v = 0$. Submultiplicativity of $\|\wh{\cdot}\|_1$ bounds $\|\wh{g_i}\|_1$ by
\begin{equation}
\label{eq:Bstar-def}
B(i, S_i) := \prod_{A : |A| \ge 2} \big(1 + (1 - 2^{1-|A|})\lambda_A\big) \le \prod_{j} (1 + p_j') \le e^{h(i, S_i)}, \quad B_* := \min_{\pi} \max_{i \in [s]} B(i, S_i^\pi) \le e^H.
\end{equation}
The quantity $B(i, S)$ is also monotone under deleting a competitor $l \in S \setminus \{i\}$: whenever an old key $A$ belonged to two or more remaining survivors, every variable of $A$ still appears at least twice and stays nonprivate, so no old key can split. Old keys can only lose newly private variables (shrinking $|A|$ and $(1 - 2^{1-|A|})_+$, while also shrinking $p_j'$) or merge with other keys, where $1 + c\big(1 - \prod_m (1 - \lambda_m)\big) \le \prod_m (1 + c\lambda_m)$ for every $c \ge 0$. Hence the same greedy deletion algorithm computes an exact minimizing order for $B_*$ in $\mathrm{poly}(n, s)$ dyadic arithmetic. Using $P \le s\mu(F)$, setting conditional error $\delta = 2^{-r-2}/s$ and evaluating~\eqref{eq:private-integrated-product} over Lemma~\ref{lem:small-bias} at bias $\eta = \delta / B_*$ runs in time $2^{O(L + r + \log B_*)} \le 2^{O(L + r + H)}$, proving the first bound of Theorem~\ref{thm:main-conditioned}(a).

To obtain the second bound of Theorem~\ref{thm:main-conditioned}(a) when $H$ is large, return to the greedy order for $H$ ($u = r + \lceil\log(1+2H)\rceil + 3$, $\delta = 2^{-u}$) and observe that for each private assignment $y$, $\prod_j (1 - A_j(x)B_j(y)) = 1 - G_y(x)$ where $G_y(x) := \bigvee_{j : B_j(y) = 1} A_j(x)$ is a DNF of $Y(y) := \sum_j B_j(y)$ terms. Because the indicators $B_j(y)$ are mutually independent, $\E_y[2^{Y(y)}] = \prod_j (1 + p_j') \le e^H$, so with $M := \lceil 2H \rceil + u + 4$, Markov's inequality gives $\Pr_y[Y(y) > M] \le e^H 2^{-M} \le \delta/16$ (with no assumption on how the cores $A_j$ overlap). By Tal's small-bias sandwiching bound for depth-two circuits \cite[Theorem 51]{Tal17} (refining \cite{DETT10}), a single small-bias law $\mathcal{D}_\eta$ on $x$ with
\[
\eta = 2^{-C\log(2M)\log(2M/\delta)\log\log(4M)}
\]
($C > 0$ an absolute constant) fools $1 - G_y$ to error $\delta/2$ for \emph{every} $M$-term DNF $G_y$ of arbitrary width. Because $g_i(x) = \E_y[1 - G_y(x)]$, Fubini's theorem lets the algorithm evaluate the same formula $g_i(x)$ over $x \sim \mathcal{D}_\eta$, with no enumeration of $y$ and no union bound over private assignments, incurring error at most $\delta/2 + \Pr_y[Y > M] < \delta$. Writing $d_0 = \lceil\log(2 + H + r)\rceil$, we have $\log(2M) = O(d_0)$ and $u = O(r + d_0)$, so Lemma~\ref{lem:small-bias} runs in time $2^{O(L + d_0(d_0 + r)\log(2d_0))}$. Setting $r = \lceil\log(1/\epsilon)\rceil$ yields Theorem~\ref{thm:main-conditioned}(a).

\paragraph{3. Shared read-$\le k$ tail integration and preserving $J_k$.}
Replacing private variables ($k = 1$) by all variables of read at most $k$ handles unboundedly many active terms collapsing to the same core and yields Theorem~\ref{thm:main-conditioned}(b). We first record the direct \emph{additive} version on an arbitrary DNF without conditioning:

\begin{lemma}[Direct Additive Counter with Unrestricted-Read Cores]
\label{lem:direct-Jk-additive}
Let $F = \bigvee_{j=1}^s T_j$ be an arbitrary DNF, fix $k \ge 1$, let $Y \subseteq [n]$ be any set of variables each occurring in at most $k$ terms of $F$, factor $T_j = A_j(x)B_j(y)$ with $y$ on $Y$ and $x$ on $[n] \setminus Y$, and put $J := \sum_{A : |A| \ge 2} \min\big(1, \sum_{j : A_j = A} 2^{-|B_j|}\big)$. Then deterministic additive $2^{-v}$-counting on $F$ ($v \ge 1$) runs in time $2^{O(L + J + kv)}$.
\end{lemma}

\begin{proof}
Set $\delta = 2^{-v}$ and $M := \lceil 2J \rceil + k(v + 6)$. Partition width-$\ge 2$ core groups into \emph{heavy} groups ($\sum_{j : A_j = A} 2^{-|B_j|} \ge 1$, say $h$ of them) and \emph{light} groups (whose total tail probability sum is $s_{\mathrm{light}}$), so $h + s_{\mathrm{light}} = J$. For a uniform assignment $y$ to $Y$, call a core $A$ \emph{active} if $B_j(y) = 1$ for at least one $j$ with $A_j = A$. The number $D_{\mathrm{act}}(y)$ of distinct active width-$\ge 2$ cores satisfies $D_{\mathrm{act}}(y) \le h + Y_{\mathrm{light}}(y)$, where $Y_{\mathrm{light}}(y)$ counts active \emph{terms} across all light width-$\ge 2$ groups. Applying Lemma~\ref{lem:readk-holder}(2) to those light tail conjunctions gives $\E_y[2^{D_{\mathrm{act}}/k}] \le 2^{h/k} e^{s_{\mathrm{light}}/k} \le 2^{2J/k}$, so $\Pr_y[D_{\mathrm{act}}(y) > M] \le 2^{2J/k - M/k} \le \delta/16$.

For each fixed $y$ with $D_{\mathrm{act}}(y) \le M$, the outer no-hit indicator $\ind_{\{\forall j : B_j(y)=1 \implies A_j(x)=0\}}$ equals $0$ if an empty core is active, and otherwise factors over \emph{distinct} active cores as
\[
C_y(x) \prod_{\substack{A \text{ active},\, |A| \ge 2}} \big(1 - A(x)\big),
\]
where $C_y(x)$ is the conjunction forbidding all active single-literal cores ($\|\wh{C_y}\|_1 \le 1$) and each factor $1 - A(x)$ has $\|\wh{1 - A}\|_1 \le 2$. Hence its Fourier $\ell_1$-norm is at most $2^M$, and a single outer small-bias space $\mathcal{D}_\eta$ (Lemma~\ref{lem:small-bias}) with $\eta = 2^{-M - v - 4}$ fools every good-$y$ outer indicator to error $\delta/4$. Exchanging the order of averaging over $x$ and $y$: for each sampled $x \sim \mathcal{D}_\eta$, delete terms with $A_j(x) = 0$, run Theorem~\ref{thm:readk-additive} at precision $v + 4$ on the surviving read-$k$ disjunction of $B_j(y)$ on $Y$ (adding error $\le \delta/4$), subtract from $1$, and average over $x \sim \mathcal{D}_\eta$. Including $\Pr_y[D_{\mathrm{act}} > M] \le \delta/16$, the total additive error on $1 - \mu(F)$ is below $\delta = 2^{-v}$, in time $|\mathcal{D}_\eta|\cdot T_k(N, v + 4) = 2^{O(L + J + kv)} \cdot 2^{O(L + kv)} = 2^{O(L + J + kv)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-conditioned}(b)]
Let $Y_0 \subseteq [n]$ be the original variables of read at most $k$ in $F$, factor $T_j = A_j(x) B_j(y)$ with $b_j = |B_j| = |V_j \cap Y_0|$ and $p_j' = 2^{-b_j}$, and write $J = J_k$ as in~\eqref{eq:Jk-def} and $r = \lceil\log(1/\epsilon)\rceil$. When conditioning on $T_i = 1$, fixing $T_i$ can remove many $Y_0$-variables from a surviving predecessor $T_j$ and thereby increase its tail probability. Ordering terms by decreasing $b_j$ controls the sum of all such increases: if $b_i = 0$, $T_i$ fixes zero $Y_0$-variables; if $b_i > 0$ and $T_i$ fixes $t_j \le b_j \le b_i$ of survivor $j$'s $Y_0$-variables, convexity of $t \mapsto 2^{-b_j + t}$ on $[0, b_j]$ gives
\begin{equation}
\label{eq:convexity-loss}
2^{-b_j + t_j} - 2^{-b_j} \le (1 - 2^{-b_j})\frac{t_j}{b_j} \le \frac{t_j}{b_i}, \qquad \text{and} \qquad \sum_{j < i \text{ surviving}} \frac{t_j}{b_i} \le \frac{(k - 1)b_i}{b_i} = k - 1,
\end{equation}
since each of $T_i$'s $b_i$ variables in $Y_0$ occurs in at most $k - 1$ other terms.

To prevent the uncapped tail sum $\sum_j p_j'$ from entering the precision, partition the terms of $F$ by their original cores $A_j$ into three classes and process them sequentially, always estimating the probability of hitting the current part while avoiding all earlier parts:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item \emph{Short cores ($|A_j| \le 1$):} Let $s_{\mathrm{short}} = \sum_{j : |A_j| \le 1} p_j'$. If $s_{\mathrm{short}} \ge 1$, Lemma~\ref{lem:readk-holder}(1) ensures that some short-core tail $B_j(y)$ holds with probability at least $1 - e^{-1/k} \ge \frac{1}{2k}$, and given that $y$, its independent core $A_j(x)$ of width $\le 1$ holds with probability $\ge 1/2$, so $\mu(F) \ge \frac{1}{4k}$. In that case, running Lemma~\ref{lem:direct-Jk-additive} once on the entire formula $F$ at additive error $2^{-r}/(4k)$ achieves relative error $2^{-r}$ in time~\eqref{eq:main-conditioned-Jk}. Assume henceforth $s_{\mathrm{short}} < 1$, and order the short-core terms by decreasing $b_j$: by~\eqref{eq:convexity-loss} and~\eqref{eq:P-relative-bridge} applied to this subformula, their uncapped conditional tail sum is $< k$, their total weight $\sum p_i$ is at most $(1 + 2k)\mu(F)$, and every surviving short-core predecessor has core width $\le 1$ (contributing $0$ to the conditioned Lemma~\ref{lem:direct-Jk-additive} score).
\item \emph{Heavy groups ($|A| \ge 2$ with $\sum_{j : A_j = A} p_j' \ge 1$):} There are at most $J$ such groups. Process each heavy group $G_l$ (with common core $A$) as a single block by conditioning \emph{only on $A(x) = 1$}: its incremental first-hit mass equals $\Pr[A = 1]$ times the difference between the conditional no-hit probability of the union prior to $G_l$ and that of the union through $G_l$. By Lemma~\ref{lem:readk-holder}(1), $\Pr_y[\bigvee_{j \in G_l} B_j(y) = 1] \ge 1 - e^{-1/k} \ge \frac{1}{2k}$, so $\mu(F) \ge \Pr[A = 1]/(2k)$, i.e., $\Pr[A = 1] \le 2k\,\mu(F)$. Because $A(x) = 1$ fixes \emph{only} variables outside $Y_0$, no $Y_0$-tail loses a single literal, cores only shrink or merge, and subadditivity of $a \mapsto \min(1, a)$ keeps the Lemma~\ref{lem:direct-Jk-additive} score of both conditioned formulas at most $J$.
\item \emph{Light groups ($|A| \ge 2$ with $\sum_{j : A_j = A} p_j' < 1$):} Process all remaining terms individually in decreasing order of $b_j$. On this light subformula alone, the uncapped tail sum equals its capped sum $J_{\mathrm{light}} \le J$, so~\eqref{eq:convexity-loss} and~\eqref{eq:P-relative-bridge} bound the sum of their weights $\sum p_i$ by $(1 + 2(J + k))\mu(F)$. In the full conditional prefix under $T_i = 1$ (using $Y = Y_0 \setminus V_i$ in Lemma~\ref{lem:direct-Jk-additive}), surviving short cores still have core width $\le 1$ (cost $0$), the $h \le J - J_{\mathrm{light}}$ earlier heavy groups merge into at most $h$ groups each capped at $1$, and surviving earlier light terms have uncapped tail sum at most $J_{\mathrm{light}} + k - 1$ by~\eqref{eq:convexity-loss}, giving total Lemma~\ref{lem:direct-Jk-additive} score at most $h + J_{\mathrm{light}} + k - 1 = J + k - 1$.
\end{enumerate}
Across all three classes (including both subtractions per heavy group), the total weight multiplying our conditional no-hit estimates is at most $\big[(1 + 2k) + 4kJ + 1 + 2(J + k)\big]\mu(F) \le 16(k + 1)(J + 1)\mu(F)$. Running Lemma~\ref{lem:direct-Jk-additive} at additive precision $v = r + \lceil\log(16(k + 1)(J + 1))\rceil$ for each of the at most $s + 2J \le 3s$ conditional calls achieves relative error $2^{-r} \le \epsilon$ in time
\[
3s \cdot 2^{O(L + (J + k - 1) + k(r + \log(2 + J + k)))} = (ns)^{O(1)} \cdot 2^{O\big(J + k(\log(1/\epsilon) + \log(2 + J + k))\big)},
\]
proving Theorem~\ref{thm:main-conditioned}(b).

When $F$ has global read at most $k$, we have $Y_0 = [n]$, every core $A_j$ is empty, and $J_k = 0$, and~\eqref{eq:main-conditioned-Jk} becomes $(ns)^{O(1)}(1/\epsilon)^{O(k)} 2^{O(k\log(k+1))}$. This recovers Theorem~\ref{thm:main-counting}(i) up to the last factor; the direct argument of Corollary~\ref{cor:readk-fptas}, which needs no conditioning at all, removes it.
\end{proof}

\begin{remark}[Concrete Certificates and Separations Among $H$, $B_*$, and $J_k$]
\label{rem:parameter-separations}
Each conditioning refinement strictly expands the polynomial-time class:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \emph{Private literals vs.\ mutual killing:} If every term has at least $b \ge \log s - \log L$ variables occurring nowhere else in $F$, those variables remain private after any conditioning, giving $H \le (s - 1)2^{-b} \le L$ and a deterministic FPTAS regardless of how the remaining variables overlap. However, $H$ is strictly more general than counting private variables: on $s$ distinct full minterms over $\lceil\log s\rceil$ variables, no private variables exist at all, but conditioning on any term falsifies all others, giving $H = 0$.
\item \emph{Separating $B_*$ from $H$:} On three disjoint stars of $s/3$ spokes ($T_{a,j} = x_a \wedge y_{a,j}$ with fresh $y_{a,j}$), conditioning leaves cores $x_a$ of width $1$, so $H = \Theta(s)$ while $B_* = 1$.
\item \emph{Separating $J_2$ from $B_*$:} Take $h$ pairs of terms $g \wedge D_a \wedge z_a$ and $g \wedge D_a \wedge w_a$ ($a \in [h]$), sharing a common gate $g$, with disjoint width-$\lceil\log(2h)\rceil$ cores $D_a$ and fresh tails $z_a, w_a$. After the first removal, each remaining pair has width-$\ge 2$ core $D_a$ and two private tails, forcing $B_* \ge (1 + 3/8)^{h-1}$, whereas at $k = 2$ every variable of $D_a$ enters $Y_0$, collapsing all cores to width $\le 1$ ($g$) and giving $J_2 = 0$.
\end{enumerate}
\end{remark}

\subsection{Width-Sensitive Counting: A Formula-Independent Sample Family for First-Hit Laws}
\label{subsec:counting-sampler}

We now drop the read bound and count DNFs of bounded \emph{width}. The object we construct does not depend on the formula: it is a fixed multiset of sample points, each consisting of an assignment together with a partition of the variables, on which \emph{every} ordered list of narrow terms has approximately the right first-hit law. The number of terms affects only the cost of evaluating the list on each sample point.

\paragraph{Sample points.}
Let $T_1, \dots, T_m$ be an ordered list of consistent terms on $\{-1,1\}^n$, with first-hit index $Y(x) \in [m] \cup \{\bot\}$ as in Section~\ref{subsec:toolkit-firsthit}, and let $\mu = \Pr_x[Y(x) \ne \bot]$ be the probability of the disjunction. A \emph{sample point} is a pair $(x, \pi)$ of an assignment $x \in \{-1,1\}^n$ and a partition $\pi : [n] \to [t]$ of the variables into $t$ \emph{buckets}. Given a \emph{bucket bound} $d_b$, call a term \emph{admissible} for $\pi$ if it has at most $d_b$ variables in each bucket, and let $Y_\pi(x)$ be the least index of an admissible term satisfied by $x$, or $\bot$. Thus on each sample point we discard the terms that are spread badly over its partition and evaluate the rest.

\begin{theorem}[A Sample Family for First-Hit Laws]
\label{thm:first-hit-family}
Fix an integer $a \ge 1$. For every $n \ge 1$ and every integer $W \ge 2$ one can construct, in time $2^{O_a(W)}\mathrm{poly}(n)$, a multiset $\mathcal{S} = \mathcal{S}(n, W, a)$ of sample points indexed by $O_a(W + \log\log(n + 2))$ bits, with $t = O_a(W/\log W)$ buckets and bucket bound $d_b = O_a(\log W)$, such that for \emph{every} ordered list of consistent terms of width at most $W$ on $\{-1,1\}^n$, of any length,
\begin{equation}
\label{eq:first-hit-tv}
d_{\mathrm{TV}}\Big(\mathrm{Law}\big(Y_\pi(x)\big)_{(x, \pi) \sim \mathcal{S}},\ \mathrm{Law}\big(Y(x)\big)_{x \sim \{-1,1\}^n}\Big) \le W^{-a}\mu.
\end{equation}
\end{theorem}

Here $d_{\mathrm{TV}}$ is the largest difference in probability over sets of answers. Applying~\eqref{eq:first-hit-tv} to the single event $\{Y \ne \bot\}$ recovers relative counting:

\begin{theorem}[Width-sensitive counter]
\label{thm:width-sampler}
Let $a \ge 1$ be a fixed integer. Given a DNF $F$ of width at most $w$ with $s$ terms on $n$ variables and any integer $P \ge \max\{w, L\}$, where $L = \lceil\log(n + s + 2)\rceil$, one can deterministically compute $\wh\mu$ with $(1 - P^{-a})\mu(F) \le \wh\mu \le (1 + P^{-a})\mu(F)$ in time $2^{O_a(P)}$. In particular, the relative error is at most $\epsilon$ for every $\epsilon \ge P^{-a}$.
\end{theorem}

\begin{proof}
Enumerate $\mathcal{S}(n, P, a)$ and output the fraction of sample points $(x, \pi)$ on which some admissible term of $F$ is satisfied. There are $2^{O_a(P + \log\log(n+2))} = 2^{O_a(P)}$ sample points, since $P \ge L$, and each costs one scan of $F$.
\end{proof}

\begin{corollary}[Polynomial-time additive counting]
\label{cor:additive}
Fix an integer $a \ge 1$. For every DNF $F$ with $s$ terms on $n$ variables, every integer $L \ge \lceil\log(n + s + 2)\rceil$, and every $\epsilon \ge L^{-a}$, one can deterministically compute $\mu(F)$ to additive error $\epsilon$ in time $2^{O_a(L)}$. With $L = \lceil\log(n + s + 2)\rceil$ this is time $(n+s)^{O_a(1)}$, which is polynomial for every $\epsilon \ge 1/\mathrm{polylog}(n+s)$. The same holds for CNFs, by complementation.
\end{corollary}

\begin{proof}
It suffices to achieve additive error $L^{-a}$. Discard terms wider than $P = (a+3)L$, at additive cost at most $s2^{-P} \le 2^{-(a+2)L} \le L^{-a}/2$, and apply Theorem~\ref{thm:width-sampler} with this $P$ and exponent $a + 1$; its relative error $P^{-a-1} \le L^{-a}/2$ is also an additive error. For a CNF, apply this to the DNF of clause violations and subtract from one.
\end{proof}

For comparison, at polynomial size and inverse-polylogarithmic additive error the algorithm of Gopalan, Meka, and Reingold \cite{GMR13} runs in time $n^{\tilde{O}(\log\log n)}$; Corollary~\ref{cor:additive} has a constant exponent for each fixed $a$, though that constant is very large (see Remark~\ref{rem:sampler-constants}). The guarantee is additive: a single width-$n$ term has probability $2^{-n}$.

\begin{remark}[Uses of the First-Hit Law]
\label{rem:first-hit-uses}
(i) \emph{Prefixes and rewards.} Filtering commutes with taking a prefix of the list, so the same sample points estimate the probability of a hit in every prefix to relative error $W^{-a}$. If the terms carry rewards $r_1 \ge \dots \ge r_m \ge r_{m+1} = 0$, the expected largest available reward is $\sum_{j=1}^m (r_j - r_{j+1})\Pr[Y \in \{1, \dots, j\}]$, and averaging the best admissible reward over $\mathcal{S}$ approximates it to the same relative error. Individual indices can have arbitrarily small mass and receive no relative guarantee.

(ii) \emph{Implicit lists.} The algorithm never reads the list except to answer, for a sample point $(x, \pi)$, whether some admissible term is satisfied (or which is the first). A list given implicitly, possibly of superpolynomial length, is therefore as good as an explicit one whenever this query is tractable; Corollary~\ref{cor:paths} is an example.

(iii) \emph{The partition cannot be dropped from this construction.} Let $\mathcal{S}_*$ be the multiset of assignments occurring in $\mathcal{S}$. Since an admissible satisfied term is in particular satisfied,~\eqref{eq:first-hit-tv} gives $\Pr_{\mathcal{S}_*}[A] \ge (1 - W^{-a})\Pr[A]$ for every union $A$ of subcubes of codimension at most $W$. Consequently $\mathcal{S}_*$ fools, to total variation $W^{-a}$, every function whose value on each input is certified by at most $W$ of its coordinates (each fiber is then such a union; sum the deficits of the fibers that are under-sampled). There is no matching upper bound for general DNFs. Take $n = tW$ (which is at most $W^2$ once $W$ is large), so that no hashing of coordinates is needed and every partition has a bucket with at least $W$ coordinates. For each of the $2^{O_a(\log^2 W)}$ partitions occurring in $\mathcal{S}$ choose $W$ coordinates of a largest bucket; add one width-$W$ term for each of the $\mathrm{poly}(W)$ patterns that the construction below can produce on those coordinates. Every assignment of $\mathcal{S}_*$ satisfies the resulting DNF, whose true probability is $2^{-W + o(W)}$. This is consistent with Theorem~\ref{thm:first-hit-family}, because each such term is inadmissible for its own partition. The example concerns the family constructed here; we do not know whether some other family of comparable size fools narrow DNFs without any filtering.
\end{remark}

\paragraph{Strategy.}
The plan follows Luby and Veli\v{c}kovi\'c \cite{LV96} and Gopalan, Meka and Reingold \cite{GMR13}. Hash the variables into $t$ buckets so that a fixed term is admissible with high probability. Then construct a small sample space $\mathcal D$ under which every ordered list of width $d_b$ has nearly the right first-hit law, and use independent copies of $\mathcal D$ on the buckets; a hybrid argument replaces the uniform distribution bucket by bucket. Two observations make the cost $2^{O_a(W)}$ rather than $2^{O(W\log W)}$:
\begin{itemize}[leftmargin=2em]
\item Additive error $\delta$ for width-$d_b$ lists implies relative error $\delta 2^{d_b}$, since a nonempty width-$d_b$ list has hit probability at least $2^{-d_b}$. So $d_b$ may be as large as $\Theta(\log W)$ at polynomial cost.
\item With $d_b = \Theta_a(\log W)$ we need only $t = O_a(W/\log W)$ buckets, and enumerating all $t$-tuples from a sample space of size $\mathrm{poly}(W)$ costs $W^{O(t)} = 2^{O_a(W)}$.
\end{itemize}
The difficulty is to build $\mathcal D$: there are doubly-exponentially many width-$d_b$ lists, and a short list that agrees with the original one under the uniform distribution is not enough, because $\mathcal D$ might concentrate exactly where the two disagree. Lemma~\ref{lem:error-event} resolves this: the disagreement is confined to one event determined by the short list, so it suffices to fool short lists together with their error events, and there are only $2^{o(W)}$ of these.

\paragraph{Parameters.}
Round $W$ up to a power of two and, if necessary, up to a sufficiently large power of two depending on $a$; this only strengthens~\eqref{eq:first-hit-tv} and preserves all bounds. Put
\[
H = a + 6, \qquad \beta = \frac{1}{16H}, \qquad c = \frac{1}{8\lceil\log(2/\beta)\rceil}, \qquad d_b = \lfloor c\log W\rfloor, \qquad \delta = W^{-a-4},
\]
\[
\eta = W^{-H}, \qquad m_0 = \lceil W^{1/4}\rceil, \qquad Q = W^{a+9}, \qquad R_{\mathrm{rows}} = W^{2a+10}.
\]
With $K_\beta = (2/\beta)^{d_b} \le W^{1/8}$, Lemma~\ref{lem:error-event} applied at width $d_b$ gives a sublist of at most $K_\beta(2^{d_b}/\eta)^\beta \le W^{1/8 + (c + H)/(16H)} \le m_0$ terms, on at most $d_b m_0 = o(W)$ variables, with error event of probability at most $K_\beta\eta^{1-\beta} \le W^{3/16 - H} = o(\delta)$.

\paragraph{Step 1: One bucket.}
We first work on at most $N := 2^{24W}$ coordinates and build a distribution $\mathcal D$ on $\{-1,1\}^N$, samplable with $O_a(\log W)$ random bits, such that every ordered list of width at most $d_b$ satisfies
\begin{equation}
\label{eq:one-bucket}
d_{\mathrm{TV}}\big(\mathrm{Law}(Y(x))_{x \sim \mathcal D},\ \mathrm{Law}(Y(x))_{x \sim \{-1,1\}^N}\big) \le 3\delta.
\end{equation}

\smallskip\noindent\emph{Tests.} On an abstract set of $Q$ columns, enumerate every ordered list of at most $m_0$ terms of width at most $d_b$. For each such list include as tests the indicator of the event $B$ that the proof of Lemma~\ref{lem:error-event}, with $d = d_b$ and $\eta = W^{-H}$, constructs from this list taken as the kept list, and, for every set $\mathcal{J}$ of its positions together with $\bot$, the indicator that its first-hit index lies in $\mathcal{J}$. The number $M$ of tests satisfies $\log M = O_a(m_0\log^2 W) = o(W)$, and each test depends on $o(W)$ columns, so its truth table is computed in time $2^{o(W)}$.

\smallskip\noindent\emph{Rows.} We want $R_{\mathrm{rows}}$ rows $y^{(1)}, \dots, y^{(R_{\mathrm{rows}})} \in \{-1,1\}^Q$ such that every test's empirical mean over the rows is within $\delta$ of its uniform mean. For independent uniform rows, Hoeffding's inequality bounds the expected number of failing tests by $2M\exp(-2R_{\mathrm{rows}}\delta^2) = 2Me^{-2W^2} < 1$. We derandomize by the method of conditional expectations, fixing the bits one at a time so as not to increase this expectation; at the end it is an integer less than $1$, i.e., zero. For a test $f$ and a partially fixed matrix, the rows remain independent; each row's success probability $\theta_i$ is computed by scanning the relevant completions, and the law of the number of successes is read off from the polynomial $\prod_i(1 - \theta_i + \theta_i\xi)$ in an indeterminate $\xi$ by multiplying linear factors in exact rational arithmetic. The total time is $2^{o(W)}$.

\smallskip\noindent\emph{Coordinates.} As $Q$ is a power of two, construct $\F_Q$ deterministically in $\mathrm{poly}(Q)$ time and identify the $Q$ columns with $\F_Q$. Encode each coordinate $i \in \{0, \dots, N - 1\}$ by its base-$Q$ digits as the coefficients of a polynomial $\Pi_i$ of degree less than $24W$, and set $h_u(i) = \Pi_i(u)$ for $u \in \F_Q$. Two distinct coordinates collide under $h_u$ with probability at most $24W/Q$ over $u$, so $h_u$ fails to be injective on a fixed set of at most $W$ coordinates with probability at most $24W^3/Q = o(\delta)$. Let $\mathcal D$ be the law of $x$ with $x_i = y_{h_u(i)}$, where $u \in \F_Q$ and a row $y$ are uniform and independent.

Given a list of width at most $d_b$ on the $N$ coordinates, take the sublist $I$ and the event $B$ of Lemma~\ref{lem:error-event}. Whenever $h_u$ is injective on the variables of the sublist, the sublist and $B$ are renamings of an enumerated list and its error event. Hence, up to the $o(\delta)$ probability of a collision, the law of $Y_I$ under $\mathcal D$ is within $\delta$ of its uniform law, and $\Pr_{\mathcal D}[B] \le \Pr[B] + \delta$. Coupling $Y$ with $Y_I$ on the same input under each distribution, the two laws of $Y$ differ by at most $\Pr_{\mathcal D}[B] + \delta + \Pr[B] + o(\delta) \le 3\delta$, which is~\eqref{eq:one-bucket}.

\paragraph{Step 2: Partitions.}
Still on $N$ coordinates, let $t$ be the least power of two with $t \ge C W/\log W$, where the constant $C = C(a)$ is large enough that $c\log(cC/e) > a + 4$. Choose $u' \in \F_Q$ and a polynomial $\mathsf g$ of degree at most $d_b$ over $\F_Q$ uniformly, and put coordinate $i$ in the bucket named by the first $\log t$ bits of $\mathsf g(h_{u'}(i))$. Fix a term of width at most $W$. If $h_{u'}$ is injective on its variables, their buckets are $(d_b+1)$-wise independent and uniform, so the term is inadmissible with probability at most
\[
\rho_0 := \frac{24W^3}{Q} + t\binom{W}{d_b + 1}t^{-(d_b+1)} \le \frac{24W^3}{Q} + t\Big(\frac{eW}{(d_b+1)t}\Big)^{d_b+1} \le \frac{24W^3}{Q} + t\,W^{-c\log(cC/e)} = o(W^{-a}),
\]
using $d_b + 1 > c\log W$. For an input $x$ with $Y(x) = i \ne \bot$ we have $Y_\pi(x) = i$ as soon as the single term $T_i$ is admissible. Hence, for uniform $x$, filtering changes the first-hit index with probability at most $\rho_0\mu$ on average over $\pi$. This is the reason for working with the first-hit index: it does not matter that almost every partition discards some term.

\paragraph{Step 3: Replacing the buckets.}
Fix $\pi$ and write $U_j = \pi^{-1}(j)$ for its buckets. Draw independent copies of $\mathcal D$ and use the $j$-th copy only on the coordinates of $U_j$. Let $\nu_j$ be the law of $Y_\pi(x)$ when the first $j$ buckets are filled from their copies of $\mathcal D$ and the others uniformly, and let $\mu_j = 1 - \nu_j(\bot)$ be its hit probability. For every fixing of the buckets other than $U_{j+1}$, the admissible terms restrict to an ordered list of width at most $d_b$ on $U_{j+1}$ (delete the terms falsified by the fixing; a term all of whose literals outside $U_{j+1}$ are satisfied keeps only its literals in $U_{j+1}$, and becomes the empty, always satisfied, term if it has none), whose uniform hit probability is either zero, in which case the answer is $\bot$ under both distributions, or at least $2^{-d_b}$. By~\eqref{eq:one-bucket}, with $\gamma := 3\delta 2^{d_b}$,
\[
d_{\mathrm{TV}}(\nu_{j+1}, \nu_j) \le \gamma\mu_j, \qquad \mu_{j+1} \le (1 + \gamma)\mu_j.
\]
Summing the geometric series, $d_{\mathrm{TV}}(\nu_t, \nu_0) \le \alpha\mu_0$ with $\alpha := (1 + \gamma)^t - 1 \le e^{t\gamma} - 1 = o(W^{-a})$, because $2^{d_b} \le W$ and $t = O_a(W)$. Since $\mu_0 \le \mu$, Steps~2 and~3 together give total variation distance at most $(\rho_0 + \alpha)\mu \le W^{-a}\mu$. A sample point costs $O_a(\log^2 W)$ random bits for the partition and $O_a(t\log W) = O_a(W)$ for the buckets. This proves the theorem when $n \le 2^{24W}$.

\paragraph{Step 4: Arbitrarily many variables.}
If $n > N = 2^{24W}$, map the original coordinates to $N$ \emph{hashed coordinates} by a binary matrix $\mathsf h$ acting on the $\lceil\log n\rceil$-bit names of the coordinates, draw $(x', \pi')$ on the hashed coordinates as in Steps~1--3, and pull back: $x_v = x'_{\mathsf h(v)}$ and $\pi(v) = \pi'(\mathsf h(v))$. Admissibility is tested on the original coordinates. For fixed $\mathsf h$ and $\pi'$, substituting hashed variables into the admissible terms (deleting contradictions and merging repetitions) leaves terms with at most $d_b$ hashed coordinates per bucket, so Step~3 applies verbatim even when $\mathsf h$ has collisions: replacing a uniform $x'$ by the bucketwise copies of $\mathcal D$ costs at most $\alpha$ times the hit probability of the filtered list under uniform $x'$.

It remains to compare a uniform $x'$, pulled back, with a uniform original input. Choose the entries of $\mathsf h$ from a sample space of bias $\zeta = 2^{-24W}$ (Lemma~\ref{lem:small-bias}). For two distinct coordinates with difference $\Delta \ne 0$, expanding $\ind_{\{\mathsf h\Delta = 0\}} = N^{-1}\sum_{\ell \in \{0,1\}^{24W}}(-1)^{\langle \ell, \mathsf h\Delta\rangle}$ bounds the collision probability by $N^{-1} + \zeta$. Apply Lemma~\ref{lem:error-event} to the original list with width bound $W$ and with $1/2$ and $2^{-12W}$ in the roles of $\beta$ and $\eta$ (these values are used only in this step): it keeps at most $4^W 2^{6.5W} = 2^{8.5W}$ terms, on at most $2^{10W}$ coordinates, with error event $B$ of probability at most $e_0 := 2^{-4W}$; and by a union bound $\mathsf h$ fails to be injective on these coordinates with probability at most $e_0$. When $\mathsf h$ is injective there, couple a uniform $x'$ with a uniform original input $x^*$ so that the pull-back $x$ agrees with $x^*$ on all kept coordinates. Then $x$ and $x^*$ agree on $B$ and on the first-hit index of the kept list, hence, outside $B$, on $Y$. A value $Y(x^*) \ne \bot$ outside $B$ is the index of a kept term, on whose variables $\mathsf h$ is injective, so by Step~2 the partition discards it with probability at most $\rho_0$. Altogether the law of $Y_\pi(x)$ for uniform $x'$ is within $2e_0 + \rho_0\mu$ of the law of $Y(x^*)$, and its hit probability is at most $\mu + 2e_0$. Adding the replacement cost, the total error is at most
\[
2e_0 + \rho_0\mu + \alpha(\mu + 2e_0) \le W^{-a}\mu,
\]
since $\mu \ge 2^{-W}$ for a nonempty list. The matrix $\mathsf h$ has $24W\lceil\log n\rceil$ entries, so by Lemma~\ref{lem:small-bias} it costs $O(W + \log\log(n + 2))$ random bits, and the work per sample point is $2^{O_a(W)}\mathrm{poly}(n)$. \qed

\begin{remark}[Constants]
\label{rem:sampler-constants}
The constants hidden in $O_a(\cdot)$ are very large: already for $a = 1$ the constant $C$ of Step~2 must exceed $2^{300}$, so the exponent of the polynomial in Corollary~\ref{cor:additive} is of that order. A proof that controls only the value of the disjunction, sandwiching it as in Corollary~\ref{cor:sandwich}, gives somewhat smaller but still very large constants. We have made no attempt to optimize them.
\end{remark}

\begin{proposition}[The Seed Length Is Optimal]
\label{prop:seed-lower-bound}
Let $2 \le W \le n$. Suppose a multiset of sample points, with any rule that only discards terms, estimates the probability of every single term of width $W$ with relative error strictly below one. Then it contains at least $2^{W-2}\log(n - W + 2)$ distinct assignments. In particular its index needs $\Omega(W + \log\log(n + 2))$ bits.
\end{proposition}

\begin{proof}
Every sign pattern on every set of $W$ coordinates must occur in some assignment, since otherwise the estimate for the corresponding term is zero. Fix $W - 2$ coordinates and group the assignments by their pattern on them; all $2^{W-2}$ groups are nonempty. Within a group, the remaining $n - W + 2$ columns must be pairwise distinct: two equal columns would rule out the term prescribing the group's pattern together with opposite signs on that pair. So each group has at least $\log(n - W + 2)$ assignments. For $W \le n/2$ this gives $W - 2 + \log\log(n/2 + 2)$ index bits; for $W > n/2$ the $2^W$ patterns on a single set already give $W \ge \log\log(n+2)$ bits.
\end{proof}

The lower bound concerns sample families, where a reported hit must be a genuine hit on the sampled assignment; an algorithm allowed to inspect a single term can compute its probability exactly.

\begin{corollary}[Short Paths in a Random Subgraph]
\label{cor:paths}
Let a directed graph have $n$ edges, present independently with rational probabilities at least a fixed $\lambda > 0$, and put $L_0 = \lceil\log(n + 2)\rceil$. For $w = O(L_0)$, every fixed $a \ge 1$, and every $\epsilon \ge L_0^{-a}$, the probability that the present edges contain a path of at most $w$ edges between two specified vertices admits a deterministic polynomial-time approximation with relative error $\epsilon$.
\end{corollary}

\begin{proof}
It suffices to achieve relative error $L_0^{-a}$. First let every edge be present with probability $1/2$, and take one term per simple path of at most $w$ edges between the two vertices; the list has width at most $W := \max(w, L_0, 2)$, but it may be superpolynomially long (in a layered graph with $\lceil\log m\rceil$ internal layers of $m$ vertices there are $m^{\lceil\log m\rceil}$ such paths). By Remark~\ref{rem:first-hit-uses}(ii) we only need to decide, for a sample point $(x, \pi)$, whether the edges present under $x$ contain such a path using at most $d_b$ edges from each bucket. Run reachability on states $(v, z, j)$, where $v$ is a vertex, $z \in \{0, \dots, d_b\}^t$ counts the edges used from each bucket, and $j \le w$ counts hops. Erasing a cycle from a walk cannot increase any count, so an admissible walk exists exactly when an admissible path does. The number of states exceeds the number of vertices by a factor $(w+1)(d_b + 1)^t = 2^{o(W)}$, which is polynomial, and Theorem~\ref{thm:first-hit-family} gives relative error $W^{-a} \le L_0^{-a}$.

For general probabilities $p_e \ge \lambda$, give each edge an independent stream of fair bits and declare it present when the stream is lexicographically smaller than the binary expansion of $p_e$ (taking the terminating expansion of a dyadic $p_e < 1$ and $0.111\ldots$ for $p_e = 1$); this has probability $p_e$. Let $D_e$ be the first position at which the stream and the expansion differ, so $\Pr[D_e = j] = 2^{-j}$ and
\[
\E\big[(3/2)^{D_e} \mid e \text{ present}\big] \le \lambda^{-1}\sum_{j \ge 1}(3/4)^j = 3/\lambda.
\]
Now a term prescribes a simple path of at most $w$ edges together with, for each of its edges, the bits up to its deciding position, all deciding ``present'', with at most $W'$ bits in total. Conditioned on the set of present edges, the streams remain independent, so if a path exists then by Markov's inequality the first one (in a fixed order) needs more than $W'$ bits with probability at most $(3/\lambda)^w(2/3)^{W'}$. Choose an integer $W' = O_{a,\lambda}(w + L_0)$, replacing the $W$ of the first paragraph, so that this quantity and $(W')^{-a}$ are each at most $L_0^{-a}/2$; then truncation loses at most a $L_0^{-a}/2$ fraction of the true probability. On a sample point over the $nW'$ stream bits, each edge has at most one deciding prefix within its first $W'$ bits; an edge is usable if that prefix decides ``present'', and traversing it charges the buckets of the bits of that prefix. The same reachability computation, with the per-bucket counts now counting bits (their sum is the total number of bits, which is capped at $W'$), decides whether an admissible term is satisfied, and Theorem~\ref{thm:first-hit-family} applied with width $W'$ on $nW'$ variables gives total relative error at most $L_0^{-a}$.
\end{proof}

\subsection{Subexponential Reads via Symmetric-Difference Ball Peeling}
\label{subsec:counting-peeling}

When the read $k$ grows super-logarithmically (say $k = 2^{\Theta(\sqrt{L\log L})}$) at inverse-polylogarithmic target error $\epsilon \ge L^{-a}$, the $2^{O(kr)}$ cluster-expansion runtime of Theorem~\ref{thm:main-counting}(i) becomes super-polynomial, while Theorem~\ref{thm:width-sampler} alone fails when all terms are wide. Conditioning on a single term at a time without small load $H$ or $J_k$ accumulates relative errors weighted by $\sum_i p_i$, which can exceed $\mu(F)$ by a factor of order $k$. The idea below is to process \emph{groups} of nearby terms at once, choosing each group so that its mass is within a factor $O(L)$ of a smaller ``inner'' group, with inner groups far apart from each other.

\paragraph{Notation.}
View terms as sets of signed literals and put $d(i, j) = |T_i \triangle T_j|$, a metric. Fix $a \ge 1$, let $\xi = L^{-a-6}$, $S = \sum_i p_i$, $M_2 = \E[N^2]$, and $B_{\mathrm{lb}} = S^2/M_2$; by the second moment inequality $B_{\mathrm{lb}} \le \Pr[N \ge 1] = \mu(F)$. These are computable from pairs of terms. For $b \ge 0$ let
\[
E_b = \sum_{i < j:\ d(i, j) > b}\mu(T_i \wedge T_j)
\]
be the total overlap mass of far pairs. We may assume $F$ is normalized (no contradictory or duplicate terms) and $L \ge 2$.

\begin{lemma}[Local estimates]
\label{lem:local-estimates}
Let $T$ be a term and $\mathcal C$ a family of at most $s^2$ consistent terms, each at distance at most $R$ from $T$. Then $\mu(\bigvee\mathcal C)$ can be estimated to relative error $\xi$ in time $2^{O_a(L + R)}$.
\end{lemma}

\begin{proof}
Each member $T'$ has at most $R$ literals outside $T$ and leaves at most $R$ variables of $\vars(T)$ unconstrained, so it is compatible with at most $2^R$ assignments to $\vars(T)$; enumerate the at most $s^22^R$ assignments $\alpha$ extendible to some member. Given $\alpha$, the residual formula (compatible members restricted to the variables outside $\vars(T)$) has width at most $R$, at most $s^2$ terms, and scale at most $2L$. Apply Theorem~\ref{thm:width-sampler} with $P = R + 2L$ and exponent $a + 6$, and output $\sum_\alpha 2^{-|\vars(T)|}\wh\mu_\alpha$. A nonnegative combination of relative-$\xi$ estimates is a relative-$\xi$ estimate.
\end{proof}

\paragraph{Choosing the scale.}
Find integers $b \ge 0$ and $h \ge 1$ minimizing $hb$ subject to
\begin{equation}
\label{eq:scale-choice}
E_b \le L^{-a-5}B_{\mathrm{lb}}, \qquad \max_i\sum_{j:\ d(i,j) \le hb,\ |T_j| \ge |T_i|}\frac{p_j}{p_i} \le L^h,
\end{equation}
searching over $0 \le b \le 2n$ and $1 \le h \le h_{\max} := \lceil\log(s+1)/\log L\rceil$. A feasible pair exists: $E_{2n} = 0$, and for $h = h_{\max}$ the second condition holds automatically (at most $s$ ratios, each at most $1$). All comparisons are exact.

\paragraph{The peeling algorithm.}
Maintain the set $\mathcal T$ of remaining terms (initially all) and an accumulator.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item Choose a \emph{shortest} remaining term $T_i$ as the pivot, and for $0 \le j \le h$ let $B_j$ be the union of the remaining terms at distance at most $jb$ from $T_i$. Since every remaining term is at least as long as $T_i$, \eqref{eq:scale-choice} gives $\mu(B_h) \le \sum_{d(i,j) \le hb}p_j \le L^hp_i \le L^h\mu(B_0)$.
\item Estimate every $\mu(B_j)$ by Lemma~\ref{lem:local-estimates}. Some true ratio $\mu(B_{j+1})/\mu(B_j)$ is at most $L$, so some estimated ratio is at most $L\frac{1+\xi}{1-\xi} \le 2L$; pick such a $j$, so that the true ratio is at most $2L\frac{1+\xi}{1-\xi} \le 3L$. Set $I = B_j$ and $A = B_{j+1}$; thus $\mu(A) \le 3L\mu(I)$.
\item Remove from $\mathcal T$ all terms of $A$, and let $V$ be the union of the terms still remaining. The exact mass removed is $\mu(A) - \mu(A \cap V)$. Approximate $A \cap V$ from inside by the union $C$ of all consistent conjunctions $T_r \wedge T_q$ with $T_r$ in $A$, $T_q$ remaining, and $d(r, q) \le b$. Each such conjunction is at distance at most $(h+1)b$ from the pivot, since
\[
|(T_r \cup T_q) \triangle T_i| \le |T_r \triangle T_i| + |T_q \setminus T_r| \le (j+1)b + b \le (h+1)b.
\]
Add $\wh\mu(A) - \wh\mu(C)$ to the accumulator, estimating $\mu(C)$ by Lemma~\ref{lem:local-estimates}, and repeat until $\mathcal T = \emptyset$.
\end{enumerate}

\begin{lemma}[Accuracy of peeling]
\label{lem:peeling-accuracy}
The accumulator approximates $\mu(F)$ to relative error $L^{-a}$, and the running time is $2^{O_a(L + hb)}$.
\end{lemma}

\begin{proof}
Writing $A_t, V_t, C_t, I_t$ for the sets at step $t$, we have the exact decomposition $\mu(F) = \sum_t[\mu(A_t) - \mu(A_t \cap V_t)]$. The inner approximation omits only far pairs: $\mu(A_t \cap V_t) - \mu(C_t) \le \sum\mu(T_r \wedge T_q)$ over pairs with $T_r$ removed at step $t$, $T_q$ remaining, and $d(r,q) > b$. Each unordered pair arises at most once (at the step its first member is removed while the other remains), so these omissions total at most $E_b$. Since $C_t \subseteq A_t$, the estimation errors total at most $2\xi\sum_t\mu(A_t) \le 6L\xi\sum_t\mu(I_t)$.

The inner groups are far apart: if $T \in I_t$ and $T' \in I_{t'}$ with $t < t'$, then $T'$ survived step $t$, so $d(T', T_{\mathrm{piv}(t)}) > (j_t + 1)b$, while $d(T, T_{\mathrm{piv}(t)}) \le j_tb$; hence $d(T, T') > b$. By Bonferroni, $\mu(F) \ge \mu(\bigcup_t I_t) \ge \sum_t\mu(I_t) - \sum_{t < t'}\mu(I_t \cap I_{t'})$, and the last sum is at most the sum of $\mu(T \wedge T')$ over distinct far pairs, i.e., at most $E_b$. So $\sum_t\mu(I_t) \le \mu(F) + E_b$ and, using $E_b \le L^{-a-5}B_{\mathrm{lb}} \le L^{-a-5}\mu(F)$,
\[
|\text{error}| \le E_b + 6L\xi(\mu(F) + E_b) \le 8L^{-a-5}\mu(F) \le L^{-a}\mu(F).
\]
There are at most $s$ steps, each making $h + 2$ calls to Lemma~\ref{lem:local-estimates} at radius at most $(h+1)b \le 2hb$, plus polynomial bookkeeping.
\end{proof}

\paragraph{Two shortcuts.}
(a) \emph{Short minimum width.} Let $u = \min_i|V_i|$. Deleting the terms wider than $u + (a+5)L$ loses at most $s2^{-u-(a+5)L} \le L^{-a-3}2^{-u} \le L^{-a-3}\mu(F)$, and Theorem~\ref{thm:width-sampler} with $P = u + (a+5)L$ and exponent $a + 3$ finishes in time $2^{O_a(L + u)}$. Taking the cheaper of the two methods gives time $2^{O_a(L + \min(u, hb))}$.

(b) \emph{Pair overlaps bound the scale.} Let $K = \max_i|\{j : |V_i \cap V_j| \ge |V_i|/2\}|$ (counting $i$ itself). Summing occurrences, $\sum_j|V_i \cap V_j| = \sum_{v \in V_i}\mathrm{read}(v) \le k|V_i|$, so $K \le 2k$.

\begin{proposition}[The scale under bounded overlaps]
\label{prop:overlap-scale}
Put
\[
b_0 = 2\lceil\log(32K^2L^{a+5})\rceil, \qquad h_0 = \lceil\log(2K)/\log L\rceil, \qquad R_0 = h_0b_0.
\]
If $u > 2R_0 + 8(a+8)L$, then $(b_0, \min(h_0, h_{\max}))$ satisfies~\eqref{eq:scale-choice}.
\end{proposition}

\begin{proof}
\emph{Second condition.} If $|T_j| \ge |T_i|$ and $d(i, j) \le R_0$, then $|V_i \cap V_j| \ge |V_i| - R_0 \ge |V_i|/2$ because $|V_i| \ge u > 2R_0$. So at most $K$ indices contribute, each with ratio at most $1$, and $K \le L^{h_0}$. (If $h_0 > h_{\max}$, the condition at $h_{\max}$ is automatic.)

\emph{First condition.} Charge each pair to its shorter term $T_i$. If $|V_i \cap V_j| < |V_i|/2$, then $|V_j \setminus V_i| \ge |V_i|/2 \ge u/2$ and $\mu(T_i \wedge T_j) \le p_i2^{-u/2}$; these pairs contribute at most $s2^{-u/2}S$. Otherwise $j$ is one of at most $K$ heavy neighbors of $i$. A consistent such pair with $d(i,j) > b_0$ has $|V_j \setminus V_i| \ge |V_i \setminus V_j|$, hence $|V_j \setminus V_i| \ge d(i,j)/2 > b_0/2$ and $\mu(T_i \wedge T_j) \le p_i2^{-b_0/2}$; inconsistent pairs contribute $0$. Therefore $E_{b_0} \le S(s2^{-u/2} + K2^{-b_0/2})$. The same charging (with $\mu(T_i \wedge T_j) \le p_i$ for heavy neighbors) gives $M_2 \le S(1 + 2K + 2s2^{-u/2}) \le 4KS$, using $s2^{-u/2} \le 2^{L - u/2} \le 1/2$. Hence $B_{\mathrm{lb}} \ge S/(4K)$, and it suffices that $4Ks2^{-u/2} \le L^{-a-5}/2$ and $4K^22^{-b_0/2} \le L^{-a-5}/2$. The second holds by the choice of $b_0$; the first because $K \le s \le 2^L$ and $u/2 > 4(a+8)L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-counting}(ii)]
Since $\epsilon \ge \log^{-a}(ns)$, it suffices to achieve relative error $\log^{-a}(ns)$. Put $L = \lceil\log(n + s + 2)\rceil > \frac{1}{2}\log(ns)$; if $L < 2^a$, exact truth-table enumeration takes $O_a(1)$ time, while for $L \ge 2^a$ we have $2^{O_a(L)} = (ns)^{O_a(1)}$ and running the $L^{-a'}$ counter below at $a' = a + 1$ achieves relative error $L^{-(a+1)} \le 2^{-a} L^{-a} < \log^{-a}(ns)$. The read-$k$ additive, width-$w$ relative, and general additive subroutine claims are Theorem~\ref{thm:readk-additive}, Theorem~\ref{thm:width-sampler}, and Corollary~\ref{cor:additive}. For arbitrary widths: if $u \le 2R_0 + 8(a'+8)L$, shortcut~(a) runs in time $2^{O_a(L + \min(u, R_0))}$. Otherwise Proposition~\ref{prop:overlap-scale} shows that the minimum of $hb$ in~\eqref{eq:scale-choice} is at most $R_0$, and Lemma~\ref{lem:peeling-accuracy} gives time $2^{O_a(L + \min(u, R_0))}$. Finally,
\[
R_0 = O\Big(\frac{\log(2K)}{\log L}\big(\log(2K) + (a'+5)\log L\big)\Big) = O_a\Big(\log(2K) + \frac{\log^2(2K)}{\log L}\Big),
\]
and $\log(2K) \le L + 1$, so $2^{O_a(L + R_0)} = (ns)^{O_a(1)} 2^{O_a(\log^2 k / \log\log(ns))}$ (as $K \le 2k$ and any $+1$ in $\log(2k)$ is absorbed into $(ns)^{O_a(1)}$). This is polynomial whenever $\log^2 k = O(\log(ns)\log\log(ns))$, i.e., $k \le 2^{O(\sqrt{\log(ns)\log\log(ns)})}$.
\end{proof}

\begin{remark}[Unrestricted occurrences]
The proof used the read only through $K$. If fewer than a quarter of the variables of each term lie in a pool of unrestricted read, and all other variables have read at most $k'$, the same incidence count gives $K \le 4k'$. The adaptive test~\eqref{eq:scale-choice} can also be much cheaper than the worst case $R_0$ on structured inputs.
\end{remark}

\subsection{Finding a Satisfying Assignment of a Dense CNF}
\label{subsec:counting-search}

Counting to additive error smaller than the density certifies that a dense CNF is satisfiable without exhibiting a satisfying assignment. Servedio and Tan \cite{ST17} showed how to turn a counting algorithm into a search algorithm: fix a batch of variables at a time, by a pseudorandom restriction, so that the density of the residual CNF is approximately preserved, and use the counter to pick a good batch. With the quasi-polynomial counter of \cite{GMR13} their algorithm runs in time $n^{\tilde{O}((\log\log n)^2)}$; with Corollary~\ref{cor:additive} it runs in polynomial time.

\begin{theorem}[Search for Dense CNFs]
\label{thm:cnf-search}
Fix an integer $a \ge 1$, let $L = \lceil\log(n + s + 2)\rceil$, and let $\epsilon \ge L^{-a}$. There is a deterministic polynomial-time algorithm that, given a CNF with $s$ clauses on $n$ variables whose satisfaction probability under uniform inputs is at least $\epsilon$, outputs a satisfying assignment.
\end{theorem}

\begin{proof}
The satisfaction probability is at least $\epsilon \ge L^{-a}$, and only this lower bound is used. We may assume $L$ is sufficiently large in terms of $a$, using exhaustive search otherwise. Drop tautological clauses and repeated literals. The algorithm proceeds in stages, each fixing a batch of the variables that are still free. Keep $L$ fixed throughout, and put
\[
\kappa = a + 9, \qquad w = 8L, \qquad p = 2^{-\lceil 2\log L\rceil}, \qquad \zeta = 2^{-100(\kappa+1)L}.
\]

\smallskip\noindent\emph{Candidates.}
At a stage with $m > 0$ free variables, give each free variable $\log(1/p)$ selector bits, drawn jointly from a sample space of bias $\zeta$ (Lemma~\ref{lem:small-bias}), and let $\Lambda$ be the set of free variables whose selectors are all zero. Expanding a conjunction of selector conditions into parities gives $|\Pr[A \subseteq \Lambda] - p^{|A|}| \le \zeta$ for every set $A$ of free variables. Keep only the sets $\Lambda$ with $|\Lambda| \ge pm/2$; if their probability is $q$, then $(p - \zeta)m \le \E|\Lambda| \le pm/2 + qm$, so $q \ge p/4$. For each kept $\Lambda$, try every assignment to $\Lambda$ from a $\kappa$-wise uniform family, obtained from a uniform polynomial of degree less than $\kappa$ over the least binary field of size at least $\max(2, m)$ by reading one output bit per evaluation point. In total a candidate $(\Lambda, \sigma)$ is described by $O_a(L)$ bits. Using Corollary~\ref{cor:additive} with exponent $a + 6$ and with the original value of $L$ (the residual CNF has at most $s$ clauses and $n$ variables), estimate the satisfaction probability of the residual CNF for every candidate, and move to a candidate with the largest estimate.

\smallskip\noindent\emph{Analysis of one stage.}
We claim that some candidate leaves residual density at least the current density minus $O_a(L^{2-\kappa})$. Let $\Psi$ be the DNF of clause violations of the current CNF, so the density is $1 - \mu(\Psi)$. For the analysis, fill the free variables outside $\Lambda$ uniformly, by $z$. Whenever the resulting function $\Psi_{\Lambda, z}$ of the variables in $\Lambda$ is computed by a decision tree of depth less than $\kappa$, a $\kappa$-wise uniform assignment satisfies it with exactly the same probability as a uniform one, because each root-to-leaf path tests fewer than $\kappa$ distinct bits. It therefore suffices to show that this fails with probability $O_a(L^{-\kappa})$ over $(\Lambda, z)$: conditioning on $\Lambda$ being kept multiplies this by at most $4/p \le 8L^2$, and averaging over $z$ and over the kept sets $\Lambda$ then yields a candidate as claimed.

\emph{Long terms.} For a term of $\Psi$ with more than $w$ literals, let $V$ be the set of its first $w$ variables. It is not yet falsified by $z$ with probability at most
\[
2^{-w}\,\E\big[2^{|V \cap \Lambda|}\big] = 2^{-w}\sum_{A \subseteq V}\Pr[A \subseteq \Lambda] \le \Big(\frac{1 + p}{2}\Big)^w + \zeta,
\]
and summing over at most $2^L$ terms costs $2^{-\Omega(L)}$.

\emph{Short terms.} For the terms of width at most $w$, build the block-query decision tree of Remark~\ref{rem:switching-elementary} on the variables of $\Lambda$: take the first term not falsified so far, query all of its variables in $\Lambda$ as one block, and recurse. Suppose some path makes at least $\kappa$ queries; choose one canonically and stop at the end of the block that brings the number of queries to $r \ge \kappa$. There are at most $\kappa$ blocks. To bound the probability of this event, extend $z$ to a uniform string $x$ on all free variables, independent of $\Lambda$, and let $y$ be obtained from $x$ by overwriting the queried variables of each block with the values satisfying that block's term. Record, for each block, the set of positions of its term that were queried, the old bits of $x$ there, and the answers along the path. As in Remark~\ref{rem:switching-elementary}, $y$ and the record determine the queried variables one block at a time (the term of the first block is the first term satisfied by $y$, since all earlier terms are falsified outside $\Lambda$; after its queried positions are reset to the path answers, the same holds for the second block; and so on), without knowledge of $\Lambda$, and the old bits then recover $x$. So for a fixed $y$ and record there is at most one $x$, and all $r$ recovered variables must lie in $\Lambda$, which has probability at most $p^r + \zeta$ independently of $x$. Summing over $y$ cancels the probability $2^{-m}$ of $x$. A record can be encoded query by query (position in the term, end-of-block flag, old bit, path answer), in at most $(8w)^r$ ways, or block by block (a set of $h \ge 1$ positions and two bits for each, in fewer than $\sum_h \binom{w}{h}4^h < 5^w$ ways), in at most $\kappa 5^{w\kappa}$ ways altogether. Using the first count for the $p^r$ part and the second for the $\zeta$ part, the failure probability is at most
\[
\sum_{r \ge \kappa}(8wp)^r + \zeta\,\kappa\,5^{w\kappa} = O_a(L^{-\kappa}),
\]
since $8wp \le 64/L$ and $w\kappa\log 5 < 19\kappa L$.

\smallskip\noindent\emph{Iteration.}
Each stage leaves at most $(1 - p/2)m$ free variables, so $O(p^{-1}\log(n + 2)) = O(L^3)$ stages suffice. Choosing the largest estimate loses at most $2L^{-a-6}$ per stage beyond the $O_a(L^{2-\kappa})$ of the claim, so the density of the final, fully restricted CNF is at least
\[
L^{-a} - O_a\big(L^3(L^{2-\kappa} + L^{-a-6})\big) = L^{-a} - O_a(L^{-a-3}) > 0.
\]
A CNF with no free variables and positive density is satisfied, so the accumulated assignment satisfies the original CNF. Each stage examines $2^{O_a(L)}$ candidates with polynomial work per candidate.
\end{proof}

\section{Random Small-Universe DNFs and Deterministic Moment Certificates}
\label{sec:moments}

The worst-case methods of Sections~\ref{sec:halves} and~\ref{sec:counting} do not apply in the small-universe regime. In Section~\ref{sec:halves} the read $k$ enters through the neighborhood size $D = 1 + wk$, while in Section~\ref{sec:counting} it enters either through the cluster-expansion branching $2^{O(kr)}$ (and the conditioning load $J_k$) or through the radius $R_0 = \Theta(\log^2 K / \log L)$ of a single peeled ball. For a small-universe formula, say $s = 2^w$ terms of width $w$ on only $n = w^2$ variables, a typical variable lies in $k \approx sw/n = s/w$ terms and there are no low-read tails, so none of these bounds is useful.

In Section~\ref{subsec:counting-cluster} we approximated $\ind_{\{X = 0\}}$ by a low-degree polynomial in the hit count $X$, and Remark~\ref{rem:meixner} observed that for additive error a normalized partial sum of Meixner (geometric) orthogonal polynomials, tailored to the worst-case read-$k$ envelope $\E[q^{-X}] \le e^{O(r)}$, suffices. When $k \approx s/w$ the cluster expansion is too expensive, but for typical small-universe formulas one can still construct a low-degree polynomial $R(x)$ with $R = 1$ on $\{N(x) = 0\}$ that approximates $\ind_{\{N(x) = 0\}}$, by replacing the geometric Meixner polynomials with centered binomial (Krawtchouk) orthogonal polynomials. This section proves Fourier concentration for such formulas by a moment argument that does not depend on the read, together with a deterministic least-squares certificate that can be computed and checked on any individual formula.

Throughout this section $Z(x) = n^{-1/2}\sum_{v=1}^n x_v$ denotes the normalized \emph{score} of an input $x \in \{-1,1\}^n$, and for a DNF $G = T_1 \vee \dots \vee T_s$ we write $N(x) = \sum_{i=1}^s T_i(x)$ for the number of satisfied terms and $H = 1 - G = \ind_{\{N = 0\}}$.

\subsection{The Certificate}
\label{subsec:moments-certificate}

The argument is based on the following elementary inequality. For integers $d, t \ge 0$ consider trial functions of the form
\begin{equation}
\label{eq:trial-R}
R(x) = 1 + \sum_{j=1}^d P_j\big(Z(x)\big)\binom{N(x)}{j}, \qquad \deg P_j \le t.
\end{equation}
The only property of $R$ we shall use is that $R(x) = 1$ whenever $N(x) = 0$.

\begin{proposition}[Moment Certificate]
\label{prop:certificate}
Let $G$ be any DNF and $R$ any function of the form~\eqref{eq:trial-R}. Put $B = \E[R^2]$ and $D = \E[N R^2]$. Then
\begin{equation}
\label{eq:certificate}
\|R - H\|_2^2 = B - \E[H] \le D, \qquad 1 - B \le \mu(G) \le 1 - B + D.
\end{equation}
Consequently, the Fourier mass of $2G - 1$ outside the Fourier support of $1 - 2R$ is at most $4D$. If moreover $G$ is obtained from a DNF $F$ by deleting terms, with a proven bound $\mu(F) - \mu(G) \le \tau$, then $\mu(F) \in [1 - B, 1 - B + D + \tau]$ and the Fourier mass of $2F - 1$ outside the support of $1 - 2R$ is at most $4(D + \tau)$.
\end{proposition}

\begin{proof}
On $\{N = 0\}$ we have $R = 1 = H$. On $\{N \ge 1\}$ we have $H = 0$, so $(R - H)^2 = R^2 \le N R^2$. Hence $(R-H)^2 \le NR^2$ pointwise, and also $(R - H)^2 = R^2 - H$ pointwise (as $RH = H = H^2$), which gives $\|R - H\|_2^2 = B - \E[H] = B - 1 + \mu(G)$. Both claims in~\eqref{eq:certificate} follow. For the spectral claim, $(2G-1) - (1 - 2R) = 2(R - H)$, so by Parseval the mass of $\wh{2G-1}$ off $\supp(\wh{1-2R})$ is at most $\|2(R - H)\|_2^2 \le 4D$.

For the deleted-term version, let $H_F = 1 - F \le H$. The difference $H - H_F = \ind_{\{G = 0, F = 1\}}$ is supported where $N = 0$, where $R - H = 0$. So $R - H$ and $H - H_F$ have disjoint supports and $\|R - H_F\|_2^2 = \|R - H\|_2^2 + \|H - H_F\|_2^2 \le D + \tau$. The counting interval follows from $\mu(G) \le \mu(F) \le \mu(G) + \tau$.
\end{proof}

\paragraph{Computing the best certificate.}
The quantity $D = \E[NR^2]$ is a positive semidefinite quadratic form in the coefficient vector of $(P_1, \dots, P_d)$, plus linear and constant terms (the constant term is $\E[N]$). Minimizing it is a weighted least-squares problem in the features $Z^i\binom{N}{j}$ ($0 \le i \le t$, $1 \le j \le d$) with weight $N$; any solution of the normal equations---including in the singular case---is a minimizer. (One may replace $Z$ by $\sum_v x_v$ to stay in rational arithmetic; this does not change the span.) The Gram matrix, the linear term and $B$ involve mixed moments $\E[Z^{i}\binom{N}{j}\binom{N}{j'} N^{\le 1}]$ of score degree at most $2t$ and count degree at most $2d + 1$. Expanding each binomial $\binom{N}{j} = \sum_{|I| = j}\prod_{i \in I} T_i$, a product of terms is either inconsistent (and vanishes) or the indicator of a subcube, and on a subcube the score is a fixed shift plus a sum of independent signs, whose moments are explicit binomial sums. Hence the certificate costs $s^{O(d)}\mathrm{poly}(n, t, d)$ exact bit operations for $d \ge 1$, and it never needs to know $\mu(G)$.

\paragraph{Fourier support.}
If every term has width at most $w$, then $1 - 2R$ is supported on at most
\begin{equation}
\label{eq:cert-support}
(1 + n)^t \sum_{j=0}^d \binom{s}{j} 2^{wj}
\end{equation}
characters: a degree-$t$ polynomial in $\sum_v x_v$ uses only parities of size at most $t$, each product of $j$ terms is a function of at most $wj$ variables, and products of parities multiply supports by symmetric difference. When $s = 2^w$, $s > d$, and $t \le w/\log(1+n)$, \eqref{eq:cert-support} is at most $s^{2d + 2}$.

\paragraph{Relative counting from an absolute interval.}
If a certified interval has positive lower endpoint $\ell$ and length at most $\epsilon\ell$, then $\ell$ approximates $\mu$ to relative error $\epsilon$. A short absolute interval alone gives no relative guarantee for a rare event; we return to this point in Remark~\ref{rem:moments-relative}.

\subsection{Binomial Orthogonal Polynomials: a Uniform Feasible Witness}
\label{subsec:moments-binomial}

To explain why a polynomial with small $D$ should exist, suppose that, at a fixed input $x$, the count $N(x)$ is a binomial random variable; this is the situation for random formulas. The task is then to find a low-degree polynomial $R$ in $N$ with $R(0) = 1$ and $\E[N R(N)^2]$ small. Polynomials of the type $R(N) = (1 - N/\lambda)$ depend badly on the mean $\lambda = \E N$. The following lemma gives a witness whose quality is uniform over all means.

\begin{lemma}[Uniform Binomial Witness]
\label{lem:binomial-witness}
Let $1 \le d < s$ and $0 \le p \le 1$, and let $N \sim \Bin(s, p)$. There is a polynomial $R_p$ of degree at most $d$ with $R_p(0) = 1$ and
\begin{equation}
\label{eq:binomial-witness}
\E\big[N R_p(N)^2\big] \le \frac{d+1}{2^{d+1} - 2}.
\end{equation}
For $0 \le p < 1$ the coefficient of $\binom{N}{j}$ in $R_p$ is
\begin{equation}
\label{eq:binomial-coeffs}
b_{s,j}(p) = (-1)^j\,\frac{\Pr[\Bin(s-j, p) \le d - j]}{\Pr[\Bin(s, p) \le d]}, \qquad 0 \le j \le d,
\end{equation}
so that $b_{s,0} = 1$ and $|b_{s,j}(p)| \le 1$ for all $j$.
\end{lemma}

\begin{proof}
For $p = 0$ take $R_p = 1$ (then $N = 0$), and for $p = 1$ take $R_p = 1 - N/s$ (then $N = s$ and $R_p(N) = 0$). Now let $0 < p < 1$, write $N = X_1 + \dots + X_s$ with $X_i \sim \Ber(p)$ independent, and put $u = p/(1-p)$. Define
\[
K_l = \sum_{|I| = l}\ \prod_{i \in I}\frac{p - X_i}{1 - p}, \qquad c_l = \binom{s}{l}u^l, \qquad R_p = \frac{\sum_{l=0}^d K_l}{\sum_{l=0}^d c_l}.
\]
The variables $(p - X_i)/(1-p)$ are independent with mean $0$ and variance $u$, so the products over distinct sets $I$ are orthogonal and $\E[K_l^2] = c_l$. When $N = 0$ every factor equals $u$, so $K_l = c_l$ and $R_p = 1$. Since $R_p$ is a symmetric polynomial of degree $\le d$ in the $X_i$ and each $X_i$ is $0/1$, it is a polynomial of degree $\le d$ in $N$ (this is made explicit in~\eqref{eq:binomial-coeffs} below).

\smallskip\noindent\emph{A cancellation.}
Condition on $X_r = 1$. The factor attached to $r$ becomes $(p - 1)/(1-p) = -1$, so writing $K^{(-r)}_l$ for the analogous sum over the other $s - 1$ trials (with $K^{(-r)}_{-1} = 0$),
\[
\sum_{l=0}^d K_l = \sum_{l=0}^d \big(K_l^{(-r)} - K_{l-1}^{(-r)}\big) = K_d^{(-r)}.
\]
The partial sum telescopes to a single orthogonal polynomial on the remaining trials. Therefore, by symmetry,
\[
\E[N R_p^2] = \sum_{r=1}^s p\,\E[R_p^2 \mid X_r = 1] = \frac{s\,p\,\binom{s-1}{d}u^d}{\big(\sum_{l=0}^d c_l\big)^2} = \frac{(d+1)(1 - p)\,c_{d+1}}{\big(\sum_{l=0}^d c_l\big)^2},
\]
using $s\binom{s-1}{d} = (d+1)\binom{s}{d+1}$ and $p\,u^d = (1-p)u^{d+1}$.

\smallskip\noindent\emph{The denominator.}
Expanding the square and keeping only the cross terms $c_i c_{d+1-i}$, $1 \le i \le d$, and then within $c_ic_{d+1-i} = \sum_{|I| = i,\,|J| = d+1-i}u^{|I| + |J|}$ only the pairs with $I \cap J = \emptyset$, we get
\[
\Big(\sum_{l=0}^d c_l\Big)^2 \ge \sum_{i=1}^d c_i c_{d+1-i} \ge \sum_{i=1}^d \binom{d+1}{i}c_{d+1} = (2^{d+1} - 2)\,c_{d+1}.
\]
This proves~\eqref{eq:binomial-witness}.

\smallskip\noindent\emph{The coefficients.}
The generating function is $\sum_l K_l z^l = \prod_i\big(1 + z\tfrac{p - X_i}{1-p}\big) = (1 + uz)^{s - N}(1 - z)^N$. Writing $\frac{1 - z}{1 + uz} = 1 - y$ with $y = \frac{(1+u)z}{1 + uz}$,
\[
(1+uz)^{s-N}(1-z)^N = (1 + uz)^s(1 - y)^N = \sum_{j \ge 0}(-1)^j\binom{N}{j}(1+u)^j z^j (1 + uz)^{s-j}.
\]
The sum of the coefficients of $z^0, \dots, z^d$ in $z^j(1+u)^j(1+uz)^{s-j}$ equals $(1+u)^j\sum_{m \le d - j}\binom{s-j}{m}u^m = (1-p)^{-s}\Pr[\Bin(s - j, p) \le d - j]$, while $\sum_{l \le d}c_l = (1-p)^{-s}\Pr[\Bin(s,p) \le d]$. Dividing gives~\eqref{eq:binomial-coeffs}. Finally, coupling $\Bin(s, p) = \Bin(s - j, p) + \Bin(j, p) \le \Bin(s - j, p) + j$ shows $\Pr[\Bin(s-j,p) \le d - j] \le \Pr[\Bin(s, p) \le d]$, so $|b_{s,j}| \le 1$.
\end{proof}

\begin{remark}[Poisson limit]
\label{rem:poisson-limit}
If $s \to \infty$ and $sp \to \lambda \in [0, \infty)$, then
\[
b_{s,j}(p) \longrightarrow b_j(\lambda) := (-1)^j\,\frac{\Pr[\Poi(\lambda) \le d - j]}{\Pr[\Poi(\lambda) \le d]},
\]
uniformly for $\lambda$ in compact sets, and $b_j$ is a continuous function of $\lambda$ with $|b_j| \le 1$.
\end{remark}

\subsection{Warmup: Fixed Supports with Uniformly Random Signs}
\label{subsec:moments-warmup}

We first prove ensemble~(i) of Theorem~\ref{thm:main-moments}, which is simpler because the coefficients do not need to depend on the score.

\begin{theorem}[Fixed supports, random signs]
\label{thm:moments-fixed}
Let $V_1, \dots, V_s \subseteq [n]$ be arbitrary sets of size $w$, $s = 2^w$, and let $F$ have term $T_i$ on $V_i$ with an independent uniformly random sign pattern. Fix $0 < \epsilon \le 1/2$ and let $d = O(\log(2/\epsilon))$ be the least integer with $(d+1)/(2^{d+1}-2) \le \epsilon/1000$. Then with probability $1 - O_d(1/s)$ over the signs, the certificate of Section~\ref{subsec:moments-certificate} with $t = 0$ achieves $D \le \epsilon/100$. Consequently the omitted Fourier mass is at most $\epsilon/25$ on a family of at most $s^{2d+2}$ characters, and $\mu(F)$ is certified to additive accuracy $\epsilon/100$.
\end{theorem}

\begin{proof}
Fix an input $x$. Each term is satisfied by $x$ exactly when its random sign pattern agrees with $x$ on $V_i$, which happens with probability $2^{-w} = 1/s$, independently across terms. Hence over the random formula, $N(x) \sim \Bin(s, 1/s)$ \emph{for every $x$}. Let $R = R_{1/s}(N)$ be the polynomial of Lemma~\ref{lem:binomial-witness}; it has constant coefficients $b_j = b_{s,j}(1/s)$, so it is of the form~\eqref{eq:trial-R} with $t = 0$. By Fubini,
\[
\E_F\big[D_R(F)\big] = \E_x\,\E_F\big[N R(N)^2\big] \le \frac{d+1}{2^{d+1}-2} \le \frac{\epsilon}{1000}, \qquad D_R(F) := \E_x[N R^2].
\]

\smallskip\noindent\emph{Concentration.}
We apply the Efron--Stein inequality to $D_R$ as a function of the $s$ independent sign patterns. Re-randomize term $i$ to obtain $T_i'$ and let $Y = NR(N)^2$, $Y'$ its value for the modified formula. They differ only on $\{T_i = 1\} \cup \{T_i' = 1\}$, a set of measure at most $2/s$ for every formula. By Cauchy--Schwarz,
\[
\big(\E_x[Y - Y']\big)^2 \le \frac{2}{s}\,\E_x\big[(Y - Y')^2\big].
\]
Since $|b_j| \le 1$, we have $|R(N)| \le (1+N)^d$, and so $|Y - Y'| \le 2(2 + N_{-i})^{2d+1}\cdot\ind_{\{T_i = 1\} \cup \{T_i' = 1\}}$, where $N_{-i}$ counts the other satisfied terms. At fixed $x$, $N_{-i} \sim \Bin(s-1, 1/s)$ is independent of $(T_i, T_i')$, whose union fires with probability at most $2/s$. All moments of $\Bin(s-1, 1/s)$ are bounded by constants depending only on their order, so $\E_{F, F', x}[(Y - Y')^2] = O_d(1/s)$. Efron--Stein gives $\Var_F(D_R) \le \frac{1}{2}\sum_{i=1}^s \E\big(\E_x[Y - Y']\big)^2 \le \frac12\cdot s\cdot\frac{2}{s}\cdot O_d\big(\tfrac1s\big) = O_d(1/s)$. By Chebyshev, $D_R \le \epsilon/100$ with probability $1 - O_d(1/s)$, and the optimal certificate is at least as good. The support bound is~\eqref{eq:cert-support} with $t = 0$, and Proposition~\ref{prop:certificate} gives the rest.
\end{proof}

The proof used only two facts: (a) at each input, $N(x)$ is binomial, and (b) its success probability does not depend on $x$. For general sign laws, (a) survives but (b) fails, and we must let the coefficients depend on the score.

\subsection{Exchangeable Supports with Arbitrary Sign Laws}
\label{subsec:moments-exchangeable}

We now prove ensemble~(ii) of Theorem~\ref{thm:main-moments}. Recall that each term picks a uniformly random set of $w$ distinct variables, a number $l \in \{0, \dots, w\}$ of positive literals from a law $(a_l)$, and a uniformly random $l$-subset of positive literals. Monotone terms ($a_w = 1$) are allowed. If $n < 2w$ then $2^n < s^2$ and there is nothing to prove (take $\mathcal{A} = 2^{[n]}$ and count exhaustively), so assume $n \ge 2w$.

\paragraph{Step 1: Exchangeability and the layer intensity.}
By symmetry, the probability $p(x)$ that a random term is satisfied by $x$ depends only on the number $K$ of coordinates with $x_v = +1$, i.e., on the score $z = (2K - n)/\sqrt n$. Conditioned on $x$, the $s$ terms are independent, so $N(x) \sim \Bin(s, p(z))$. A term with $l$ positive literals is an ordered pair of disjoint sets $(P, Q)$, $|P| = l$, $|Q| = w - l$, uniform among such pairs; it is satisfied iff $P \subseteq \{x_v = 1\}$ and $Q \subseteq \{x_v = -1\}$. Counting, and using $\binom{n}{K}\binom{K}{l}\binom{n-K}{w-l} = \binom{n}{w}\binom{w}{l}\binom{n-w}{K-l}$, the contribution of a law-$l$ term to the intensity $\lambda(z) = s p(z)$ is
\begin{equation}
\label{eq:layer-ratio}
\lambda_l(z) := s\cdot\frac{\binom{K}{l}\binom{n-K}{w-l}}{\binom{n}{w}\binom{w}{l}} = \frac{\Pr[\Bin(n - w, \frac12) = K - l]}{\Pr[\Bin(n, \frac12) = K]}.
\end{equation}

\paragraph{Step 2: Deleting very unbalanced terms.}
Fix $A \ge 2$ with $\tau := 3e^{-A^2/8} \le \epsilon/100$, and delete every term with $|2l - w| > A\sqrt n$; call the result $G$. We claim that \emph{for every realization} of the formula, $\mu(F) - \mu(G) \le \tau$. Indeed, $\Pr[|Z| > A/2] \le 2e^{-A^2/8}$ by Hoeffding. Conditioned on a fixed deleted term being satisfied, $Z = n^{-1/2}\big((2l - w) + \sum_{v \notin V_i}x_v\big)$ with $n - w$ independent signs, so $\Pr[|Z| \le A/2 \mid T_i = 1] \le \exp\big(-(A\sqrt n/2)^2/(2(n-w))\big) \le e^{-A^2/8}$. Since $\sum_i p_i = s2^{-w} = 1$, a union bound gives $\Pr[\text{some deleted term fires}, |Z| \le A/2] \le e^{-A^2/8}$. Now $\lambda(z) = \sum_{|2l - w| \le A\sqrt n} a_l\lambda_l(z)$ is the intensity of the retained count.

\paragraph{Step 3: A uniform exponential envelope.}
We claim $\lambda(z) \le C e^{A|z|}$ for an absolute constant $C$ and all layers. For $0 < K < n$ let $q = K/n$ and tilt both binomials in~\eqref{eq:layer-ratio} to success probability $q$:
\[
\lambda_l(z) = (2q)^l\big(2(1-q)\big)^{w-l}\cdot\frac{\Pr[\Bin(n - w, q) = K - l]}{\Pr[\Bin(n, q) = K]}.
\]
The maximal atom of $\Bin(m, q)$ is $O\big((1 + mq(1-q))^{-1/2}\big)$, and the atom of $\Bin(n, q)$ at its mean $K = nq$ is $\Omega\big((1 + nq(1-q))^{-1/2}\big)$ by Stirling; since $n - w \ge n/2$, the second factor is $O(1)$. For the first factor write $2q = 1 + y$, $2(1-q) = 1 - y$ with $y = z/\sqrt n$; then $(1+y)^l(1-y)^{w-l} \le e^{y(2l - w)} \le e^{A|z|}$ for retained $l$. At $K \in \{0, n\}$ only a term of matching constant sign can contribute and the same bound is immediate. Summing over $l$ with weights $a_l$ proves the claim. Consequently, at layer $z$ the factorial moments satisfy $\E[(N)_j \mid z] \le \lambda(z)^j \le C^j e^{jA|z|}$, and since $Z$ has uniformly subgaussian tails ($\Pr[|Z| > u] \le 2e^{-u^2/2}$), all fixed moments of $N$ and of $e^{c|Z|}$ are bounded uniformly in $w$.

\paragraph{Step 4: Limits on bounded layers.}
Pass to any subsequence. Along a further subsequence, $\gamma_w := w/n \to \gamma \in [0, 1/2]$ and the retained subprobability measures $\nu_w = \sum_{|2l - w| \le A\sqrt n} a_l\,\delta_{(2l-w)/\sqrt n}$ converge weakly on $[-A, A]$ to some $\nu$. In~\eqref{eq:layer-ratio}, the numerator is evaluated at standardized displacement $\big(K - l - \tfrac{n-w}{2}\big)\big/\tfrac{\sqrt{n-w}}{2} = (z - y)/\sqrt{1 - \gamma_w}$ with $y = (2l-w)/\sqrt n$, and the denominator at displacement $z$. The local central limit theorem for fair binomials, $\Pr[\Bin(m, \frac12) = \frac m2 + \frac{\sqrt m}{2}v] = \sqrt{2/(\pi m)}\,e^{-v^2/2}(1 + o(1))$ uniformly for bounded $v$, gives uniformly for bounded $z$ and $|y| \le A$:
\[
\lambda_l(z) = \frac{1}{\sqrt{1 - \gamma}}\exp\Big(\frac{z^2}{2} - \frac{(z - y)^2}{2(1 - \gamma)}\Big) + o(1).
\]
Integrating the (uniformly equicontinuous) kernel against $\nu_w \to \nu$ shows that $\lambda(z)$ converges uniformly on bounded sets of $z$ to
\[
\Lambda(z) := \int_{[-A,A]} \frac{1}{\sqrt{1-\gamma}}\exp\!\Big(\frac{z^2}{2} - \frac{(z-y)^2}{2(1-\gamma)}\Big)\,d\nu(y),
\]
and $\Lambda$ is continuous with $\Lambda(z) \le Ce^{A|z|}$. Passing to a further subsequence we may also assume that either $n \le w^3$ throughout or $n > w^3$ throughout. In the latter case every term is retained (as $|2l - w| \le w \le A\sqrt n$), $\gamma = 0$, and $y \to 0$ uniformly, so $\Lambda \equiv 1$.

\paragraph{Step 5: The witness polynomial.}
Fix $d$ as in Theorem~\ref{thm:moments-fixed}. If $n > w^3$, set $P_j \equiv b_j(1)$ (constants, $t = 0$). If $n \le w^3$, then the admissible degree $t = \lfloor w/\log(1+n)\rfloor$ tends to infinity, and we choose fixed polynomials $P_j$ approximating the continuous bounded functions $z \mapsto b_j(\Lambda(z))$ of Remark~\ref{rem:poisson-limit} in $L^2(\mu_d)$, where $d\mu_d(z) = e^{(2d+1)A|z|}\,d\Phi(z)$ and $\Phi$ is the standard Gaussian law. This is possible because polynomials are dense in $L^2(\mu_d)$: if $h \in L^2(\mu_d)$ is orthogonal to all polynomials, then the finite signed measure $h\,d\mu_d$ has an entire Laplace transform (Gaussian tails dominate every exponential) all of whose derivatives vanish at $0$; it is therefore identically zero, and by Fourier uniqueness $h = 0$ $\mu_d$-a.e. Since $t \to \infty$, eventually $\deg P_j \le t$.

Let $R(x) = 1 + \sum_{j=1}^d P_j(Z(x))\binom{N(x)}{j}$. At a fixed input of score $z$, compare $R$ to the binomial witness $R_{p(z)}$ of Lemma~\ref{lem:binomial-witness} (at $p = 1$ use the endpoint polynomial). By Cauchy--Schwarz and binomial moments,
\[
\E\big[N(R - R_{p(z)})^2 \,\big|\, z\big] \le C_d\big(1 + \lambda(z)^{2d+1}\big)\sum_{j=1}^d\big|P_j(z) - b_{s,j}(p(z))\big|^2,
\]
and $\E[N R_{p(z)}^2 \mid z] \le \epsilon/1000$. Using $(a+b)^2 \le 2a^2 + 2b^2$, it remains to show that the average over $x$ of the right-hand side is at most $\epsilon/1000$ for large $w$. Split at $|z| \le M$. On $|z| > M$, the envelope, $|b_{s,j}| \le 1$ and the subgaussian tails make the contribution small once $M$ is large, uniformly in $w$. On $|z| \le M$, $b_{s,j}(p(z)) = b_{s,j}(\lambda(z)/s) \to b_j(\Lambda(z))$ uniformly (Remark~\ref{rem:poisson-limit} and Step 4), and $Z$ converges in distribution to $\Phi$; so the contribution converges to $\int_{|z| \le M}C_d(1 + \Lambda^{2d+1})\sum_j|P_j - b_j\circ\Lambda|^2\,d\Phi$, which is as small as we like by the choice of the $P_j$. Altogether $\E_F[D_R(F)] \le 4\epsilon/1000$ for all large $w$ along the subsequence.

\paragraph{Step 6: Concentration over formulas.}
As in Theorem~\ref{thm:moments-fixed}, we apply Efron--Stein to $D_R(F) = \E_x[NR^2]$ with $R$ \emph{fixed} (chosen before seeing the formula). Re-randomizing term $i$ changes $NR^2$ only where $T_i$ or $T_i'$ fires, a set of measure $2^{1-w} = 2/s$ for every formula. On that set, $|Y - Y'| \le C(1 + |Z|)^C(2 + N_{-i})^{2d+1}$ with $C$ depending on the fixed polynomials. At fixed $x$, $N_{-i} \sim \Bin(s-1, p(z))$ is independent of the replaced term, which fires with probability $p(z) = \lambda(z)/s$. By the envelope and subgaussian tails, $\E[(Y - Y')^2] = O(1/s)$, and so $\Var_F(D_R) = O(1/s)$. By Chebyshev, $D_R \le \epsilon/100$ with probability $1 - o(1)$ along the subsequence; the optimal certificate can only be better.

\paragraph{Conclusion.}
Every subsequence has a further subsequence along which the certificate succeeds with probability $1 - o(1)$; hence this holds along the full sequence. By Proposition~\ref{prop:certificate} with $\tau \le \epsilon/100$, the omitted mass is at most $4(\epsilon/100 + \epsilon/100) < \epsilon$, and by~\eqref{eq:cert-support} the support has size at most $s^{2d+2} = s^{O(\log(2/\epsilon))}$. This completes the proof of Theorem~\ref{thm:main-moments}. \qed

\begin{remark}[The case $n = w^2$, and relative counting]
\label{rem:moments-relative}
For $n = w^2$ no term is ever deleted, even for monotone formulas, since $|2l - w| \le w = \sqrt n$. Moreover Step 3 gives $\E_{F,x}[N] = 1$ and $\E_{F,x}[N^2] = O(1)$, so by the second moment inequality $\E_F\mu(F) \ge c_0 > 0$; replacing one term changes $\mu(F)$ by at most $2/s$, so $\Var_F\mu(F) = O(1/s)$ and $\mu(F) \ge c_0/2$ with high probability. Running the certificate at a sufficiently small constant additive accuracy therefore yields a certified \emph{relative} approximation, and the algorithm can verify from its own output whether the returned interval is relatively tight, without knowing $c_0$.
\end{remark}

\subsection{A Deterministic Sufficient Condition and an Obstruction}
\label{subsec:moments-obstruction}

The randomness of the formula was used in only one place: to know that, at a typical input, the pair (score, hit count) behaves like (Gaussian, mixed Poisson). This can be phrased as a deterministic hypothesis on a single sequence of formulas.

\begin{theorem}[Deterministic moment-convergence criterion]
\label{thm:det-moments}
Let $F_w$ be width-$w$ DNFs with $s = 2^w$ terms on $n = w^{O(1)}$ variables. Suppose that every fixed mixed moment $\E_x[Z^a N^b]$ converges to the corresponding moment of $(\mathsf G, \mathsf Y)$, where $\mathsf G$ is standard Gaussian and, conditionally on $\mathsf G$, $\mathsf Y \sim \Poi(\Lambda(\mathsf G))$ for a measurable $\Lambda$ with $\Lambda(g) \le Ce^{C|g|}$. Then for each fixed $\epsilon$, for all large $w$ the certificate (with $d = O(\log(2/\epsilon))$ and a fixed $t$) achieves $D \le \epsilon/4$, and hence $F_w$ has $\epsilon$-Fourier concentration on $s^{O(\log(2/\epsilon))}$ characters.
\end{theorem}

\begin{proof}
Letting $s \to \infty$ with $sp = \lambda$ fixed in Lemma~\ref{lem:binomial-witness}, and using convergence of all moments of $\Bin(s, \lambda/s)$ to those of $\Poi(\lambda)$, the polynomial $R_\lambda(y) = \sum_{j \le d}b_j(\lambda)\binom{y}{j}$ satisfies $\E[\mathsf Y R_\lambda(\mathsf Y)^2] \le (d+1)/(2^{d+1}-2)$ for $\mathsf Y \sim \Poi(\lambda)$. As in Step 5, approximate the bounded measurable functions $g \mapsto b_j(\Lambda(g))$ by polynomials $P_j$ in $L^2(e^{(2d+1)C|g|}d\Phi)$, and let $R(z, y) = 1 + \sum_j P_j(z)\binom{y}{j}$; then $\E[\mathsf Y R(\mathsf G, \mathsf Y)^2] \le \epsilon/8$. Now $\E_x[NR(Z, N)^2]$ is a fixed finite linear combination of mixed moments $\E_x[Z^aN^b]$, so it converges to $\E[\mathsf Y R(\mathsf G, \mathsf Y)^2]$. Finally the degree $t = \max_j\deg P_j$ is fixed, so $t \le w/\log(1+n)$ for large $w$ and~\eqref{eq:cert-support} applies.
\end{proof}

No uniqueness of the limiting law of the count is needed: only finitely many moments enter. The probabilistic hypothesis cannot be dropped altogether: no certificate depending only on the score and the hit count certifies every small-universe DNF.

\begin{proposition}[An obstruction for count-based certificates]
\label{prop:cascade-obstruction}
For all large $w$ there is a width-$w$ DNF $F$ with $s = 2^w$ terms on $n = w^2$ variables, and an absolute constant $c' > 0$, such that every function $R(x) = \rho(Z(x), N(x))$ with $\rho(z, 0) = 1$ and $\rho(z, \cdot)$ a polynomial of degree at most $D_0 = \lfloor w/4\rfloor$ for each $z$ satisfies $\|R - (1 - F)\|_2^2 \ge c'$; in particular its certificate value $D \ge c'$.
\end{proposition}

\begin{proof}
Identify $x_v = +1$ with the bit $1$ and $x_v = -1$ with $0$. For $0 \le i \le D_0$ let $\pi_i$ be the prefix $(10)^i01$ on the first $2i + 2$ variables; these prefixes are mutually exclusive (at positions $2i+1, 2i+2$, prefix $\pi_i$ reads $01$, while every $\pi_{i'}$ with $i' > i$ reads $10$). For each $i$ choose $2^i$ distinct subsets $S_{i,1}, \dots, S_{i,2^i}$ of size $w - 2i - 2$ of the remaining $w^2 - O(w)$ variables (possible for large $w$), and for each subset include all $2^{w-2i-2}$ terms consisting of $\pi_i$ together with a sign pattern on $S_{i,m}$. This uses $\sum_i 2^{w - i - 2} < s/2$ terms of width $w$; fill up to $s$ with distinct width-$w$ terms beginning with the bits $00$, which are falsified by every $\pi_i$. On any input extending $\pi_i$, for each $m$ exactly one sign pattern on $S_{i,m}$ matches, so $N(x) = 2^i$ exactly.

Fix a layer with $|Z| \le 1$. Given the layer, the bits are a uniformly random string with a prescribed number of ones, so each of the at most $2i + 2 \le w$ prescribed prefix bits matches with conditional probability $\frac12 - O(1/w)$ (since $n = w^2$), and $\Pr[\pi_i \mid z] \ge c\,4^{-i-1}$ for an absolute $c > 0$. Write $\rho_z = \rho(z, \cdot)$. Since $\deg\rho_z \le D_0$, Lagrange interpolation at the $D_0 + 1$ nodes $2^0, \dots, 2^{D_0}$ gives $1 = \rho_z(0) = \sum_i L_i(0)\rho_z(2^i)$ with
\[
|L_i(0)| = \prod_{j \ne i}\frac{2^j}{|2^j - 2^i|} = \prod_{m=1}^{i}\frac{1}{2^m - 1}\cdot\prod_{\substack{m \ge 1 \\ i+m \le D_0}}\frac{1}{1 - 2^{-m}} \le C\,2^{-i(i+1)/2}, \quad C = \prod_{m \ge 1}(1 - 2^{-m})^{-2} < \infty.
\]
By Cauchy--Schwarz, $1 \le \big(\sum_i L_i(0)^2 4^{i+1}\big)\big(\sum_i 4^{-i-1}\rho_z(2^i)^2\big)$, and the first sum is bounded by an absolute constant, so $\sum_i 4^{-i-1}\rho_z(2^i)^2 \ge c'' > 0$. Since $(R - (1-F))^2 \ge R^2\ind_{\{N \ge 1\}}$, the conditional squared error on the layer is at least $\sum_i \Pr[\pi_i \mid z]\rho_z(2^i)^2 \ge c c''$. Layers with $|Z| \le 1$ carry probability bounded below, which finishes the proof.
\end{proof}

The obstruction is specific to certificates built from $(Z, N)$ with all terms retained: the formula above is spectrally simple (it is essentially a decision list on $O(w)$ prefix variables), but its hit count ranges over geometrically spaced values. A stronger certificate must use which terms are satisfied, not only how many; see Open Problem~\ref{prob:certificates}.

\section{Open Problems and Barriers}
\label{sec:open}

The results of Sections~\ref{sec:halves} and~\ref{sec:counting} are limited by the same kind of formula. In Section~\ref{sec:halves}, the read enters through the threshold $h = \Theta(\log(wk))$ at which the $(3/4)^h$ survival decay dominates the $D^2$ branching of distance-two anchors; uncovered residual terms of width $O(h)$ then cost $(20w)^{O(hr)}$ in the sparsity step, which limits the method to $k = s^{\Theta(1/\log\log s)}$ (Remark~\ref{rem:halves-limit}). In Section~\ref{sec:counting}, the cluster expansion costs $2^{O(kr)}$, term conditioning depends on the non-merging core load $J_k$, and ball peeling depends on the radius $R_0 = \Theta(\log^2 K/\log L)$ of an unstructured local ball of $K$ terms. In each case the difficult instances are dense DNFs with many overlapping terms on polylogarithmically many variables, which is the small-universe regime, where Section~\ref{sec:moments} applies only to random formulas.

\subsection{Structural Barriers to Block Residual Covers and Conditioning Loads}
\label{subsec:counting-barriers}

Before stating the open problems, we record two obstructions related to the counting results. The first explains why private-bit integration and the exchange of the order of integration are used in Section~\ref{subsec:counting-private}; the second shows a limitation of the conditioning parameters.

First, consider extending the bucket-product sampler of Theorem~\ref{thm:width-sampler} to wider buckets of term-width $O(r)$ ($r \gg \log L$, so $t = O(L/r)$ buckets suffice for $2^{O(L)}$ product enumeration) by covering all possible one-bucket residual functions with a preselected polynomial-size list of test functions. Even on a formula with $H < 1$, which private-bit integration and direct factorization handle easily, no sub-doubly-exponential cover of one-block residuals exists:

\begin{proposition}[Exponential Residual-Cover Lower Bound for Block Partitions]
\label{prop:residual-cover-barrier}
Let $w_0 \to \infty$, $m = 2^{w_0}$, and consider the $m$-term width-$(w_0 + 1)$ DNF
\[
F(g, x) = g \wedge \bigvee_{j=1}^m \bigwedge_{v=1}^{w_0} x_{j,v}
\]
on $n = 1 + m w_0$ variables (where $g$ is a shared positive literal and all $x_{j,v}$ are distinct, so $L = \lceil\log(n + m + 2)\rceil = w_0 + O(\log w_0)$ and $H < 1$). Put $r = (\lceil\log L\rceil)^2$ and fix any constant $C \ge 1$. For \emph{every} partition of the coordinates into $t \le C L / r$ blocks placing at most $C r$ variables of any term into each block, there exists a block $B$ and constants $\epsilon_C, c_C > 0$ depending only on $C$ such that, for all large $w_0$ and every preselected list $\mathcal{L}$ of at most $\exp(c_C 2^{r/(4C)})$ real-valued functions on $\{-1,1\}^B$, uniformly fixing all coordinates outside $B$ produces with probability at least $1/32$ a residual $F_B$ satisfying $\E_{x_B}|F_B(x_B) - \phi(x_B)| > \epsilon_C$ for every $\phi \in \mathcal{L}$.
\end{proposition}

\begin{proof}
Across the $t$ blocks, some block $B$ receives at least $m w_0 / t \ge m w_0 r / (C L) \ge m r / (2C)$ private positions $x_{j,v}$ (for large $w_0$). Let $v_j \le C r$ count term $j$'s private positions in $B$, put $b := r/(4C)$, and set $J := \{j \in [m] : v_j \ge b\}$; since $\sum_{j=1}^m v_j \le m b + |J| C r$, we have $|J| \ge \alpha m$ with $\alpha := 1/(4C^2)$. If $g \notin B$, condition on $g = +1$ (probability $1/2$). Each term $j$ now survives the uniform fixing of its $w_0 - v_j$ outside private bits independently with probability $p_j = 2^{v_j}/m$, leaving an inside conjunction on $B \setminus \{g\}$ of mass $q_j = 2^{-v_j}$ on disjoint coordinates ($q_j \le 2^{-b} \le 1/2$ for $j \in J$). Fix first the outside bits of terms $j \notin J$, and let $V$ be the inside probability that no surviving $j \notin J$ accepts; since $\E[V] = \prod_{j \notin J}(1 - p_j q_j) = (1 - 1/m)^{m - |J|} \ge 1/4$ and $V \le 1$, we have $\Pr[V \ge 1/8] \ge 1/8$. Fix any outside assignment to $j \notin J$ achieving $V \ge 1/8$.

Draw two independent outside fixings for the terms in $J$, yielding surviving sets $S, T \subseteq J$, and write $W(A) := \sum_{j \in A} q_j$. Then $\E[W(T)] = |J|/m \le 1$, while $\E[W(S \setminus T)] = m^{-1}\sum_{j \in J}(1 - p_j) \ge \alpha/2$ since $p_j \le 2^{Cr}/m = o(1)$. Rescaling by $2^b$ turns $2^b W(T)$ and $2^b W(S \setminus T)$ into sums of independent random variables in $[0, 1]$ of means $\le 2^b$ and $\ge (\alpha/2)2^b$, so multiplicative Chernoff bounds give
\[
\Pr\big[W(T) > 2 \text{ or } W(S \setminus T) < \alpha/4\big] \le 2\exp(-c'_C 2^b)
\]
for a constant $c'_C > 0$ depending only on $C$. Whenever $W(T) \le 2$ and $W(S \setminus T) \ge \alpha/4$, conditional independence of the disjoint inside chunks (and probability $\ge 1/2$ for an inside gate $g \in B$) ensures that $F_{B,S}$ accepts while $F_{B,T}$ rejects with inside probability at least
\[
\frac{V}{2} \prod_{j \in T} (1 - q_j) \left(1 - \prod_{j \in S \setminus T} (1 - q_j)\right) \ge \frac{e^{-4}}{16}\big(1 - e^{-\alpha/4}\big) =: \Delta_C > 0,
\]
so $\|F_{B,S} - F_{B,T}\|_1 \ge \Delta_C$. For any fixed center $\phi : \{-1,1\}^B \to \R$, if $p_* = \Pr_S[\|F_{B,S} - \phi\|_1 \le \Delta_C/4]$, two independent draws $S, T$ both land within $\Delta_C/4$ of $\phi$ (forcing $\|F_{B,S} - F_{B,T}\|_1 \le \Delta_C/2 < \Delta_C$) with probability $p_*^2 \le 2\exp(-c'_C 2^b)$, so $p_* \le \sqrt{2}\exp(-c'_C 2^b / 2)$. Union-bounding over $|\mathcal{L}| \le \frac{1}{2\sqrt{2}}\exp(c'_C 2^b / 2)$ centers leaves conditional failure probability $\ge 1/2$, and releasing the $g = +1$ and $V \ge 1/8$ conditionings gives failure probability $\ge \frac{1}{2}\cdot\frac{1}{8}\cdot\frac{1}{2} = \frac{1}{32}$ at $\epsilon_C = \Delta_C/4$.
\end{proof}

On this formula, private-bit integration as in Section~\ref{subsec:counting-private} avoids the obstruction: instead of covering the exponentially diverse residual functions $G_y$, averaging over $y$ first reduces them to a single product $g_i(x)$, and exchanging expectations lets one small-bias law work without any residual cover.

Second, the conditioning parameters $H$, $B_*$, and $J_k$ of Theorem~\ref{thm:main-conditioned} do not suffice for arbitrary DNFs, as the following example shows. Partition $n = w q$ variables into $w$ blocks of $q = \lceil\log w\rceil \ge 3$ variables and form the $s = q^w$ positive conjunctions choosing one variable from each block. Its satisfaction probability is $(1 - 2^{-q})^w = \Theta(1)$ by block independence, yet every variable has read $q^{w-1}$: for any fixed $k$ and large $w$, $Y_0 = \emptyset$ and $J_k = q^w = s$, and even dynamically after conditioning on any term $T_i = 1$, every other term survives with a distinct residual identifying its missing blocks, costing $\ge q^w - 1 - w(q - 1) = \Omega(s)$ on the first removal. Thus high term overlap alone need not merge cores under single-term conditioning.

\subsection{Open Problems}
\label{subsec:open-problems}

\begin{problem}[Worst-case small universes]
\label{prob:small-universe}
Prove Mansour's Conjecture for every DNF of $s$ terms of width $w = \Theta(\log s)$ on $n = w^2$ variables, or even an exponent $o(\log\log s)\cdot\log(1/\epsilon)$ there. More ambitiously, extend Theorem~\ref{thm:main-halves} to $k = s^\alpha$ for a fixed $\alpha > 0$. By Theorem~\ref{thm:main-extensions}, it would suffice to handle formulas in which the high-read variables are spread out over many terms; one natural intermediate parameter is the pairwise codegree $\max_{u \ne v}|\{i : \{u, v\} \subseteq V_i\}|$, which can be $O(1)$ in designs where the read is $\sqrt s$.
\end{problem}

\begin{problem}[Fourier Entropy--Influence for read-$k$ DNFs]
\label{prob:fei}
Prove $\mathbf H[\wh f^2] \le C\cdot\mathbf I[f]$ for read-$k$ DNFs with an absolute constant $C$. A recent preprint of Shmalo \cite{Shm26} announces $\mathbf H[\wh f^2] \le (41 + 7\log k)\,\mathbf I[f]$ for unions of functions from a class of threshold-type functions when every variable is relevant to at most $k$ of them; if that result applies to conjunctions, it gives the bound $O_k(\mathbf I[f])$ for read-$k$ DNFs. Independently of that preprint, Theorem~\ref{thm:main-entropy} gives the bound $O(\mathbf I[f])$, with no dependence on $k$ in the range $k \le s^{c/\log\log s}$, whenever $\mathbf I[f] = \Omega(\log s)$, since the total term count enters its proof only through width truncation and the $(s+1)^{O(r)}$ count of covers. The remaining case is that of very large formulas with small influence, such as $x_1 \vee \mathrm{Tribes}$ with tribes of total mass $1/\log s$. Can the cover of a spectral sample be encoded with a cost depending on the widths and probabilities of the anchors actually used, rather than on $\log s$?
\end{problem}

\begin{problem}[Bridging the deterministic counting regimes]
\label{prob:counting-gap}
Theorem~\ref{thm:main-counting}(i) establishes a deterministic FPTAS for constant-read DNFs, in time $(ns)^{O(1)}(1/\epsilon)^{O(k)}$, while Theorem~\ref{thm:main-counting}(ii) achieves polynomial time for $\epsilon \ge 1/\mathrm{polylog}(ns)$ up to $k = 2^{O(\sqrt{L\log L})}$ (and Theorem~\ref{thm:main-conditioned}(a) up to $H = 2^{O(\sqrt{L/\log L})}$). Four targets remain:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Obtain a deterministic FPTAS ($\mathrm{poly}(n, s, 1/\epsilon)$ time) for \emph{growing} reads $k = \omega(1)$. Theorem~\ref{thm:main-counting}(i) is polynomial only while $k\log(1/\epsilon) = O(\log(ns))$; its exponent is the degree $O(kr/\log(2k))$ of the polynomial in the hit count times a cost of $O(\log(2k))$ per unit of degree in the cluster expansion, and it is not clear that a polynomial in the hit count is the right object for growing $k$.
\item Push polynomial-time relative counting at $\epsilon = 1/\mathrm{polylog}(ns)$ from $k \le 2^{O(\sqrt{L\log L})}$ up to the spectral concentration threshold $k \le 2^{O(L/\log L)}$ of Theorem~\ref{thm:main-halves}, for instance by covering peeled balls with multiple pivots or controlling active core disjunctions beyond their term count $M$ and distinct-core count $J_k$.
\item Obtain a deterministic quasi-polynomial or polynomial-time relative counter for unrestricted DNFs, handling dense overlapping small-universe and block-product structures where both $k$ and $J_k$ are polynomial in $s$.
\item Obtain deterministic \emph{additive} $\epsilon$-counting for arbitrary DNFs in time $\mathrm{poly}(n, s, 1/\epsilon)$. Corollary~\ref{cor:additive} reaches only $\epsilon \ge \log^{-a}(ns)$ for a fixed $a$, with an exponent that grows very fast with $a$ (Remark~\ref{rem:sampler-constants}); by Remark~\ref{rem:first-hit-uses}(iii) the term filtering is essential to the construction behind Theorem~\ref{thm:first-hit-family}, which therefore does not give a pseudorandom generator for DNFs. Can the constants be brought to a practical range, and can the first-hit sample family be extended to unions of affine subspaces of bounded codimension?
\end{enumerate}
\end{problem}

\begin{problem}[Richer certificates]
\label{prob:certificates}
Proposition~\ref{prop:cascade-obstruction} shows that certificates built from the score and the hit count cannot certify all small-universe DNFs. Replacing $N$ by a count of \emph{local witnesses} $\sum_iT_i\prod_{j \in S_i}(1 - T_j)$ (as in Section~\ref{subsec:local-witnesses}) preserves the property ``zero exactly when $G = 0$'' on which Proposition~\ref{prop:certificate} relies, and conditioning on a few high-read variables also preserves polynomial support. For which classes of worst-case DNFs do such enriched certificates succeed, and is there a matching obstruction?
\end{problem}


\end{document}